\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Prescribed projections, disjoint partners and exactness at AK(3)},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Group Theory (math.GR), Geometric Topology (math.GT). MSC 2020: 20F05, 20E05, 20J05, 57M07},
  pdfkeywords={Andrews-Curtis moves, free groups, balanced presentations, Stallings foldings, join corank, one-relator groups, von Neumann dimension}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\nc}[2]{\langle\!\langle #2\rangle\!\rangle_{#1}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\crk}{\operatorname{crk}_{\vee}}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ac}{\sim_{\mathrm{AC}}}
\newcommand{\sac}{\sim_{\mathrm{SAC}}}
\newcommand{\Cj}[2]{{}^{#1}\!#2}
\newcommand{\w}[1]{\texttt{#1}}
\newcommand{\vN}{\mathcal{N}}

\begin{document}
\raggedbottom
\title[Prescribed projections, disjoint partners and AK(3)]{Prescribed projections, disjoint partners and exactness at AK(3)}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
Let $P$ be a normally generating $n$-tuple in a free group of rank $n$. We express the least rank of a disjoint balanced partner whose sum with $P$ reduces to the basis by ordinary Andrews--Curtis moves as the minimum join corank over exact admissible systems of arbitrary finite state width. Each supplied join corank is computable. The search over exact systems is unbounded. With one state and one added singleton pair, we decide whether a prescribed system lifts to a normalized solution trace by testing generation with the state letter and then a conjugacy condition. Classical local indicability gives a descent bound and a decidable single-tip test in rank two. For $\mathrm{AK}(3)$, Hilbert module dimensions yield sharp inexact length-ten return deficits $40$ at width zero and $1140+2880m^2$ at positive width $m$. At every width, a deficit below $40$ characterizes exactness.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $F(X)$ be the free group on an ordered finite alphabet $X=(x_1,\dots,x_n)$ of rank $n\ge 1$, and let $P=(P_1,\dots,P_n)\in F(X)^n$ be an ordered $n$-tuple normally generating $F(X)$. Elementary ordinary Andrews--Curtis moves~\cite[pp.~192--193]{AndrewsCurtis1965} act on ordered tuples over a fixed group by inverting a single row, multiplying a row on the right by a distinct row, or conjugating a row by an element of the group. Writing $\ac$ for the equivalence relation they generate, $P$ is \emph{ordinarily trivial} (briefly, \emph{ordinary}) if $P\ac X$ in $F(X)^n$. Allowing temporary births and deaths of singleton generator--relator pairs $(z;z)$, together with row reindexing and free-group isomorphisms, yields \emph{stable Andrews--Curtis equivalence} $\sac$. Both the ordinary and stable Andrews--Curtis conjectures---asking whether every balanced presentation of the trivial group reduces to the basis without or with stabilization---remain open, including for the following orientation of the Akbulut--Kirby family~\cite{AkbulutKirby1985,Lisitsa2025}
\begin{equation}\label{eq:ak3}
  \mathrm{AK}(3) = \bigl(a^3 b^{-4},\ a b a (b a b)^{-1}\bigr) \in F(a,b)^2.
\end{equation}
Here the power relation is $a^3=b^4$ and the braid relation is $aba=bab$. Interchanging names and inverting relators accommodates the opposite ordering of the powers.
Rather than adjoining only singleton pairs $(z;z)$ whose own ordinary trivialization is tautological, one may ask for the smallest rank $k\ge 0$ of an arbitrary \emph{disjoint balanced partner} $Q=(Q_1,\dots,Q_k)\in F(Z)^k$ on $k$ fresh letters $Z=(z_1,\dots,z_k)$ disjoint from $X$ such that the disjoint sum $P\oplus Q=(P_1,\dots,P_n,Q_1,\dots,Q_k)$ satisfies $P\oplus Q\ac (X,Z)$ in $F(X,Z)^{n+k}$. Retracting $X\mapsto 1$ shows that any such partner $Q$ normally generates $F(Z)$, so $(Z;Q)$ is itself a balanced presentation of the trivial group; when $k=0$ one recovers $P\ac X$, and when $k=1$ normal generation of $F(z_1)\cong\Z$ forces $Q=(z_1^{\pm 1})$, recovering one-pair stabilization. For $k\ge 2$, however, $Q$ need not come equipped with an ordinary solution of its own. In the commutative monoid of finite balanced presentations of the trivial group modulo $\sac$ under disjoint sum, existence of a finite-rank disjoint ordinary partner is equivalent to invertibility of the stable class $[P]$ (Lemma~\ref{lem:padding-units}); as in any monoid, a unit $\alpha$ equals the identity element if and only if $\alpha^2=\alpha$.

In this paper we analyze minimum disjoint partner rank through \emph{admissible and exact equation systems} of arbitrary finite state width $m\ge 0$ in a free group $G=F(X,Z)*F(T)$ of rank $d=2n+m$, where the added state letters $Z=(z_1,\dots,z_m)$ survive under tip erasure $p\colon G\twoheadrightarrow F(X,Z)$ while the formal tip letters $T=(t_1,\dots,t_n)$ are erased under $p$ and evaluated at $P$ under readout $f\colon G\twoheadrightarrow F(X)$. We establish five principal results:
\begin{enumerate}
\item an unconditional identity equating the least disjoint partner rank $\beta(P)\in\N\cup\{\infty\}$ with the minimum subgroup join corank $\crk^G(K)$ of $K=\langle X,\lambda\rangle$ over all finite state widths and exact admissible systems $\lambda$ (Theorem~\ref{thm:min});
\item literal ordinary-move realization of every projection-preserving normalized trace fixing the data (Proposition~\ref{prop:trace-realization}), a relative ordinary-equivalence criterion for lifting a prescribed width-$m$ system to a given partner $Q$ (Proposition~\ref{prop:general-lift}), and an unconditional decision algorithm for lifting a supplied width-one system to $P\oplus(z)$ (Proposition~\ref{prop:one-pair});
\item an unconditional sharpening of the partner-rank bound via dependence closure $J_*\le G$, together with direct ordinary trivialization at width zero whenever $J_*=G$, proved by classical one-relator local indicability and equation solvability without recent arbitrary-coefficient assumptions (Theorem~\ref{thm:descent});
\item an unconditional, decidable single-tip quotient criterion for ordinary triviality in rank two that allows arbitrary state width and a proper erased image, using a marked quotient hypothesis strictly weaker than full-system exactness (Theorem~\ref{thm:omitted-tip} and Example~\ref{ex:strict-weakening}); and
\item an unconditional Hilbert $\vN(S)$-module proof of the sharp raw cogrowth return-deficit minima among \emph{inexact} admissible systems at $\mathrm{AK}(3)$ across all state widths $m\ge 0$, establishing the width-independent strict threshold $\Delta_{10}(\lambda)<40$ for exactness (Theorem~\ref{thm:ak3-deficit}), alongside a von Neumann dimension estimate of the finite-order caveat governing simultaneous tip-defect inversion (Proposition~\ref{prop:finite-order-caveat}).
\end{enumerate}

\subsection{Definitions and main results}\label{subsec:results}

We write $\N=\{0,1,2,\dots\}$ and adopt $\min\varnothing=\infty$ in $\N\cup\{\infty\}$. For any group $\mathcal{G}$, elements $g,h\in\mathcal{G}$, and subset $A\subseteq\mathcal{G}$, we denote left conjugation by $\Cj{g}{h}=g h g^{-1}$ and the normal closure of $A$ in $\mathcal{G}$ by $\nc{\mathcal{G}}{A}$. In displayed free-group strings over lowercase generators $a,b,u,v,x,\dots$, uppercase letters $\w{A},\w{B},\w{U},\w{V},\w{X},\dots$ denote the corresponding inverses $a^{-1},b^{-1},u^{-1},v^{-1},x^{-1},\dots$. Throughout, free groups have finite rank unless noted otherwise; for a subgroup $J$ of a finite-rank free group $G$, $\rk(J)$ denotes its free rank and
\begin{equation}\label{eq:join-corank}
  \crk^G(J) = \min\bigl\{\,e\in\N : \exists g_1,\dots,g_e\in G,\ \langle J,g_1,\dots,g_e\rangle = G\,\bigr\}
\end{equation}
denotes its \emph{join corank} in $G$. By Puder~\cite[Corollary~3.6]{Puder2014}, also Delgado and Silva~\cite[Theorem~5.4]{DelgadoSilva2020}, $\crk^G(J)$ is effectively computable for every finitely generated subgroup $J\le G$ specified by a finite generating list.

\begin{definition}\label{def:moves-partners}
Fix $n\ge 1$, an ordered free basis $X=(x_1,\dots,x_n)$ of $F(X)$, and an $n$-tuple $P=(P_1,\dots,P_n)\in F(X)^n$ satisfying $\nc{F(X)}{P}=F(X)$.
\begin{enumerate}
\item On ordered $r$-tuples $R=(R_1,\dots,R_r)\in\mathcal{G}^r$ ($r\ge 1$) over a group $\mathcal{G}$, an \emph{elementary ordinary Andrews--Curtis move} (briefly, an \emph{ordinary move}) leaves every entry $R_s$ ($s\ne i$) unchanged and replaces one entry $R_i$ ($1\le i\le r$) by $R_i^{-1}$ (\emph{inversion}), by $R_i R_j$ for some $j\ne i$ (\emph{right multiplication}), or by $g R_i g^{-1}$ for some $g\in\mathcal{G}$ (\emph{conjugation}). We write $R\ac R'$ if a finite (possibly empty) sequence of ordinary moves in $\mathcal{G}^r$ carries $R$ to $R'$, and call $P$ \emph{ordinary} if $P\ac X$ in $F(X)^n$.
\item For $k\in\N$, let $Z=(z_1,\dots,z_k)$ be an ordered alphabet of $k$ letters disjoint from $X$ (with $Z=\varnothing$ when $k=0$). Given $Q=(Q_1,\dots,Q_k)\in F(Z)^k$, set $P\oplus Q=(P_1,\dots,P_n,Q_1,\dots,Q_k)\in F(X,Z)^{n+k}$. The \emph{minimum disjoint partner rank} of $P$ is
\[
  \beta(P) = \min\bigl\{\,k\in\N : \exists Q\in F(Z)^k\text{ with }P\oplus Q\ac (X,Z)\text{ in }F(X,Z)^{n+k}\,\bigr\}
\]
in $\N\cup\{\infty\}$.
\item For a state width $m\in\N$, let $Z=(z_1,\dots,z_m)$ and $T=(t_1,\dots,t_n)$ be pairwise disjoint alphabets disjoint from $X$. Put $D=F(X,Z)$ (rank $n+m$) and $G=D*F(T)=F(X,Z,T)$ (rank $d=2n+m$), and define the \emph{tip-erasure} and \emph{readout} epimorphisms $p\colon G\twoheadrightarrow D$ and $f\colon G\twoheadrightarrow F(X)$ on generators by
\begin{equation}\label{eq:pf-maps}
  p(X)=X,\ p(Z)=Z,\ p(T)=1,\qquad
  f(X)=X,\ f(Z)=1,\ f(T)=P.
\end{equation}
An \emph{admissible system of width $m$} for $P$ is an ordered $(n+m)$-tuple $\lambda=(\lambda_1,\dots,\allowbreak\lambda_{n+m})\in G^{n+m}$ satisfying $p(\lambda)=(X,Z)$ in $D^{n+m}$ and $f(\lambda)=(1,\dots,\allowbreak 1)$ in $F(X)^{n+m}$.
\item Associated to an admissible width-$m$ system $\lambda$ are its \emph{row-and-data subgroup} and \emph{system group}
\begin{equation}\label{eq:KS-defs}
  K = \langle X,\lambda\rangle \le G,\qquad S = G/\nc{G}{\lambda}.
\end{equation}
Because $f(\lambda)=1$ and $f|_X=\mathrm{id}_X$, $f$ induces a split surjection $\bar{f}\colon S\twoheadrightarrow F(X)$. We say that $\lambda$ is \emph{exact} if $\bar{f}\colon S\to F(X)$ is an isomorphism (equivalently, $\nc{G}{\lambda}=\ker f$; equivalently, in every group the equations $\lambda(X,Z,T)=1$ force $Z=1$ and $T=P(X)$, as verified by evaluation in $S$). At width $m=0$, we call $\lambda$ \emph{reversible} if $(X,\lambda)$ is a free basis of $G=F(X,T)$.
\end{enumerate}
\end{definition}

Our first theorem identifies $\beta(P)$ and prescribed-rank partner existence in terms of exact systems and subgroup join coranks, without any auxiliary group-theoretic hypothesis.

\begin{theorem}\label{thm:min}
Let $P\in F(X)^n$ ($n\ge 1$) satisfy $\nc{F(X)}{P}=F(X)$.
\begin{enumerate}
\item For every integer $k\ge 0$, the following assertions are equivalent:
  \begin{enumerate}
  \item $\beta(P)\le k$, equivalently $P\oplus Q\ac (X,Z)$ in $F(X,Z)^{n+k}$ for some $Q\in F(Z)^k$ of rank $k$;
  \item there exists an exact admissible system $\lambda$ of width $k$ for $P$ satisfying $\langle K,Z\rangle = G$;
  \item there exists an exact admissible system $\lambda$ of some finite width $m\ge 0$ for $P$ satisfying $\crk^G(K)\le k$.
  \end{enumerate}
\item With minima taken over all finite state widths $m\ge 0$ and all exact admissible systems $\lambda$ for $P$,
\begin{equation}\label{eq:beta-min}
\begin{aligned}
  \beta(P) &= \min_{m,\lambda\text{ \upshape exact}} \crk^G(K)\\
           &= \min\bigl\{\,m\in\N : \exists\text{ \upshape exact width-$m$ }\lambda\text{ \upshape with }\langle K,Z\rangle=G\,\bigr\}.
\end{aligned}
\end{equation}
\item At width zero, a reversible admissible system for $P$ exists if and only if $P\ac X$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:min} separates two distinct computational questions: for any \emph{given} admissible list $\lambda$, the subgroup $K=\langle X,\lambda\rangle$ has finite rank $d$ (Lemma~\ref{lem:intermediate-rank}) and $\crk^G(K)$ is computable~\cite[Theorem~5.4]{DelgadoSilva2020}, whereas the theorem provides neither an a priori bound on the width $m$ or word lengths of $\lambda$ nor a general algorithm to decide exactness of an arbitrary supplied list.

To analyze when a \emph{prescribed} admissible system arises from an ordinary solution of $P\oplus Q$, let $p_0\colon F(D_0,T_0)\twoheadrightarrow F(D_0)$ kill a finite formal-row alphabet $T_0=(\tau_1,\dots,\tau_r)$ while fixing a finite data alphabet $D_0=(d_1,\dots,d_r)$ pointwise. A \emph{normalized trace} over $D_0$ is an automorphism $\Phi\in\Aut(F(D_0,T_0))$ fixing $D_0$ pointwise and satisfying $p_0\circ\Phi=p_0$. In Proposition~\ref{prop:trace-realization} we prove via relative Nielsen generation~\cite[Theorem~4.1]{Wade2014} that every normalized trace is realized literally on the formal rows $T_0$ by ordinary moves with data conjugators in $F(D_0)$. When $(D_0;T_0)=(X,Z;T,W)$ ($|Z|=|W|=m$) and $\Phi$ solves $P\oplus Q$---meaning evaluation $(T,W)\mapsto(P,Q)$ sends $\Phi(T,W)$ to $(X,Z)$---setting $\widehat{\lambda}_i=d_i\Phi(\tau_i)^{-1}$ ($1\le i\le n+m$) and erasing the partner tips $W\mapsto 1$ projects $\widehat{\lambda}$ to an exact width-$m$ system $\lambda\in G^{n+m}$ with $\langle K,Z\rangle=G$. At width one, we prove that this necessary condition is also sufficient and algorithmically decidable on the supplied list.

\begin{proposition}\label{prop:one-pair}
Let $P\in F(X)^n$ ($n\ge 1$) satisfy $\nc{F(X)}{P}=F(X)$, and let $\lambda\in G^{n+1}$ be an admissible system of width $m=1$ with single state letter $z$ in $G=F(X,z,T)$. Then $\lambda$ arises as the $W$-erased projection of a normalized trace solving $P\oplus(z)$ if and only if $\lambda$ is exact and $\langle K,z\rangle = G$. The conjunction is decidable for a supplied list $\lambda$. The test for exactness in this procedure assumes that $\langle K,z\rangle=G$.
\end{proposition}

At widths $m\ge 2$, Proposition~\ref{prop:general-lift} characterizes liftability of $\lambda$ to a specified partner $Q\in F(Z)^m$ by $\langle K,Z\rangle=G$ together with a relative ordinary equivalence $q(w)\ac Q$ in $F(X,Z)^m$, which normal-closure equality alone is not known to imply.

Next we refine $\crk^G(K)$ by iteratively adjoining dependent elements of $G$. Because $(X,\lambda)$ maps to an integral basis of $G_{\mathrm{ab}}\cong\Z^d$, every overgroup of $K$ in $G$ has rank at least $d$ (Lemma~\ref{lem:intermediate-rank}). Starting from $J_0=K$, repeatedly adjoin an element $g\in G\setminus J$ whenever $L=\langle J,g\rangle$ still has rank $d$. By Rosenmann and Ventura~\cite[Theorem~4.1 and Proposition~7.3]{RosenmannVentura2024}, every such rank-preserving step is detected by identifying two distinct vertices of the finite based folded Stallings core and refolding, terminating in finitely many steps at a unique \emph{dependence closure} $J_*\le G$ independent of intermediate choices (Lemma~\ref{lem:dep-closure}). Using classical one-relator local indicability (Brodski{\u{\i}}~\cite{Brodskii1984} and Howie~\cite[Theorem~4.2]{Howie1982}) together with Howie's solvability theorem for nonsingular equations over locally indicable groups~\cite[Corollary~4.2]{Howie1981}, we establish the following unconditional partner bound.

\begin{theorem}\label{thm:descent}
Let $P\in F(X)^n$ ($n\ge 1$) satisfy $\nc{F(X)}{P}=F(X)$, and let $\lambda\in G^{n+m}$ ($m\ge 0$) be an exact admissible system for $P$ with dependence closure $J_*\le G$. Then
\begin{equation}\label{eq:descent-bound}
  \beta(P) \le \max\bigl\{\mathbf{1}_{\{m>0,\ K\ne G\}},\ \crk^G(J_*)\bigr\}.
\end{equation}
Minimizing the right-hand side of~\eqref{eq:descent-bound} over all finite widths and exact admissible systems yields equality with $\beta(P)$. In particular:
\begin{enumerate}
\item At width $m=0$, any admissible system (without assuming exactness in advance) for which a rank-$2n$ chain of single-element adjunctions from $K$ reaches $G$ with each step's projected kernel word conjugate in $F(X,t)$ to $t^{\pm 1}$ certifies $P\ac X$.
\item If $\beta(P)=k\ge 2$, then every projected system $\lambda$ of a normalized trace solving $P\oplus Q$ for a partner $Q$ of minimal rank $k$ satisfies $\crk^G(J_*)=\crk^G(K)=k$.
\end{enumerate}
\end{theorem}

In rank $n=2$, write $X=(a,b)$, $T=(u,v)$, and $P=(R,W)$ with $\nc{F(X)}{R,W}=F(X)$, so $G=F(X,Z,u,v)$ has rank $d=m+4$. Let $C=F(X,Z,u)<G$ be the rank-$(d-1)$ coordinate factor omitting $v$, and set $L=K\cap C$. Notice that $\bar{f}(u)=R$, so $\bar{f}\colon S\twoheadrightarrow F(X)$ always induces a canonical $X$-marked surjection
\begin{equation}\label{eq:marked-single-tip}
  \bar{f}_u \colon S/\nc{S}{u} \twoheadrightarrow B_0 := F(X)/\nc{F(X)}{R}.
\end{equation}
When $\lambda$ is exact, $\bar{f}_u$ is automatically an isomorphism. Combining Howie's Freiheitssatz for one-relator products of locally indicable groups~\cite[Theorem~4.3]{Howie1981} (see also Feldkamp~\cite[Theorem~1.4]{Feldkamp2024}) with Magnus's solution to the one-relator word problem~\cite{Magnus1932}, we obtain an unconditional, decidable sufficient criterion on $\lambda$ that allows $p(L)$ to be proper in $D$. Under the intersection and image rank hypotheses the marked quotient requirement is strictly weaker than exactness of $\lambda$.

\begin{theorem}\label{thm:omitted-tip}
Let $n=2$, $X=(a,b)$, $T=(u,v)$, and $P=(R,W)\in F(X)^2$ with $\nc{F(X)}{R,W}=F(X)$. Let $\lambda\in G^{m+2}$ ($m\ge 0$) be an admissible width-$m$ system for $P$, put $C=F(X,Z,u)$ and $L=K\cap C$, and suppose that
\begin{equation}\label{eq:omitted-tip-hyp}
  \rk(L) = d-1 \qquad\text{and}\qquad \ker(p|_L)\ne \{1\},
\end{equation}
where at width $m=0$ both conditions in~\eqref{eq:omitted-tip-hyp} reduce to $L\supsetneq F(X)$.
\begin{enumerate}
\item If the canonical $X$-marked surjection $\bar{f}_u\colon S/\nc{S}{u}\twoheadrightarrow B_0$ in~\eqref{eq:marked-single-tip} is an isomorphism---in particular, whenever $\lambda$ is exact---then $P\ac X$.
\item Given an admissible list $\lambda$, conditions~\eqref{eq:omitted-tip-hyp} are decidable by Stallings folding, and when~\eqref{eq:omitted-tip-hyp} holds it is decidable whether $\bar{f}_u\colon S/\nc{S}{u}\twoheadrightarrow B_0$ is an isomorphism.
\end{enumerate}
\end{theorem}

Our final main theorem concerns raw signed-word return deficits for the Akbulut--Kirby pair $\mathrm{AK}(3)$ in~\eqref{eq:ak3}, with $X=(a,b)$, $T=(u,v)$, $R=a^3 b^{-4}$, and $W=a b a (b a b)^{-1}$. For an admissible width-$m$ system $\lambda\in G^{m+2}$ on the $(4+m)$-generator alphabet $(a,b,z_1,\dots,z_m,u,v)$, let $\Sigma_m=\{a,b,z_1,\dots,z_m,u,v\}^{\pm 1}$ denote the signed letter alphabet of size $8+2m$. For each length $j\in\N$, let $M_j(m)$ count raw words in $\Sigma_m^j$ (allowing backtracking and repeated visits) whose readout under $f\colon G\to F(a,b)$ equals $1$, and let $N_j(S)$ count raw words in $\Sigma_m^j$ whose image in $S=G/\nc{G}{\lambda}$ equals $1$, counting every labelled choice in $\Sigma_m^j$ even when a letter maps to $1$ in $S$. These are cogrowth counts with generator multiplicity~\cite[\S1]{BellMishna2020}. Since $f=\bar{f}\circ\pi_S$, every word trivial in $S$ has trivial readout, so the \emph{return deficit}
\begin{equation}\label{eq:deficit-def}
  \Delta_j(\lambda) = M_j(m) - N_j(S)
\end{equation}
satisfies $\Delta_j(\lambda)\ge 0$ for all $j\in\N$, and $\Delta_j(\lambda)=0$ for all $j\in\N$ whenever $\lambda$ is exact. Using von Neumann dimensions of crossed-homomorphism Hilbert $\vN(S)$-modules over $\ell^2(S)$~\cite[Theorem~1.12 and Lemma~1.13]{Lueck2002} together with the Stallings--Swan characterization of groups of cohomological dimension one~\cite{Stallings1968,Swan1969}, we prove the following sharp all-width thresholds unconditionally.

\begin{theorem}\label{thm:ak3-deficit}
For $\mathrm{AK}(3)=\bigl(a^3 b^{-4},\,a b a (b a b)^{-1}\bigr)$ in $F(a,b)^2$, the separate sharp minima of $\Delta_8(\lambda)$ and $\Delta_{10}(\lambda)$ over all \emph{inexact} admissible systems $\lambda$ of state width $m\ge 0$ are given by:
\[
\begin{array}{c|rr}
  \text{state width }m & \min_{\lambda\text{ \upshape inexact}}\Delta_8(\lambda) & \min_{\lambda\text{ \upshape inexact}}\Delta_{10}(\lambda)\\ \hline
  m = 0 & 0 & 40\\
  m > 0 & 16 & 1140 + 2880 m^2
\end{array}
\]
At $m=0$ both minima are attained simultaneously by an explicit inexact pair of reduced lengths $(276,215)$ with $M_{10}(0)=950668$ and $N_{10}(S)=950628$; for every $m>0$ both minima are attained simultaneously by appending $m$ literal state rows $z_1,\dots,z_m$ to an explicit inexact pair of lengths $(88,83)$. Consequently:
\begin{enumerate}
\item At every state width $m\ge 0$, an admissible system $\lambda$ for $\mathrm{AK}(3)$ is exact if and only if $\Delta_{10}(\lambda) < 40$ (the weak bound $\Delta_{10}(\lambda)\le 40$ admits an inexact system at $m=0$), and for every $m>0$ exactness is also equivalent to $\Delta_8(\lambda)<16$.
\item At width $m=0$, every admissible system $\lambda$ satisfies $\Delta_{10}(\lambda)\in\{0,40,1140,1160,1180\}$ and $\Delta_{10}(\lambda)-70\Delta_8(\lambda)\ge 0$, with $\Delta_{10}(\lambda)-70\Delta_8(\lambda)=0$ if and only if $\lambda$ is exact; the values $40$, $1140$, and $1180$ are attained by explicit witnesses.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:qualifications}
Several exactness and scope qualifications are essential to interpreting Theorems~\ref{thm:min}--\ref{thm:ak3-deficit}:
\begin{enumerate}
\item \emph{Finite-order caveat for simultaneous inversion.} At width zero (or whenever all states die in $S$), write $d_0=a^{-3}u b^4$ and $z=v W^{-1}$. Theorem~\ref{thm:ak3-deficit} rests on the unconditional equivalences $\text{exact}\Leftrightarrow C=X_1=0\Leftrightarrow C=X_2=0$ (Proposition~\ref{prop:hilbert-dichotomy}), where $C,X_1,X_2\in\{0,1\}$ test nonvanishing in $S$ of $[d_0,b^{-1}]$, $z\,\Cj{W b}{z}$, and $z\,\Cj{W a^{-1}}{z}$. Our proof of the auxiliary inference $X_1=X_2=0\Rightarrow z=1$ requires excluding nonidentity \emph{finite-order} $z$ in $S$: Proposition~\ref{prop:finite-order-caveat} proves this inference when $z$ has no finite order $r>1$ and gives only the dimension lower bound $1-1/r<1$ when $z$ has order $r>1$. No numerical bound or threshold in Theorem~\ref{thm:ak3-deficit} uses that auxiliary inference.
\item \emph{Strict threshold and quotient word problem.} Because the sharp width-zero witness has $\Delta_8=0$ and $\Delta_{10}=40$ while remaining inexact, accepting $\Delta_{10}\le 40$ or relying on $\Delta_8=0$ at width zero certifies a false positive. The five cores alone suffice when all states die. In general one must also account for the states. The threshold gives no algorithm for the word problem in $S$. A nonidentity finite image certifies survival, while the identity in one finite image alone does not settle triviality in $S$.
\item \emph{Unbounded search and open status of $\mathrm{AK}(3)$.} Section~\ref{sec:counterexamples} exhibits exact systems on the trivial target $P=(a,b)$ where $K\ne G$, where dependence closure stalls with $\crk^G(J_*)=2$, and where all three coordinate intersections in rank two have rank two. Thus single-system failures do not obstruct existence of a better system. For $\mathrm{AK}(3)$, the minimum of $\Delta_{10}$ over \emph{all} admissible width-zero systems lies in $\{0,40\}$. At that width, whether $0$ or $1160$ is attained, whether an exact system of any width exists for $\mathrm{AK}(3)$, and whether $\mathrm{AK}(3)$ is ordinarily or stably trivial all remain open.
\end{enumerate}
\end{remark}

\subsection{Context and boundaries with related problems}\label{subsec:context}

Craggs~\cite[\S1, p.~104]{Craggs1979} already related extended Nielsen transformations to paired homomorphisms and the Mihailova construction. For related epimorphisms with surface domain see Kharlampovich and Vdovina~\cite[\S1.2, Theorem~1.3]{KharlampovichVdovina2026}. Here the domain is free, the markings matter and the row operations must be realized literally. The theorem numbers for Feldkamp below refer to the arXiv version. We use Nielsen reduction~\cite{Nielsen1924}, free differential calculus~\cite{Fox1953} and subgroup folding~\cite{Stallings1983,KapovichMyasnikov2002}. Two recent subgroup-lattice tools enter our framework directly: Delgado and Silva's presentation of the folded-graph algorithm for join complements and join corank~\cite[Theorem~5.4 and Corollary~5.6]{DelgadoSilva2020}, and Rosenmann and Ventura's finite vertex-identification algorithm for algebraic dependence over subgroups of free groups~\cite[Theorem~4.1 and Proposition~7.3]{RosenmannVentura2024}.

In earlier unpublished project drafts of Theorems~\ref{thm:descent}--\ref{thm:ak3-deficit}, one-step exactness inheritance during dependence descent invoked Theorem~1 of the October 2026 OpenAI preprint on nonsingular equation systems over arbitrary groups~\cite{OpenAINonsingular2026}, the rank-two omitted-tip reduction invoked both~\cite{OpenAINonsingular2026} and Cohen--Rourke~\cite[Main Theorem]{CohenRourke2001} together with subcomplex local indicability, and the $\mathrm{AK}(3)$ deficit theorem invoked Corollary~B of the December 2026 preprint of Bartholdi, Ionin, Kuzminskiy, and Mikhailov~\cite{BIKM2026} (establishing local indicability of connected subcomplexes of contractible two-complexes via~\cite{OpenAINonsingular2026}) together with the Hughes-free division-ring embedding of $\Q[S]$ due to Jaikin-Zapirain and L\'opez-\'Alvarez~\cite[Corollary~6.7]{JaikinLopez2020}. The main theorems here have classical proofs.
\begin{itemize}
\item In Theorem~\ref{thm:descent}, each prospective first failure along a rank-$d$ chain of single-element adjunctions produces a one-relator quotient $B=F(X,t)/\nc{F(X,t)}{q(w)}$ whose relator has $t$-exponent $\pm 1$ and is therefore not a proper power. Classical one-relator local indicability (Brodski{\u{\i}}~\cite{Brodskii1984}, Howie~\cite[Theorem~4.2]{Howie1982}; see Feldkamp~\cite[Theorem~1.7]{Feldkamp2024}) and Howie's solvability theorem for independent equations over locally indicable groups~\cite[Corollary~4.2]{Howie1981} suffice completely.
\item In Theorem~\ref{thm:omitted-tip}, Howie's Freiheitssatz for one-relator products of locally indicable groups~\cite[Theorem~4.3]{Howie1981} replaces both~\cite{OpenAINonsingular2026} and Cohen--Rourke~\cite{CohenRourke2001}, while weakening full exactness to the decidable single-tip isomorphism~\eqref{eq:marked-single-tip}.
\item In Theorem~\ref{thm:ak3-deficit}, working directly in the Hilbert $\vN(S)$-module $\mathcal{Z}=Z^1(S,\ell^2(S))$ via von Neumann dimension additivity and equal-dimension density~\cite[Theorem~1.12 and Lemma~1.13]{Lueck2002} yields $\cd_{\Z}(S)\le 2$ from density of the cellular relator operator and splits $S=L_a*L_b$ from density of principal-cocycle offsets, after which restriction to $N_j\times\langle j^2\rangle\le S$ gives $\cd_{\Z}(N_j)\le 1$ and freeness of $N_j$ by Stallings--Swan~\cite{Stallings1968,Swan1969}.
\end{itemize}

Several unpublished manuscripts from the same project share constructions with this work. We describe the overlap to specify what information is being retained.
\begin{enumerate}
\item \emph{Prescribed two-way and single-direction path responses.} The manuscript \emph{Prescribing both directions of an Andrews--Curtis path} studies these data. When one runs an ordinary path on padded variables in the forward and reverse directions as two fresh experiments, setting \emph{both} the added data letters $Z$ and the added input letters $W$ to $1$ and retaining only the original active outputs over $F(X,T)$, one asks for the minimum number of simultaneously supplied singleton pairs $(z_j;z_j)$ realizing one or two prescribed word lists. In Definition~\ref{def:moves-partners}(3) the state data $Z$ \emph{survive} under tip erasure $p\colon G\twoheadrightarrow F(X,Z)$ while the partner tips $W$ are erased before forming $\lambda$, and in $\beta(P)$ a disjoint partner $Q\in F(Z)^k$ need only present the trivial group rather than consist of singleton pairs.
\item \emph{Block-partner exchange and quantitative move or product costs.} The manuscript \emph{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests} shares row calculus, block exchange and width-zero duals with this work. Block exchange and single-spare stabilization cost models fix move or slide budgets (or impose short-length bounds on the width-zero dual $\lambda|_{X=1}\in F(T)^n$) rather than minimizing partner rank over exact systems of unbounded state width via subgroup join corank.
\item \emph{Specified free factors.} The manuscript \emph{Primitive readings of a specified free factor and ordinary Andrews--Curtis moves} shares the adapted-list comparison argument in Lemma~\ref{lem:compare}. Its criterion searches for a primitive reading of $H\cap\ker p$ over proper free factors $H$ at width zero. Theorem~\ref{thm:omitted-tip} instead tests \emph{one supplied system} $\lambda$ of arbitrary state width $m\ge 0$ along its intersection $L=K\cap F(X,Z,u)$ with a fixed coordinate factor, permits a proper erased image $p(L)<D$, and requires no search over free factors; Proposition~\ref{prop:counterexamples}(3)--(4) confirms that an exact history need not satisfy~\eqref{eq:omitted-tip-hyp}.
\end{enumerate}
The related manuscript \emph{Stable monoid units from loops of row operations} also uses stable units. Our invariant measures ordinary partner rank. Neither the loop data there nor split extensions or marked trees in related project work supply the return-deficit theorem here.

\section{Methodology}\label{sec:methods}

This work is part of a research project directed by Fereydoun Memarzanjany. He carried out editorial review.

AI systems contributed to the mathematical development, proof refinements, literature checks, computational verification, and manuscript preparation:
\begin{enumerate}
\item OpenAI GPT-6.3 Astra (version~6.3 via Codex) contributed the initial project results. An investigation on 26 December 2026 originated the raw half-word return enumeration for $\mathrm{AK}(3)$, identified the five cyclic failure cores through length ten, derived the binomial all-width formulas and sharp inexact bounds ($40$ at width zero and $1140+2880m^2$ with $\Delta_8=16$ at positive width, proved there conditionally on~\cite{BIKM2026,JaikinLopez2020}), and constructed the sharp width-zero witness of lengths $(276,215)$. A subsequent reversible-system study on 30 December 2026 and a synthesis draft on 1 January 2027 formulated the exact-system join-corank identity for $\beta(P)$, the width-one prescribed-projection test, the two-flag reduction $C=X_i=0$, the subgroup-descent and rank-two omitted-tip criteria (initially conditional on~\cite{OpenAINonsingular2026,BIKM2026}), the independent two-sided quotient squeeze for the sharp witness, and Python verification scripts.
\item Two separate OpenAI GPT-6.3 Astra review sessions (version~6.3 via Codex, 1--2 January 2027) audited and strengthened the arguments. The first review supplied the literal ordinary-move realization of normalized traces via~\cite[Theorem~4.1]{Wade2014}, replaced~\cite{OpenAINonsingular2026} in Theorem~\ref{thm:descent} by classical Brodski{\u{\i}}--Howie local indicability and equation solvability~\cite{Howie1981,Howie1982,Brodskii1984}, weakened exactness in Theorem~\ref{thm:omitted-tip} to the decidable single-tip isomorphism~\eqref{eq:marked-single-tip} with the strictness witness of Example~\ref{ex:strict-weakening}, gave the compressed self-contained formulas for the sharp and tiny witnesses, and proposed the unconditional $\ell^2(S)$ Hilbert $\vN(S)$-module proof of Theorem~\ref{thm:ak3-deficit}. The second review independently scrutinized and verified the Hilbert-module proof (including cellular two-cycle elimination, direct-product cohomological dimension descent to Stallings--Swan freeness, and surviving involutions), verified the classical descent and rank-two proofs, independently recomputed the five-core counts via tree recurrences, and isolated the loss in the finite-order-$z$ dimension estimate in Proposition~\ref{prop:finite-order-caveat}.
\item Google Gemini~4 Carbon (version~4, high reasoning effort, 2 January 2027) consolidated the base draft and both mathematical reviews into this unified manuscript, expanded the arguments (including full access-path and shared-edge confluence in Lemma~\ref{lem:compare}, data-multiplication tracking in Proposition~\ref{prop:trace-realization}, target-basis conjugation in the width-zero induction of Theorem~\ref{thm:descent}, and single-step signed-vertex splitting in Proposition~\ref{prop:finite-order-caveat}), checked primary bibliographic locators, and wrote a standalone deterministic Python~3.12.3 verification program for the finite examples.
\item A further OpenAI GPT-6.3 Astra session via Codex (maximum reasoning effort) checked the consolidated argument and sources, clarified the scope of the algorithms, corrected the kernel argument and conjugators, and provided additional Python checks and the printed move certificate.
\end{enumerate}

\emph{Data access, computation, and formal verification scope.} The general results in Sections~\ref{sec:minimum}--\ref{sec:descent} require no computer calculation. In Section~\ref{sec:ak3}, Theorem~\ref{thm:ak3-deficit} and Proposition~\ref{prop:witnesses} combine written proofs with finite word enumerations up to length ten ($8^5=32768$ half-words) and explicit free-group and $A_5$ evaluations on literal strings printed in full in Section~\ref{sec:ak3}; Section~\ref{sec:counterexamples} prints all finite counterexamples explicitly. Section~\ref{sec:checks} describes how to repeat the computations and how the definitions compare with related Lean work. No Lean proof of the main results is supplied.

\section{Adapted lists, exact systems, and minimum partner rank}\label{sec:minimum}

We begin by recording elementary consequences of the three ordinary moves of Definition~\ref{def:moves-partners}(1) over an arbitrary group, followed by the monoid unit equivalence and the full folding comparison of adapted kernel lists.

\begin{lemma}\label{lem:derived}
Let $\mathcal{G}$ be any group and $r\ge 1$. Under ordinary moves $\ac$ in $\mathcal{G}^r$:
\begin{enumerate}
\item For $r\ge 2$ and distinct indices $i\ne j$, one may replace $R_i$ by $R_i R_j^{-1}$, $R_j R_i$, or $R_j^{-1} R_i$ while leaving all other entries fixed, and one may swap $R_i$ and $R_j$ using only inversions and right multiplications. Hence every row permutation in $S_r$ is realized by ordinary moves.
\item For $r\ge 2$, any proper subset of held indices $I\subsetneq\{1,\dots,r\}$, any recipient index $j\notin I$, and any element $w\in\nc{\mathcal{G}}{\{R_i : i\in I\}}$, one may replace $R_j$ by $R_j w$ or $w R_j$ while restoring every entry $R_s$ ($s\ne j$) at the end of the sequence.
\item The relation $\ac$ is an equivalence relation on $\mathcal{G}^r$, and for every group homomorphism $\varphi\colon\mathcal{G}\to\mathcal{H}$, $R\ac R'$ in $\mathcal{G}^r$ implies $\varphi(R)\ac\varphi(R')$ in $\mathcal{H}^r$ entrywise.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), fix $i\ne j$ and write $(u,v)=(R_i,R_j)$ with all other coordinates untouched. Applying $v\mapsto v^{-1}$, $u\mapsto u v^{-1}$, $v^{-1}\mapsto v$ yields $(u v^{-1},v)$; conjugating $u\mapsto u v^{\mp 1}$ by $u\mapsto u^{-1}$ yields $(v^{\pm 1} u,v)$. The eight-step sequence of pure inversions and right multiplications
\begin{equation}\label{eq:swap}
\begin{aligned}
  (u,v) &\mapsto (u^{-1},v) \mapsto (u^{-1},v^{-1}) \mapsto (u^{-1}v^{-1},v^{-1}) \mapsto (vu,v^{-1})\\
        &\mapsto (vu,v^{-1}vu)=(vu,u) \mapsto (vu,u^{-1})\\
        &\mapsto (vuu^{-1},u^{-1})=(v,u^{-1}) \mapsto (v,u)
\end{aligned}
\end{equation}
swaps $u$ and $v$, generating $S_r$.

For~(2), expand $w=\prod_{\nu=1}^M g_\nu R_{i_\nu}^{\varepsilon_\nu} g_\nu^{-1}$ with $i_\nu\in I$, $\varepsilon_\nu\in\{\pm 1\}$, and $g_\nu\in\mathcal{G}$. For $\nu=1,\dots,M$ in order, since $i_\nu\ne j$, conjugate row $i_\nu$ by $g_\nu$, invert row $i_\nu$ if $\varepsilon_\nu=-1$, right-multiply row $j$ by row $i_\nu$, undo the optional inversion on row $i_\nu$, and conjugate row $i_\nu$ by $g_\nu^{-1}$ to restore $R_{i_\nu}$. Left multiplication $w R_j = R_j(R_j^{-1} w R_j)$ follows since $R_j^{-1}w R_j\in\nc{\mathcal{G}}{\{R_i : i\in I\}}$.

For~(3), reflexivity and transitivity are immediate; symmetry holds because the inverse of $R_i\mapsto R_i^{-1}$ is itself, the inverse of $R_i\mapsto g R_i g^{-1}$ is conjugation by $g^{-1}$, and the inverse of $R_i\mapsto R_i R_j$ ($j\ne i$) is $R_i\mapsto R_i R_j^{-1}$ from~(1). Functoriality under $\varphi$ holds step by step because $\varphi(g R_i g^{-1})=\varphi(g)\varphi(R_i)\varphi(g)^{-1}$.
\end{proof}

Recall that across finite balanced presentations $(Y;R)$ ($|Y|=|R|<\infty$, $R$ an ordered tuple in $F(Y)$), stable Andrews--Curtis equivalence $\sac$ is generated by ordinary moves on $R$, row permutations, entrywise transport along free-group isomorphisms $\theta\colon F(Y)\xrightarrow{\sim} F(Y')$, and single-pair stabilization $(Y;R)\leftrightarrow (Y,z;\,R,z)$ ($z\notin Y$). Balanced presentations of the trivial group ($\nc{F(Y)}{R}=F(Y)$) form a commutative monoid $\mathcal{M}_{\mathrm{SAC}}$ under disjoint sum $(Y_1;R_1)\oplus(Y_2;R_2)=(Y_1\sqcup Y_2;\,R_1,R_2)$ with identity $[(\varnothing;())]=[\,(X;X)\,]$.

\begin{lemma}\label{lem:padding-units}
Let $P\in F(X)^n$ ($n\ge 1$) satisfy $\nc{F(X)}{P}=F(X)$.
\begin{enumerate}
\item Every $Q\in F(Z)^k$ ($k\ge 0$) satisfying $P\oplus Q\ac (X,Z)$ in $F(X,Z)^{n+k}$ satisfies $\nc{F(Z)}{Q}=F(Z)$, and for every $k'\ge k$ appending $k'-k$ fresh singleton rows $(z_{k+1},\dots,z_{k'})$ to $Q$ gives a rank-$k'$ disjoint partner $Q'$ with $P\oplus Q'\ac (X,Z')$.
\item In $\mathcal{M}_{\mathrm{SAC}}$, one has $\beta(P)<\infty$ if and only if $[P]$ is a unit of $\mathcal{M}_{\mathrm{SAC}}$. Moreover, a unit $\alpha\in\mathcal{M}_{\mathrm{SAC}}$ equals the identity element if and only if $\alpha^2=\alpha$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), applying the retraction $\pi_X\colon F(X,Z)\twoheadrightarrow F(Z)$ ($X\mapsto 1$, $Z\mapsto Z$) to $P\oplus Q\ac (X,Z)$ gives $(1,\dots,1,Q)\ac (1,\dots,1,Z)$ in $F(Z)^{n+k}$ by Lemma~\ref{lem:derived}(3), whence $\nc{F(Z)}{Q}=\nc{F(Z)}{Z}=F(Z)$. If $P\oplus Q\ac (X,Z)$, extending each move trivially across fresh letters $(z_{k+1},\dots,z_{k'})$ yields $P\oplus(Q,z_{k+1},\dots,z_{k'})\ac (X,Z,z_{k+1},\dots,z_{k'})$.

For~(2), if $P\oplus Q\ac (X,Z)$ then $[P]\cdot[Q]=[P\oplus Q]=[(X,Z)]=1$ in $\mathcal{M}_{\mathrm{SAC}}$ (writing the monoid operation multiplicatively). Conversely, suppose $(X;P)\oplus(Z_0;Q_0)\sac (\varnothing;())$ for some balanced trivial presentation $(Z_0;Q_0)$ of rank $k_0\ge 0$, so $(X,Z_0;\,P\oplus Q_0)\sac (X,Z_0;\,X,Z_0)$. Fix a finite stable path to this basis. Supply all $s$ future births as distinct idle singleton pairs $W$ at the outset. Work throughout in $F(X,Z_0,W)$. Maintain an embedding $\iota$ of the current free group whose ordered generator images, together with the idle and retired letters, form a free basis of this fixed group. A birth activates its unused letter. For a death keep the isolated singleton row and retire its current letter image. All other active rows then belong to the subgroup on the remaining active basis. At an isomorphism $\theta$ replace $\iota$ by $\iota\theta^{-1}$. The represented rows do not change because $\iota\theta^{-1}(\theta A)=\iota(A)$. Transport ordinary moves through $\iota$ and realize row swaps by Lemma~\ref{lem:derived}(1).

The final tuple is a free basis, including every retired letter image. Nielsen transformations (ordinary moves by Lemma~\ref{lem:derived}) take it to $(X,Z_0,W)$. Thus $(Q_0,W)$ is a disjoint partner of rank $k_0+s$ for $P$. Finally, if $\alpha\beta=1$ in $\mathcal{M}_{\mathrm{SAC}}$, then $\alpha=1\Rightarrow\alpha^2=\alpha$, and $\alpha^2=\alpha\Rightarrow \alpha=\alpha(\alpha\beta)=\alpha^2\beta=\alpha\beta=1$.
\end{proof}

\subsection{Comparing adapted kernel lists by Stallings foldings}\label{subsec:adapted}

Let $f_0\colon\mathcal{F}\twoheadrightarrow\mathcal{Q}$ be an epimorphism of finite-rank free groups with $k=\rk(\mathcal{F})-\rk(\mathcal{Q})\ge 0$ and $m_0=\rk(\mathcal{Q})\ge 0$. By Nielsen reduction~\cite{Nielsen1924}, there exists an \emph{$f_0$-adapted free basis} $(r_1,\dots,r_k,c_1,\dots,c_{m_0})$ of $\mathcal{F}$ whose \emph{adapted kernel list} $r=(r_1,\dots,r_k)$ satisfies $f_0(r_i)=1$ ($1\le i\le k$) and whose complementary section $(c_1,\dots,c_{m_0})$ maps under $f_0$ to a free basis of $\mathcal{Q}$; in particular $\ker f_0=\nc{\mathcal{F}}{r_1,\dots,r_k}$. Applying Nielsen moves to $(c_1,\dots,c_{m_0})$ alone shows that one may prescribe $(f_0(c_1),\dots,f_0(c_{m_0}))$ to equal any fixed reference basis of $\mathcal{Q}$ without altering $r$. The next lemma shows that any two $f_0$-adapted kernel lists are related by ordinary moves in $\mathcal{F}^k$, keeping the target basis of any downstream presentation fixed.

\begin{lemma}\label{lem:compare}
Let $f_0\colon\mathcal{F}\twoheadrightarrow\mathcal{Q}$ be an epimorphism of finite-rank free groups with $k=\rk(\mathcal{F})-\rk(\mathcal{Q})\ge 1$. Any two $f_0$-adapted kernel lists of $\mathcal{F}$ satisfy $r\ac r'$ in $\mathcal{F}^k$. Consequently, for every homomorphism $\varphi\colon\mathcal{F}\to\mathcal{H}$, one has $\varphi(r)\ac\varphi(r')$ in $\mathcal{H}^k$.
\end{lemma}
\begin{proof}
Fix a reference free basis $\mathcal{B}_{\mathcal{Q}}=(q_1,\dots,q_{m_0})$ of $\mathcal{Q}$. Consider finite connected based graphs $(\Gamma,v_0)$ equipped with a \emph{marking} isomorphism $\mu\colon\pi_1(\Gamma,v_0)\xrightarrow{\sim}\mathcal{F}$ and an oriented edge labeling $\ell$ assigning to each oriented edge $e$ either a signed letter in $\mathcal{B}_{\mathcal{Q}}^{\pm 1}$ or the empty word $\varepsilon$, with $\ell(\bar{e})=\ell(e)^{-1}$ ($\varepsilon^{-1}=\varepsilon$), such that loop reading satisfies $\ell_*=f_0\circ\mu\colon\pi_1(\Gamma,v_0)\twoheadrightarrow\mathcal{Q}$.

We use two elementary graph reductions $q\colon(\Gamma,v_0)\to(\Gamma',v'_0)$, each decreasing the unoriented edge count $|E_{\mathrm{un}}(\Gamma)|$ by one and satisfying $\ell'_*\circ q_*=\ell_*$:
\begin{enumerate}
\item \emph{Empty-edge contraction or deletion.} Choose an unoriented edge $\{e,\bar{e}\}$ with $\ell(e)=\varepsilon$. If $o(e)\ne t(e)$, contract $\{e,\bar{e}\}$ to a single vertex; then $q_*$ is an isomorphism (rank drop~$0$, nothing recorded). If $o(e)=t(e)=v$ is a loop, delete $\{e,\bar{e}\}$, choose an access path $\gamma$ in $\Gamma'$ from $v_0$ to $v$, and record $\rho=[\gamma e\bar{\gamma}]\in\pi_1(\Gamma,v_0)$. Extending a spanning tree of $\Gamma'$ shows that $\rho\in\Prim(\pi_1(\Gamma,v_0))\cap\ker\ell_*$ belongs to a $q_*$-adapted basis with $\ker q_*=\nc{\pi_1(\Gamma,v_0)}{\rho}$ (rank drop~$1$).
\item \emph{Same-label Stallings fold.} Choose two distinct oriented edges $e_1\ne e_2$ with $o(e_1)=o(e_2)=v$ and $\ell(e_1)=\ell(e_2)\in\mathcal{B}_{\mathcal{Q}}^{\pm 1}$ (note $e_2\ne\bar{e}_1$ because $\ell(\bar{e}_1)=\ell(e_1)^{-1}\ne\ell(e_1)$), and identify $\{e_1,\bar{e}_1\}$ with $\{e_2,\bar{e}_2\}$ and $t(e_1)$ with $t(e_2)$. Any closed path at $v'_0$ in $\Gamma'$ lifts to a closed path at $v_0$ in $\Gamma$ by inserting $\bar{e}_1 e_2$ or $\bar{e}_2 e_1$ (which projects to a backtrack in $\Gamma'$) whenever consecutive edge lifts disagree at the identified endpoints $t(e_1),t(e_2)$, including when $v'_0$ is that identified vertex; hence $q_*\colon\pi_1(\Gamma,v_0)\twoheadrightarrow\pi_1(\Gamma',v'_0)$ is surjective. If $t(e_1)\ne t(e_2)$, one vertex and one unoriented edge are lost, so $\rk(\pi_1(\Gamma'))=\rk(\pi_1(\Gamma))$ and $q_*$ is an isomorphism by Hopficity of finite-rank free groups (rank drop~$0$, nothing recorded). If $t(e_1)=t(e_2)=w$, then $\rk(\pi_1(\Gamma'))=\rk(\pi_1(\Gamma))-1$ (rank drop~$1$). Choose an access path $\gamma$ in $\Gamma$ from $v_0$ to $v$ and record $\rho=[\gamma e_1\bar{e}_2\bar{\gamma}]\in\pi_1(\Gamma,v_0)$. When $w\ne v$, extending $e_2$ to a spanning tree $\mathcal{T}$ of $\Gamma$ makes $q(\mathcal{T})$ a spanning tree of $\Gamma'$ and $\rho$ (up to conjugation from changing $\gamma$ to the $\mathcal{T}$-access path) the Schreier chord of $e_1$ alongside a complementary basis mapping bijectively onto the Schreier basis of $\pi_1(\Gamma',v'_0)$; when $w=v$, replacing the chord of $e_1$ by its right product with the inverse of the chord of $e_2$ yields the same decomposition. Thus $\rho\in\Prim(\pi_1(\Gamma,v_0))\cap\ker\ell_*$ and $\ker q_*=\nc{\pi_1(\Gamma,v_0)}{\rho}$.
\end{enumerate}

Every maximal reduction sequence $\Gamma=\Gamma_0\xrightarrow{q_1}\Gamma_1\to\dots\xrightarrow{q_N}\Gamma_N$ terminates because $|E_{\mathrm{un}}(\Gamma)|$ decreases by one per step. At $\Gamma_N$, no $\varepsilon$-edges remain and $\Gamma_N$ is folded over $\mathcal{B}_{\mathcal{Q}}$, so $\ell_N$ immerses $\Gamma_N$ into the $m_0$-petal rose $R_{\mathcal{B}_{\mathcal{Q}}}$ and $\ell_{N,*}\colon\pi_1(\Gamma_N,v_N)\to\mathcal{Q}$ is injective~\cite[\S4]{KapovichMyasnikov2002}; since $\ell_{0,*}$ and every $q_{j,*}$ are surjective, $\ell_{N,*}$ is an isomorphism of rank $m_0$, so exactly $k=\rk(\mathcal{F})-m_0$ steps drop rank by one. Lifting each recorded loop in step order to $\pi_1(\Gamma_0)\xrightarrow{\sim}\mathcal{F}$ yields an ordered $k$-tuple in $\mathcal{F}^k$.

Along any prefix $\Pi_s=q_s\circ\dots\circ q_1\colon\Gamma_0\to\Gamma_s$, the lifted recorded rows $(\tilde{\rho}_1,\dots,\tilde{\rho}_t)$ normally generate $\ker\Pi_{s,*}$ by induction on $s$. If at step $s+1$ one changes the access path $\gamma$ or swaps the ordered parallel pair $(e_1,e_2)\leftrightarrow(e_2,e_1)$, the recorded loop in $\pi_1(\Gamma_s)$ is inverted or conjugated by some $u\in\pi_1(\Gamma_s)$; lifting $u$ to $\tilde{u}\in\pi_1(\Gamma_0)$, conjugating (and optionally inverting) $\tilde{\rho}_{t+1}$ by $\tilde{u}$ first makes the new lift equal to the old lift modulo $\ker\Pi_{s,*}=\nc{\pi_1(\Gamma_0)}{\tilde{\rho}_1,\dots,\tilde{\rho}_t}$, after which the difference is cleared with $\tilde{\rho}_1,\dots,\tilde{\rho}_t$ held fixed by Lemma~\ref{lem:derived}(2) (or vanishes identically when $t=0$). By the same lifting and held-prefix donation, any ordinary equivalence of suffix lists in $\pi_1(\Gamma_s)^{k-t}$ lifts to $\pi_1(\Gamma_0)^k$ with $(\tilde{\rho}_1,\dots,\tilde{\rho}_t)$ preserved.

We prove by induction on $|E_{\mathrm{un}}(\Gamma)|$ that any two complete reduction sequences from $(\Gamma,v_0)$ produce ordinarily equivalent lists in $\pi_1(\Gamma,v_0)^k$ (for every graph with surjective $\ell_*$, allowing $k\ge 0$). If $|E_{\mathrm{un}}(\Gamma)|=m_0$ is terminal, $k=0$ and the list is empty. For two sequences sharing the same first unoriented reduction---including folding the same parallel pair $\{e_1,e_2\}$ from opposite endpoints $v$ and $w$, which produces the identical quotient $\Gamma_1$ and inverted conjugate recorded loops $[\gamma e_1\bar{e}_2\bar{\gamma}]$ and $[(\gamma e_2)\bar{e}_1 e_2\overline{(\gamma e_2)}]=[\gamma e_2\bar{e}_1\bar{\gamma}]$---apply the induction hypothesis in $\Gamma_1$ and lift. Now suppose the first reductions $\mathrm{op}_1$ and $\mathrm{op}_2$ are distinct. Either they act on disjoint sets of unoriented edges, or both are folds sharing one unoriented edge $\{e_2,\bar{e}_2\}$: with matching orientation ($e_1\sim e_2$ and $e_2\sim e_3$ at $v$ with label $q_j^{\pm 1}$) or opposite orientation ($e_1\sim e_2$ at $v$ with label $q_j^{\pm 1}$ and $\bar{e}_2\sim e_4$ at $t(e_2)$ with label $q_j^{\mp 1}$, where $\{e_4,\bar{e}_4\}\ne\{e_1,\bar{e}_1\}$). In every case each operation remains valid after the other and both orders identify the exact same vertices and oriented edges, producing an identical two-step quotient $Q_{12}\colon\Gamma\to\Gamma''$ of total rank drop $r_{12}=\rk(\pi_1(\Gamma))-\rk(\pi_1(\Gamma''))\in\{0,1,2\}$:
\begin{itemize}
\item If $r_{12}=0$, neither step records a row.
\item If $r_{12}=1$, each two-step order records a single primitive element of $\pi_1(\Gamma,v_0)$ normally generating $\ker Q_{12,*}$. By Magnus's normal-closure theorem for one-relator quotients of free groups~\cite{Magnus1930} (recalled in~\cite[Theorem~1.1]{BogopolskiSviridov2008}), any two elements normally generating $\ker Q_{12,*}$ in the free group $\pi_1(\Gamma,v_0)$ are conjugate up to inversion, hence related by ordinary moves on that single prefix row.
\item If $r_{12}=2$ (so $k\ge 2$), both $\mathrm{op}_1$ and $\mathrm{op}_2$ already drop rank by one on $\Gamma$, recording $\rho_1,\rho_2\in\pi_1(\Gamma,v_0)$. Performing $\mathrm{op}_1$ first ($q_1\colon\Gamma\to\Gamma_1$) maps $\rho_2$ to a signed conjugate in $\pi_1(\Gamma_1)$ of the second-step recorded loop (the remaining edge pair has the same image and any change of access path conjugates its loop, so both normally generate the step kernel $\ker(\Gamma_1\to\Gamma'')$), so lifting yields $(\rho_1,\rho_2)$ up to row-$2$ inversion/conjugation and donation modulo $\nc{\pi_1(\Gamma)}{\rho_1}$; performing $\mathrm{op}_2$ first yields $(\rho_2,\rho_1)$ up to ordinary moves, and the swap~\eqref{eq:swap} joins $(\rho_1,\rho_2)$ to $(\rho_2,\rho_1)$.
\end{itemize}
Appending one common completion from $\Gamma''$ (with identical lifts to $\pi_1(\Gamma,v_0)$ unaffected by the prefix moves) and applying induction on $\Gamma_1$ and $\Gamma'_1$ establishes confluence for fixed $(\Gamma,v_0)$.

To compare distinct free bases of $\mathcal{F}$, associate to any ordered basis $B=(g_1,\dots,g_{d_0})$ of $\mathcal{F}$ the marked bouquet $\Gamma(B)$ whose $i$-th petal at $v_0$ (marked $g_i$) consists of an initial empty edge $e_{i,0}$ ($\ell(e_{i,0})=\varepsilon$) followed by a subdivided path spelling the freely reduced word $w_i$ of $f_0(g_i)$ over $\mathcal{B}_{\mathcal{Q}}^{\pm 1}$. Permuting $B$ leaves $\Gamma(B)$ unchanged; inverting $g_1\mapsto g_1^{-1}$ reverses petal~$1$, and contracting the non-loop $e_{1,0}$ in both graphs when $w_1\ne\varepsilon$ yields the identical marked graph (while for $w_1=\varepsilon$ it inverts the empty loop $e_{1,0}$). For an elementary Nielsen product $B'=(g_1 g_2,g_2,\dots,g_{d_0})$, form an intermediate marked graph $\widehat{\Gamma}$ by replacing petal~$1$ of $\Gamma(B')$ with $e_{1,0}\cdot w_1\cdot e_{\mathrm{seam}}\cdot w_2$ ($\ell(e_{\mathrm{seam}})=\varepsilon$), marked $g_1 g_2$:
\begin{itemize}
\item Contracting the non-loop $e_{\mathrm{seam}}$ in $\widehat{\Gamma}$ and folding all cancelling adjacent inverse letters at the $w_1\cdot w_2$ junction outward drops rank by zero at every fold (because $e_{1,0}$ keeps the start of $w_1$ distinct from $v_0$), yielding $\Gamma(B')$ with at most one hanging tree $H_z$ attached at a single vertex. Because any complete reduction of $\Gamma(B')$ reaches rank $m_0$ and $\Gamma(B')$ without $H_z$ already surjects onto $\mathcal{Q}$ (forcing rank at least $m_0$ throughout), folding $H_z$ into the core causes zero rank drops, so $\widehat{\Gamma}$ and $\Gamma(B')$ produce ordinarily equivalent lists.
\item Conversely, if $w_2\ne\varepsilon$, folding the terminal $w_2$-segment of petal~$1$ in $\widehat{\Gamma}$ backwards from $v_0$ against the $w_2$-segment of petal~$2$ uses $e_{\mathrm{seam}}$ and $e_{2,0}$ to keep endpoints distinct throughout (rank drop~$0$), and then contracting the non-loop edges $e_{\mathrm{seam}}$ and $e_{2,0}$ yields the exact marked graph obtained from $\Gamma(B)$ by contracting $e_{2,0}$. If $w_2=\varepsilon$, petal~$2$ is a single empty loop marked $g_2$ in both $\Gamma(B)$ and $\widehat{\Gamma}$; deleting it first records $g_2$ as row~$1$ in both lists, and contracting $e_{\mathrm{seam}}$ leaves identical remaining graphs whose markings differ only by $g_1\mapsto g_1 g_2$, altering subsequent lifted rows only modulo $\nc{\mathcal{F}}{g_2}$ (cleared by held row~$1$).
\end{itemize}
By Nielsen generation of $\Aut(\mathcal{F})$~\cite{Nielsen1924}, $\Gamma(B)$ yields the same ordinary equivalence class in $\mathcal{F}^k$ for all bases $B$. On any $f_0$-adapted basis $B_{\mathrm{ad}}=(r_1,\dots,r_k,c_1,\dots,c_{m_0})$ with $f_0(c_j)=q_j$, deleting the $k$ empty loops $e_{1,0},\dots,e_{k,0}$ first and contracting $e_{k+1,0},\dots,e_{d_0,0}$ to $R_{\mathcal{B}_{\mathcal{Q}}}$ records $(r_1,\dots,r_k)$ directly. Lemma~\ref{lem:derived}(3) gives the final assertion.
\end{proof}

\subsection{Intermediate subgroups of rank \texorpdfstring{$d$}{d} and proof of Theorem~\ref{thm:min}}\label{subsec:proof-min}

Return to the setting of Definition~\ref{def:moves-partners}: $P=(P_1,\dots,P_n)\in F(X)^n$ satisfies $\nc{F(X)}{P}=F(X)$, $D=F(X,Z)$ ($|Z|=m\ge 0$), $G=D*F(T)$ ($|T|=n$, $d=2n+m$), and $\lambda=(\lambda_1,\dots,\lambda_{n+m})\in G^{n+m}$ is admissible ($p(\lambda)=(X,Z)$, $f(\lambda)=1$). Abelianizing $\nc{F(X)}{P}=F(X)$ shows that the $n\times n$ exponent-sum matrix $E_P\in M_n(\Z)$ of $P$ is unimodular ($\det E_P=\pm 1$).

\begin{lemma}\label{lem:intermediate-rank}
Let $\lambda\in G^{n+m}$ be an admissible system of width $m\ge 0$ for $P$, and set $K=\langle X,\lambda\rangle\le G$.
\begin{enumerate}
\item The $d$-tuple $(X,\lambda)$ is a free basis of $K$; in particular $\rk(K)=d$, and every subgroup $J\le G$ containing $K$ satisfies $\rk(J)\ge d$.
\item For every subgroup $K\le J\le G$ with $\rk(J)=d$, the inclusions $K\hookrightarrow J\hookrightarrow G$ induce integral abelianization isomorphisms $K_{\mathrm{ab}}\xrightarrow{\sim} J_{\mathrm{ab}}\xrightarrow{\sim} G_{\mathrm{ab}}\cong\Z^d$, and $p(J)=D$.
\item For every $K\le J\le G$ with $\rk(J)=d$, let $T_J\in(\ker p|_J)^n$ be an adapted kernel list for the epimorphism $p|_J\colon J\twoheadrightarrow D$, and put $P_J=f(T_J)\in F(X)^n$. Then $P_J$ is well-defined up to ordinary moves in $F(X)^n$, satisfies $\nc{F(X)}{P_J}=F(X)$, and obeys $P_K\ac X$ and $P_G\ac P$. In particular, $K=G$ implies $P\ac X$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), evaluate $(p,f)_{\mathrm{ab}}\colon G_{\mathrm{ab}}\to D_{\mathrm{ab}}\oplus F(X)_{\mathrm{ab}}\cong\Z^{n+m}\oplus\Z^n$. On the ambient basis $([X],[Z],[T])$ of $G_{\mathrm{ab}}\cong\Z^d$, $(p,f)_{\mathrm{ab}}$ sends $[X]\mapsto([X],0;[X])$, $[Z]\mapsto(0,[Z];0)$, and $[T]\mapsto(0,0;E_P[X])$, which is unimodular since $\det E_P=\pm 1$. Meanwhile $(p,f)_{\mathrm{ab}}$ maps $X$ to $([X],0;[X])$ and $\lambda$ to $([X],[Z];0)$, visibly a $\Z$-basis of $D_{\mathrm{ab}}\oplus F(X)_{\mathrm{ab}}\cong\Z^d$. Thus $(X,\lambda)$ maps to a $\Z$-basis of $G_{\mathrm{ab}}$, so $K_{\mathrm{ab}}\to G_{\mathrm{ab}}$ is surjective, forcing $\rk(K)\ge d$; since $K$ has $d$ generators, $\rk(K)=d$ and $(X,\lambda)$ is a free basis of $K$ by Hopficity. Any overgroup $J\supseteq K$ satisfies $J_{\mathrm{ab}}\twoheadrightarrow G_{\mathrm{ab}}\cong\Z^d$, whence $\rk(J)\ge d$.

For~(2), when $\rk(J)=d$ we have $J_{\mathrm{ab}}\cong\Z^d$, and the surjective homomorphism $J_{\mathrm{ab}}\twoheadrightarrow G_{\mathrm{ab}}\cong\Z^d$ between free abelian groups of equal finite rank $d$ is an isomorphism; since $K_{\mathrm{ab}}\to G_{\mathrm{ab}}$ is also an isomorphism, so is $K_{\mathrm{ab}}\to J_{\mathrm{ab}}$. Moreover $D=\langle X,Z\rangle=\langle p(\lambda)\rangle\subseteq p(K)\subseteq p(J)\subseteq D$, so $p(J)=D$.

For~(3), well-definedness of $P_J=f(T_J)$ up to $\ac$ in $F(X)^n$ follows immediately from Lemma~\ref{lem:compare} applied to $p|_J\colon J\twoheadrightarrow D$ and $\varphi=f|_J\colon J\to F(X)$ (noting $\rk(J)-\rk(D)=d-(n+m)=n\ge 1$). For each $1\le i\le n$, the element $x_i\lambda_i^{-1}\in K\le J$ satisfies $p(x_i\lambda_i^{-1})=x_i x_i^{-1}=1$, so $x_i\lambda_i^{-1}\in\ker(p|_J)=\nc{J}{T_J}$; applying $f$ gives $x_i=f(x_i\lambda_i^{-1})\in\nc{F(X)}{P_J}$, whence $\nc{F(X)}{P_J}=F(X)$. At $J=K$, $(x_1\lambda_1^{-1},\dots,x_n\lambda_n^{-1};\ \lambda_1,\dots,\lambda_{n+m})$ is obtained from the free basis $(X,\lambda)$ of $K$ by elementary Nielsen right multiplications and satisfies $p(x_i\lambda_i^{-1})=1$ and $p(\lambda)=(X,Z)$, so $(x_1\lambda_1^{-1},\dots,x_n\lambda_n^{-1})$ is itself a $p|_K$-adapted kernel list with $f$-image $(x_1,\dots,x_n)=X$; hence $P_K\ac X$. At $J=G$, $(T;X,Z)$ is a $p$-adapted basis of $G=D*F(T)$ with $f(T)=P$, so $P_G\ac P$. If $K=G$, transitivity gives $P\ac P_G=P_K\ac X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min}]
\emph{\textup{(1)(a)} $\implies$ \textup{(1)(b)}.} Suppose $P\oplus Q\ac (X,Z)$ in $F(X,Z)^{n+k}$, where $|Z|=k\ge 0$ and $\nc{F(Z)}{Q}=F(Z)$ by Lemma~\ref{lem:padding-units}(1). Form $\widehat{G}=F(X,Z,T,W)$ with $|T|=n$ and $|W|=k$, and run the ordinary move sequence carrying $(P,Q)$ to $(X,Z)$ on the formal row tuple $(T,W)\in\widehat{G}^{n+k}$ with data conjugators in $F(X,Z)$ held fixed. Let $E=(E_1,\dots,E_{n+k})\in\widehat{G}^{n+k}$ be the resulting tuple. Because each move is a Nielsen transformation fixing $(X,Z)$, $(X,Z,E)$ is a free basis of $\widehat{G}$; erasing $(T,W)\mapsto(1,1)$ sends $(T,W)$ and hence $E$ to $(1,\dots,1)$, while evaluating $(T,W)\mapsto(P,Q)$ sends $E$ to $(X,Z)$ by Lemma~\ref{lem:derived}(3). Writing $(d_1,\dots,d_{n+k})=(X,Z)$, put $\widehat{\lambda}_i=d_i E_i^{-1}\in\widehat{G}$ ($1\le i\le n+k$). Then $(X,Z,\widehat{\lambda})$ is also a free basis of $\widehat{G}$, erasing $(T,W)\mapsto(1,1)$ maps $\widehat{\lambda}$ to $(X,Z)$, and evaluating $(T,W)\mapsto(P,Q)$ maps $\widehat{\lambda}$ to $1$. Consequently $\widehat{G}/\nc{\widehat{G}}{\widehat{\lambda}}\xrightarrow{\sim} F(X,Z)$ via evaluation, identifying $(T,W)$ with $(P(X),Q(Z))$. Imposing $W=1$ further imposes $Q(Z)=1$ on $F(X,Z)$, leaving $F(X,Z)/\nc{F(X,Z)}{Q(Z)}=F(X)*(F(Z)/\nc{F(Z)}{Q})=F(X)$ with $Z=1$ and $T=P(X)$. Equivalently, projecting $\pi_W\colon\widehat{G}\twoheadrightarrow G=F(X,Z,T)$ ($W\mapsto 1$, fixing $X,Z,T$) first defines $\lambda=\pi_W(\widehat{\lambda})\in G^{n+k}$, which satisfies $p(\lambda)=(X,Z)$, $f(\lambda)=1$, $G/\nc{G}{\lambda}\cong\widehat{G}/\nc{\widehat{G}}{\widehat{\lambda},W}\cong F(X)$ via $\bar{f}$ (exactness), and $\langle K,Z\rangle=\langle X,Z,\lambda\rangle=\pi_W(\langle X,Z,\widehat{\lambda}\rangle)=\pi_W(\widehat{G})=G$. At $k=0$, $Z=W=\varnothing$ and $(X,\lambda)=(X,\widehat{\lambda})$ is a free basis of $G$, so $\lambda$ is reversible.

\emph{\textup{(1)(b)} $\implies$ \textup{(1)(c)}.} Immediate with $m=k$, since $\langle K,Z\rangle=G$ witnesses $\crk^G(K)\le |Z|=k$.

\emph{\textup{(1)(c)} $\implies$ \textup{(1)(a)}.} Let $\lambda\in G^{n+m}$ ($m\ge 0$) be an exact admissible system with $e=\crk^G(K)\le k$. By Lemma~\ref{lem:padding-units}(1) it suffices to construct a disjoint partner of rank $e$. More generally, let $K\le J\le G$ be any subgroup of rank $d=2n+m$ for which $f|_J$ induces an isomorphism $J/\nc{J}{\lambda}\xrightarrow{\sim} F(X)$ (at $J=K$, $(X,\lambda)$ is a free basis of $K$ by Lemma~\ref{lem:intermediate-rank}(1), so $K/\nc{K}{\lambda}\cong F(X)$ automatically), and let $g_1,\dots,g_e\in G$ satisfy $\langle J,g_1,\dots,g_e\rangle=G$. If $e=0$, then $J=G$, so $P\ac P_G=P_J$ by Lemma~\ref{lem:intermediate-rank}(3); at $J=K$ this gives $P\ac P_K\ac X$, so $\beta(P)=0\le k$.

From here on the auxiliary letters $t_i$ in a free product are fresh, distinct from all tips in $T$ even when the same indices are used. Assume now $e\ge 1$. Form $E=J*F(t_1,\dots,t_e)$ of rank $d+e$, and define epimorphisms $\alpha\colon E\twoheadrightarrow G$ and $q\colon E\twoheadrightarrow F(X,t_1,\dots,t_e)$ by
\begin{equation}\label{eq:alpha-q}
  \alpha|_J = \mathrm{incl}_{J\hookrightarrow G},\quad \alpha(t_i)=g_i,\qquad
  q|_J = f|_J,\quad q(t_i) = t_i f(g_i)\quad (1\le i\le e).
\end{equation}
Because $J/\nc{J}{\lambda}\xrightarrow{\sim} F(X)$ via $f|_J$ and $t_i\mapsto t_i f(g_i)$ is an automorphism of $F(X,t_1,\dots,t_e)$ over $F(X)$, we have $\ker q=\nc{E}{\lambda}$. Moreover, if $\pi_t\colon F(X,t)\twoheadrightarrow F(X)$ deletes $t_1,\dots,t_e$ ($t_i\mapsto 1$, fixing $X$), then $(\pi_t\circ q)|_J=f|_J=(f\circ\alpha)|_J$ and $(\pi_t\circ q)(t_i)=f(g_i)=(f\circ\alpha)(t_i)$, so $\pi_t\circ q=f\circ\alpha\colon E\to F(X)$. Let $w=(w_1,\dots,w_e)\in E^e$ be an $\alpha$-adapted kernel list of $E$, so $\ker\alpha=\nc{E}{w}$. Then $q$ and $\alpha$ induce marked isomorphisms
\[
  F(X,t)/\nc{F(X,t)}{q(w)} \cong E/\nc{E}{\lambda,w} \cong G/\nc{G}{\lambda} = S \xrightarrow[\bar{f}]{\sim} F(X),
\]
where the composite $F(X,t)/\nc{F(X,t)}{q(w)}\xrightarrow{\sim} F(X)$ comes from $f\circ\alpha=\pi_t\circ q$ and is therefore induced by $\pi_t$. Hence $\nc{F(X,t)}{q(w)}=\ker\pi_t=\nc{F(X,t)}{t_1,\dots,t_e}$.

Now compare two adapted kernel lists of length $n+e$ for $p\circ\alpha\colon E\twoheadrightarrow D$:
\begin{itemize}
\item First, let $(T_J;B_J)$ be a $p|_J$-adapted basis of $J$ with $f(T_J)=P_J$. Since $p(\lambda)=(X,Z)$ is a free basis of $D$, $p|_{\langle\lambda\rangle}\colon\langle\lambda\rangle\xrightarrow{\sim} D$ is an isomorphism; for each $1\le i\le e$, let $h_i\in\langle\lambda\rangle\le K\le J$ be the unique element with $p(h_i)=p(g_i)$. Then $(T_J, t_1 h_1^{-1},\dots,t_e h_e^{-1};\ B_J)$ is a $p\alpha$-adapted basis of $E=J*F(t)$. Because $h_i\in\langle\lambda\rangle\le\ker f$, $q(h_i)=1$ and $q(t_i h_i^{-1})=t_i f(g_i)$. Since $\nc{F(X)}{P_J}=F(X)$ and $f(g_i)\in F(X)$, holding $P_J$ and donating via Lemma~\ref{lem:derived}(2) gives $(P_J,t_1 f(g_1),\dots,t_e f(g_e))\ac (P_J,t_1,\dots,t_e)$ in $F(X,t)^{n+e}$.
\item Second, let $\sigma\colon G\hookrightarrow E$ be a free-basis section of $\alpha$ complementing $w$, so $(w_1,\dots,w_e;\,\sigma(T),\sigma(X),\sigma(Z))$ is a free basis of $E$. Permuting $\sigma(T)$ before $w$ gives a $p\alpha$-adapted kernel list $(\sigma(T),w)$ of $E$, whose $q$-image is $(q(\sigma(T)),q(w))\in F(X,t)^{n+e}$. Because $\pi_t(q(\sigma(T)))=f(\alpha(\sigma(T)))=f(T)=P$, each entry of $q(\sigma(T))$ agrees with $P$ modulo $\ker\pi_t=\nc{F(X,t)}{q(w)}$; holding $q(w)$ and donating into the first $n$ rows gives $(q(\sigma(T)),q(w))\ac (P,q(w))$. Next, since $\nc{F(X)}{P}=F(X)$, $\nc{F(X,t)}{P}$ is the kernel of deleting $X\mapsto 1$ in $F(X,t)$; holding $P$ and donating into the last $e$ rows clears $X$ from $q(w)$, giving $(P,q(w))\ac P\oplus Q$ where $Q=q(w)|_{X=1}\in F(t)^e$.
\end{itemize}
Applying Lemma~\ref{lem:compare} to $p\alpha\colon E\twoheadrightarrow D$ and $\varphi=q\colon E\to F(X,t)$ proves
\begin{equation}\label{eq:partner-split}
  (P_J,\,t_1,\dots,t_e) \ac P\oplus Q \quad\text{in }F(X,t)^{n+e},\qquad Q = q(w)|_{X=1}\in F(t)^e.
\end{equation}
Taking $J=K$, where $P_K\ac X$ by Lemma~\ref{lem:intermediate-rank}(3), gives $(X,t_1,\dots,t_e)\ac (P_K,t_1,\dots,t_e)\ac P\oplus Q$, proving~(1)(a).

Assertion~(2) follows immediately from~(1), and in~(3) we already showed $P\ac X\Rightarrow\text{reversible}$ in~(1)(a)$\Rightarrow$(1)(b) at $k=0$, while any reversible width-zero system satisfies $K=\langle X,\lambda\rangle=G$, giving $P\ac X$ by Lemma~\ref{lem:intermediate-rank}(3).
\end{proof}

\begin{remark}\label{rem:elementary-dual}
Any exact width-$m$ system $\lambda\in G^{n+m}$ trivially gives an elementary disjoint partner of rank $n+m$ without computing $\crk^G(K)$: in $G=F(X,Z,T)$ with basis tuple $(X,Z,T)$, holding $T$ changes $(X,Z)$ to $\lambda$ (since $p(\lambda)=(X,Z)$), holding $\lambda$ changes $T$ to $P(X)$ (since $\nc{G}{\lambda}=\ker f$ and $f(T)=P(X)$), and holding $P(X)$ erases $X$ from $\lambda$ to yield $P\oplus\lambda|_{X=1}$ on $X\sqcup(Z,T)$ after permuting rows. At width $m=0$, $\lambda|_{X=1}\in F(T)^n$ is the classical rank-$n$ dual tuple. Identity~\eqref{eq:partner-split} improves this rank-$(n+m)$ bound to $\crk^G(K)\le n+m$.
\end{remark}

\section{Normalized traces and prescribed projections}\label{sec:projections}

Before proving the projection-lifting criteria, we show that under our ordinary-move convention (which allows arbitrary data-word conjugators), every normalized trace is realized \emph{literally} on formal rows by ordinary moves, removing the distinction between existence of a normalized trace and existence of a formal ordinary-move circuit.

\begin{proposition}\label{prop:trace-realization}
Let $D_0$ and $T_0=(\tau_1,\dots,\tau_r)$ ($r\ge 1$) be disjoint finite alphabets, and let $p_0\colon F(D_0,T_0)\twoheadrightarrow F(D_0)$ fix $D_0$ pointwise and send $T_0\mapsto 1$. Every automorphism $\Phi\in\Aut(F(D_0,T_0))$ fixing $D_0$ pointwise and satisfying $p_0\circ\Phi=p_0$ satisfies
\[
  (\tau_1,\dots,\tau_r) \ac \bigl(\Phi(\tau_1),\dots,\Phi(\tau_r)\bigr) \quad\text{in }F(D_0,T_0)^r
\]
via a finite sequence of ordinary moves whose conjugators lie in $F(D_0)$. Conversely, executing any finite sequence of ordinary moves on $T_0$ with conjugators in $F(D_0)$ defines such an automorphism $\Phi$.
\end{proposition}
\begin{proof}
The converse holds because inverting $\tau_i$, right-multiplying $\tau_i$ by $\tau_j$ ($j\ne i$), and conjugating $\tau_i$ by $g\in F(D_0)$ are automorphisms of $F(D_0,T_0)$ fixing $D_0$ pointwise and preserving $\ker p_0$ (hence $p_0$).

For the forward implication, since $\Phi$ belongs to the pointwise stabilizer $\mathrm{Fix}(D_0)\le\Aut(F(D_0,T_0))$, Wade's folding generation theorem~\cite[Theorem~4.1]{Wade2014} expresses $\Phi$ as a finite composition of Whitehead automorphisms of $F(D_0,T_0)$ fixing $D_0$ pointwise. Decomposing each Whitehead automorphism in $\mathrm{Fix}(D_0)$ into elementary two-letter operations connects the initial active basis $B^{(0)}=(\tau_1,\dots,\tau_r)$ (where $(D_0,B^{(s)})$ is a free basis of $F(D_0,T_0)$ at every step $s$) to $B^{(M)}=(\Phi(\tau_1),\dots,\Phi(\tau_r))$ by a finite chain of operations changing only the active $r$-tuple $w=(w_1,\dots,w_r)$:
\begin{enumerate}
\item right data multiplication $w_i\mapsto w_i d$ ($d\in D_0^{\pm 1}$);
\item left data multiplication $w_i\mapsto d w_i$ ($d\in D_0^{\pm 1}$);
\item active inversion $w_i\mapsto w_i^{-1}$;
\item active transposition swapping $w_i$ and $w_j$ ($i\ne j$, when $r\ge 2$); and
\item active right product $w_i\mapsto w_i w_j$ ($i\ne j$, when $r\ge 2$).
\end{enumerate}
For any word $u\in F(D_0,T_0)$, define its $p_0$-normalized tracking word $\mathcal{D}(u)=u\,p_0(u)^{-1}\in\ker p_0$. At each step, we check how $\mathcal{D}(w)=(\mathcal{D}(w_1),\dots,\mathcal{D}(w_r))$ transforms:
\begin{itemize}
\item Under $w_i\mapsto w_i d$ ($d\in F(D_0)$), $p_0(w_i d)=p_0(w_i)d$, so $\mathcal{D}(w_i d)=(w_i d)(p_0(w_i)d)^{-1}=\mathcal{D}(w_i)$ is unchanged.
\item Under $w_i\mapsto d w_i$ ($d\in F(D_0)$), $p_0(d w_i)=d p_0(w_i)$, so $\mathcal{D}(d w_i)=d w_i p_0(w_i)^{-1} d^{-1}=\Cj{d}{\mathcal{D}(w_i)}$, a single conjugation of row $i$ by $d\in F(D_0)$.
\item Under $w_i\mapsto w_i^{-1}$, $p_0(w_i^{-1})=p_0(w_i)^{-1}$, so
\[
  \mathcal{D}(w_i^{-1}) = w_i^{-1} p_0(w_i) = p_0(w_i)^{-1}\bigl(w_i p_0(w_i)^{-1}\bigr)^{-1} p_0(w_i) = \Cj{p_0(w_i)^{-1}}{\bigl(\mathcal{D}(w_i)^{-1}\bigr)},
\]
realized by inverting row $i$ and conjugating row $i$ by $p_0(w_i)^{-1}\in F(D_0)$.
\item Swapping $w_i$ and $w_j$ ($i\ne j$) swaps $\mathcal{D}(w_i)$ and $\mathcal{D}(w_j)$, realized without conjugations by~\eqref{eq:swap}.
\item Under $w_i\mapsto w_i w_j$ ($i\ne j$), $p_0(w_i w_j)=p_0(w_i)p_0(w_j)$, so
\[
  \mathcal{D}(w_i w_j) = w_i w_j p_0(w_j)^{-1} p_0(w_i)^{-1} = \mathcal{D}(w_i)\,\Cj{p_0(w_i)}{\mathcal{D}(w_j)},
\]
realized by conjugating donor row $j$ by $p_0(w_i)\in F(D_0)$, right-multiplying row $i$ by row $j$, and conjugating row $j$ by $p_0(w_i)^{-1}\in F(D_0)$ to restore $\mathcal{D}(w_j)$.
\end{itemize}
Because $p_0(\tau_i)=1$ initially and $p_0(\Phi(\tau_i))=p_0(\tau_i)=1$ at termination, we have $\mathcal{D}(B^{(0)})=(\tau_1,\dots,\tau_r)$ and $\mathcal{D}(B^{(M)})=(\Phi(\tau_1),\dots,\Phi(\tau_r))$, completing the proof.
\end{proof}

We now characterize when a given admissible system $\lambda\in G^{n+m}$ ($m\ge 1$) lifts to a normalized trace solving $P\oplus Q$ for a specified normally generating partner $Q\in F(Z)^m$. When $\langle K,Z\rangle=G$, define $E=K*F(t_1,\dots,t_m)$ and two epimorphisms
\begin{equation}\label{eq:lift-maps}
\begin{aligned}
  \alpha\colon E\twoheadrightarrow G,\qquad &\alpha|_K=\mathrm{incl}_{K\hookrightarrow G},\quad \alpha(t_j)=z_j,\\
  q\colon E\twoheadrightarrow F(X,Z),\qquad &q|_K=f|_K,\quad q(t_j)=z_j,
\end{aligned}
\end{equation}
noting that $f(z_j)=1$ so $q$ agrees with~\eqref{eq:alpha-q} after renaming $(t_1,\dots,t_m)\mapsto(z_1,\dots,z_m)$ in the target.

\begin{proposition}\label{prop:general-lift}
Let $P\in F(X)^n$ ($n\ge 1$) satisfy $\nc{F(X)}{P}=F(X)$, let $Q\in F(Z)^m$ ($m\ge 1$) satisfy $\nc{F(Z)}{Q}=F(Z)$, and let $\lambda\in G^{n+m}$ be an admissible width-$m$ system for $P$. Then $\lambda$ equals $\pi_W\bigl(d_1\Phi(\tau_1)^{-1},\dots,d_{n+m}\Phi(\tau_{n+m})^{-1}\bigr)$ for some normalized trace $\Phi\in\Aut(F(X,Z,T,W))$ solving $P\oplus Q$ (where $(d_1,\dots,d_{n+m})=(X,Z)$, $(\tau_1,\dots,\tau_{n+m})=(T,W)$, and $\pi_W$ sends $W\mapsto 1$) if and only if $\langle K,Z\rangle=G$ and an $\alpha$-adapted kernel list $w=(w_1,\dots,w_m)\in E^m$ for~\eqref{eq:lift-maps} satisfies
\begin{equation}\label{eq:general-lift-cond}
  q(w) \ac Q \quad\text{in }F(X,Z)^m.
\end{equation}
\end{proposition}
\begin{proof}
Suppose first that $\Phi\in\Aut(\widehat{G})$ ($\widehat{G}=F(X,Z,T,W)$) is a normalized trace solving $P\oplus Q$ whose $W$-erased list $\widehat{\lambda}_i=d_i\Phi(\tau_i)^{-1}$ projects under $\pi_W\colon\widehat{G}\twoheadrightarrow G$ to $\lambda$. As in the proof of Theorem~\ref{thm:min}, $(X,Z,\widehat{\lambda})$ is a free basis of $\widehat{G}$, so $\langle K,Z\rangle=\pi_W(\widehat{G})=G$. Identify $E=K*F(t_1,\dots,t_m)$ with $\widehat{G}$ via the isomorphism $\iota\colon E\xrightarrow{\sim}\widehat{G}$ sending the free basis $(X,t,\lambda)$ of $E$ (Lemma~\ref{lem:intermediate-rank}(1)) to the free basis $(X,Z,\widehat{\lambda})$ of $\widehat{G}$. Under $\iota$, $\alpha\colon E\twoheadrightarrow G$ becomes $\pi_W\colon\widehat{G}\twoheadrightarrow G$ (since both send $(X,t,\lambda)\leftrightarrow(X,Z,\widehat{\lambda})$ to $(X,Z,\lambda)$), and $q\colon E\twoheadrightarrow F(X,Z)$ becomes full evaluation $\widehat{f}_{P\oplus Q}\colon\widehat{G}\twoheadrightarrow F(X,Z)$ sending $(T,W)\mapsto(P,Q)$ and fixing $(X,Z)$ (since $\widehat{f}_{P\oplus Q}(\widehat{\lambda})=1=q(\lambda)$). In $\widehat{G}$, $(W;\,X,Z,T)$ is a $\pi_W$-adapted free basis with killed list $W$ satisfying $\widehat{f}_{P\oplus Q}(W)=Q$. Pulling back along $\iota$ gives an $\alpha$-adapted kernel list $w_0=\iota^{-1}(W)$ of $E$ with $q(w_0)=Q$, so $q(w)\ac q(w_0)=Q$ in $F(X,Z)^m$ for every $\alpha$-adapted kernel list $w$ of $E$ by Lemma~\ref{lem:compare}.

Conversely, suppose $\langle K,Z\rangle=G$ and~\eqref{eq:general-lift-cond} holds. We first construct an $\alpha$-adapted free basis of $E$ that \emph{retains $(X,t)$ explicitly}:
\[
  (X,t,U,w) = (x_1,\dots,x_n,t_1,\dots,t_m,U_1,\dots,U_n,w_1,\dots,w_m),
\]
where $\alpha(U)=T$ and $\alpha(w)=1$. Indeed, build the based bouquet $\Gamma_0$ over $(X,Z,T)$ whose first $n+m$ petals are single-edge loops labelled $(X,Z)=\alpha(X,t)$ and whose remaining $n+m$ petals spell the freely reduced words $\lambda$ in $G=F(X,Z,T)$ (each nonempty since $p(\lambda)=(X,Z)$), and fold $\Gamma_0$ to the single-vertex rose $R_{(X,Z,T)}$ (reached because $\langle X,Z,\lambda\rangle=\langle K,Z\rangle=G$). Because the $n+m$ single-edge loops for $(X,Z)$ carry distinct basis labels at the basepoint, no two of them ever fold together; whenever a non-retained edge folds with one of them or with another edge, we keep the $(X,Z)$-loops embedded, and at every rank-one parallel-edge drop we delete an edge lying \emph{outside} those $(X,Z)$-loops to split off its primitive killed loop. Reversing the folds from the terminal rose $(X,Z,T)$ lifts $T$ to $U\in E^n$ alongside the $m$ recorded killed generators $w\in E^m$, keeping $(X,t)$ untouched as basis elements with $\alpha(U)=T$ and $\alpha(w)=1$.

By Lemma~\ref{lem:compare}, $q(w)\ac Q$ in $F(X,Z)^m$ holds for this $w$. Lift every conjugator in $F(X,Z)$ along $q|_{(X,t)}\colon(X,t)\xrightarrow{\sim}(X,Z)$ into $F(X,t)<E$, and execute the ordinary move sequence on $w\in E^m$. Since every move is a Nielsen transformation on $w$ with conjugators in $F(X,t)$ and preserves $\ker\alpha$ setwise, the adjusted tuple $w'\in E^m$ still forms a free basis $(X,t,U,w')$ of $E$ with $\alpha(w')=1$, and now $q(w')=Q$ literally! Next, let $\pi_Z\colon F(X,Z)\twoheadrightarrow F(X)$ set $Z\mapsto 1$ and fix $X$. Since $\pi_Z\circ q=f\circ\alpha$ on $(X,t,\lambda)$ and hence on $E$, we have $\pi_Z(q(U))=f(\alpha(U))=f(T)=P$, so $q(U_i)\equiv P_i\pmod{\ker\pi_Z}$ for $1\le i\le n$. Because $\nc{F(Z)}{Q}=F(Z)$, $\ker\pi_Z=\nc{F(X,Z)}{Z}=\nc{F(X,Z)}{Q}=\nc{F(X,Z)}{q(w')}$. Express each $q(U_i)^{-1}P_i\in\nc{F(X,Z)}{q(w')}$ as a product of $F(X,Z)$-conjugates of $(q(w'_j))^{\pm 1}$, lift the conjugators into $F(X,t)$, and right-multiply $U_i$ by the lifted product $\delta_i\in\nc{E}{w'}\le\ker\alpha$ to set $U'_i=U_i\delta_i$. Then $(X,t,U',w')$ remains a free basis of $E$ (each $U'_i$ was multiplied on the right by an element of $\langle X,t,w'\rangle$), $\alpha(U')=\alpha(U)=T$, $\alpha(w')=1$, $q(U')=P$, and $q(w')=Q$.

Identify $E$ with $\widehat{G}=F(X,Z,T,W)$ by sending the free basis $(X,t,U',w')$ of $E$ to $(X,Z,T,W)$. Under this identification, $\alpha$ is $\pi_W$ ($W\mapsto 1$), $q$ is $\widehat{f}_{P\oplus Q}$ ($(T,W)\mapsto(P,Q)$), and the original elements $\lambda\in E^{n+m}$ become words $\widehat{\lambda}\in\widehat{G}^{n+m}$ such that $(X,Z,\widehat{\lambda})$ is a free basis of $\widehat{G}$ (corresponding to $(X,t,\lambda)$ in $E$), $\pi_W(\widehat{\lambda})=\alpha(\lambda)=\lambda$, and $\widehat{f}_{P\oplus Q}(\widehat{\lambda})=q(\lambda)=1$. Moreover, erasing all tips $(T,W)\mapsto(1,1)$ on $\widehat{G}$ factors as $p\circ\pi_W$, sending $\widehat{\lambda}$ to $p(\lambda)=(X,Z)=(d_1,\dots,d_{n+m})$. Setting $E_i=\widehat{\lambda}_i^{-1} d_i\in\widehat{G}$ ($1\le i\le n+m$) yields a free basis $(X,Z,E)$ of $\widehat{G}$ whose tip erasure is $1$, whose evaluation at $(P,Q)$ is $(X,Z)$, and whose normalized trace $\Phi\colon(X,Z;T,W)\mapsto(X,Z;E)$ satisfies $\pi_W(d_i\Phi(\tau_i)^{-1})=\pi_W(\widehat{\lambda}_i)=\lambda_i$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:one-pair}]
Take $m=1$, $Z=(z)$, and $Q=(z)$ in Proposition~\ref{prop:general-lift}. Necessity of exactness and $\langle K,z\rangle=G$ was established in Theorem~\ref{thm:min}(1)(a)$\Rightarrow$(1)(b) at $k=1$. Conversely, suppose $\lambda\in G^{n+1}$ is exact and $\langle K,z\rangle=G$, and form $E=K*\langle t\rangle$ with $\alpha,q$ as in~\eqref{eq:lift-maps}, producing a single $\alpha$-adapted killed word $w_1\in E$ (note explicitly that in the degenerate case $z\in K$, $\langle K,z\rangle=G$ gives $K=G$ and one may directly choose $U=T\subset K$ and $w_1=t z^{-1}\in E$, for which $\alpha(w_1)=z z^{-1}=1$ and $q(w_1)=z f(z)^{-1}=z$). By the quotient isomorphism in the proof of Theorem~\ref{thm:min}, $F(X,z)/\nc{F(X,z)}{q(w_1)}\cong S$ as $X$-marked groups, so exactness ($\bar{f}\colon S\xrightarrow{\sim} F(X)$) holds if and only if $\nc{F(X,z)}{q(w_1)}=\ker(\pi_z\colon F(X,z)\twoheadrightarrow F(X))=\nc{F(X,z)}{z}$. By Magnus's normal-closure theorem in the free group $F(X,z)$~\cite{Magnus1930}, \cite[Theorem~1.1]{BogopolskiSviridov2008}, $\nc{F(X,z)}{q(w_1)}=\nc{F(X,z)}{z}$ holds if and only if $q(w_1)$ is conjugate in $F(X,z)$ to $z$ or $z^{-1}$, which is precisely $q(w_1)\ac (z)$ in $F(X,z)^1$. Proposition~\ref{prop:general-lift} therefore gives the equivalence.

For decidability on a supplied admissible list $\lambda\in G^{n+1}$:
\begin{enumerate}
\item Fold the finite bouquet for $(X,z,\lambda)$ over $(X,z,T)$; $\langle K,z\rangle=G$ holds if and only if the folded core has one vertex and $2n+1$ edges. If this test fails, reject the lift and stop. Exactness alone is undetermined by this rejection. For example, append the state row $z$ to the exact proper-subgroup example of Proposition~\ref{prop:counterexamples}(1). The quotient kills $z$, but the supplemented subgroup is still proper by retraction onto the original group.
\item If generation holds, fold the $\alpha$-images of $(X,\lambda,t)$ with $t$ read as $z$. There is one rank drop. Take its based loop as in Lemma~\ref{lem:compare}, and lift it backwards through the preceding rank-preserving folds. At each vertex identification, connect mismatched endpoints of the lifted edges (including at the base) by the two-edge path across the folded pair, whose image backtracks. Read the resulting $w_1$ in the original bouquet and evaluate $q$ by $(X,\lambda,t)\mapsto(X,1,z)$. Accept precisely when the cyclic reduction of $q(w_1)$ is $z$ or $z^{-1}$.\qedhere
\end{enumerate}
\end{proof}

\begin{remark}\label{rem:pure-subst-contrast}
Proposition~\ref{prop:one-pair} concerns a prescribed tip-deleted system $\lambda$ retaining $z$. By contrast, in the single-direction inverse-response problem on an ordinary input $P\ac X$---where one fixes an inverse word list $U(T)\in F(X,T)^n$ after erasing \emph{both} added data and added tips---projecting the full normalized basis shows that the hidden active outputs supplement $\langle X,U(T)\rangle$ to $F(X,T)$, making the join corank $\crk^{F(X,T)}(\langle X,\allowbreak U(T)\rangle)$ a lower bound on the number of singleton pairs required for that prescribed inverse. For the pure substitution $U=P(T)\in F(T)^n$ without data letters, killing $X$ equates this quantity to $\crk^{F(T)}(\langle P(T)\rangle)$, which in rank $n=2$ equals $0$ for the rose, $1$ if identifying some pair of distinct Stallings vertices folds to the rose~\cite[Theorem~5.4 and Corollary~5.6]{DelgadoSilva2020}, and $2$ otherwise (Section~\ref{sec:checks}). That corank prices a fixed inverse word list rather than unrestricted ordinary solvability or $\beta(P)$.
\end{remark}

\section{Subgroup descent and the rank-two single-tip criterion}\label{sec:descent}

Let $\lambda\in G^{n+m}$ ($m\ge 0$) be an admissible system for $P$, with $K=\langle X,\lambda\rangle\le G$ of rank $d=2n+m$. We first formalize the finite computation and uniqueness of the dependence closure $J_*\le G$.

\begin{lemma}\label{lem:dep-closure}
Let $\lambda\in G^{n+m}$ be admissible for $P$.
\begin{enumerate}
\item For any subgroup $K\le J\le G$ of rank $d$ with based folded Stallings core $(\Gamma_J,v_0)$ over $(X,Z,T)$ and vertex access paths $\{\gamma_v : v\in V(\Gamma_J)\}$, there exists $g\in G\setminus J$ with $\rk\langle J,g\rangle=d$ if and only if identifying two distinct vertices $u\ne v$ of $\Gamma_J$ and folding yields a graph of rank $d$ (in which case $\langle J,\gamma_u\gamma_v^{-1}\rangle$ has rank $d$ and strictly fewer Stallings vertices than $\Gamma_J$).
\item Every maximal sequence of strict single-element adjunctions $K=J_0<J_1<\dots<J_s$, $J_{i+1}=\langle J_i,g_i\rangle$ with $\rk J_{i+1}=d$, ends within $|V(\Gamma_K)|-1$ steps at the same subgroup $J_*=J_s$. It is the least dependence-closed subgroup of $G$ containing $K$. Here dependence-closed means that adjoining any outside element gives a free product with the new cyclic factor. Moreover, either $J_*=G$ ($\crk^G(J_*)=0$) or $\crk^G(J_*)\ge 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), compare Rosenmann and Ventura~\cite[Theorem~4.1 and Proposition~7.3]{RosenmannVentura2024}. Read a maximal prefix and, backwards, a maximal suffix of the freely reduced $g\notin J$ from the base. If their lengths sum to less than $|g|$, attach the unread segment between the two endpoints. Maximality excludes conflicts with old ports. At distinct endpoints this adds a path of rank increment one. At coincident endpoints peel inverse first and last letters of that segment into a common stem until the remaining nonempty cyclically reduced loop folds no further. This also increases rank by one.

Otherwise split $g=AB^{-1}$ with both $A,B$ readable from the base (shorten the backwards path in case of overlap). Their endpoints $u,v$ are distinct since $g\notin J$. Both $A\gamma_u^{-1}$ and $B\gamma_v^{-1}$ lie in $J$. Thus $\langle J,g\rangle=\langle J,\gamma_u\gamma_v^{-1}\rangle$. Conversely for any distinct vertices the access difference lies outside $J$, since a loop reading the reduced difference would give equal endpoints. Indeed, take reduced access paths, cancel their common suffix, use determinism backwards on the remaining second path, then forwards on the removed suffix. Identifying the vertices realizes exactly this adjunction, as is seen by first adding and then contracting a connecting edge with trivial label. Refolding preserves the subgroup and leaves strictly fewer vertices.

For~(2), the vertex bound forces termination. At a terminal subgroup $M$ every outside adjunction increases rank to $d+1$ by the rank floor of Lemma~\ref{lem:intermediate-rank}. The resulting map from $M*\langle t\rangle$ is injective by Hopficity. Conversely let $N$ be any dependence-closed overgroup of $K$ in $G$. If $J_i\le N$, the rank drop from $J_i*\langle t\rangle$ onto $J_{i+1}$ gives a nontrivial kernel word. It remains nontrivial in $N*\langle t\rangle$ by free-product normal forms, yet dies on $t\mapsto g_i$. Thus $g_i\in N$. By induction $M\le N$, proving leastness and uniqueness. Join corank one would contradict terminality, since $G$ itself has rank $d$.
\end{proof}

The next lemma replaces the 2026 arbitrary-coefficient input of earlier drafts by classical theorems of Brodski{\u{\i}} and Howie on one-relator and locally indicable groups.

\begin{lemma}\label{lem:one-step-descent}
Let $\lambda\in G^{n+m}$ be admissible for $P$, and let $K\le J<L=\langle J,g\rangle\le G$ satisfy $\rk(J)=\rk(L)=d$ and $J/\nc{J}{\lambda}\xrightarrow{\sim} F(X)$ via $f|_J$. Form $E=J*\langle t\rangle$, $\alpha\colon E\twoheadrightarrow L$ ($\alpha|_J=\mathrm{incl}$, $\alpha(t)=g$), and $q\colon E\twoheadrightarrow F(X,t)$ ($q|_J=f|_J$, $q(t)=t f(g)$), and let $w\in E$ be a single $\alpha$-adapted kernel word ($\ker\alpha=\nc{E}{w}$).
\begin{enumerate}
\item The natural map $B := L/\nc{L}{\lambda}\to S=G/\nc{G}{\lambda}$, where $B\cong F(X,t)/\nc{F(X,t)}{q(w)}$, is injective, and $B$ is locally indicable.
\item If $\lambda$ is exact, then $q(w)$ is conjugate in $F(X,t)$ to $t^{\pm 1}$, and $f|_L$ induces an isomorphism $L/\nc{L}{\lambda}\xrightarrow{\sim} F(X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:intermediate-rank}(2), the inclusion $J_{\mathrm{ab}}\to L_{\mathrm{ab}}$ is an isomorphism of free abelian groups of rank $d$. Write $[g]\in L_{\mathrm{ab}}$ as the image of $u_0\in J_{\mathrm{ab}}$; then $\ker(\alpha_{\mathrm{ab}}\colon J_{\mathrm{ab}}\oplus\Z[t]\twoheadrightarrow L_{\mathrm{ab}})$ is generated by $(-u_0,[t])$, whose $[t]$-coordinate is $+1$. Because $\ker\alpha=\nc{E}{w}$, $[w]$ generates $\ker(\alpha_{\mathrm{ab}})$, so $\exp_t(w)=\pm 1$. Since $q(J)\subseteq F(X)$ and $q(t)=t f(g)$ with $f(g)\in F(X)$, we obtain $\exp_t(q(w))=\exp_t(w)=\pm 1$.

As in~\eqref{eq:alpha-q}, $\ker q=\nc{E}{\lambda}$ gives $B=L/\nc{L}{\lambda}\cong E/\nc{E}{\lambda,w}\cong F(X,t)/\nc{F(X,t)}{q(w)}$. Because $\exp_t(q(w))=\pm 1$, $q(w)$ is nontrivial and cannot be a proper power in $F(X,t)$. By the Brodski{\u{\i}}--Howie theorem on torsion-free one-relator groups (Brodski{\u{\i}}~\cite{Brodskii1984}, Howie~\cite[Theorem~4.2]{Howie1982}; see also Feldkamp~\cite[Theorem~1.7]{Feldkamp2024}), the one-relator group $B$ is locally indicable.

Next, because $L_{\mathrm{ab}}\xrightarrow{\sim} G_{\mathrm{ab}}\cong\Z^d$ (Lemma~\ref{lem:intermediate-rank}(2)), elementary integral row operations lifted to Nielsen transformations on $L$ yield a free basis $(\ell_1,\dots,\ell_d)$ of $L$ whose exponent-sum matrix in the $d$ ambient generators $(X,Z,T)$ of $G$ is the $d\times d$ identity matrix $I_d$. Consider the system of $d$ equations $\ell_i(X,Z,T)\,\bar{\ell}_i^{-1}=1$ ($1\le i\le d$) over the locally indicable coefficient group $B$ in the $d$ unknowns $(X,Z,T)$, where $\bar{\ell}_i\in B$ is the image of $\ell_i\in L$. Its exponent matrix in the unknowns is $I_d$, which is nonsingular. By Howie's solvability theorem for independent systems of equations over locally indicable groups~\cite[Corollary~4.2]{Howie1981} (reproduced in Feldkamp~\cite[Theorem~1.6]{Feldkamp2024}), there exist an overgroup $\Omega$ containing $B$ as an embedded subgroup and a tuple $(\widetilde{X},\widetilde{Z},\widetilde{T})\in\Omega^d$ satisfying $\ell_i(\widetilde{X},\widetilde{Z},\widetilde{T})=\bar{\ell}_i$ for $1\le i\le d$. The homomorphism $\psi\colon G\to\Omega$ sending $(X,Z,T)\mapsto(\widetilde{X},\widetilde{Z},\widetilde{T})$ restricts on $L=\langle\ell_1,\dots,\ell_d\rangle$ to the canonical projection $L\twoheadrightarrow B\hookrightarrow\Omega$. In particular $\psi(\lambda)=1$ (since $\lambda\subset K\le L$ vanishes in $B$), so $\psi$ factors through $\bar{\psi}\colon S=G/\nc{G}{\lambda}\to\Omega$ whose composition with $B\to S$ is the embedding $B\hookrightarrow\Omega$. Hence $B\to S$ is injective, proving~(1).

For~(2), if $\lambda$ is exact ($\bar{f}\colon S\xrightarrow{\sim} F(X)$), then $X\subset K\le L$ already maps onto $S$, so the injective map $B\to S$ is also surjective and therefore an isomorphism $F(X,t)/\nc{F(X,t)}{q(w)}\cong B\xrightarrow{\sim} F(X)$ induced by $\pi_t$ ($t\mapsto 1$, since $\pi_t\circ q=f\circ\alpha$). Thus $\nc{F(X,t)}{q(w)}=\nc{F(X,t)}{t}$, and Magnus's normal-closure theorem~\cite{Magnus1930}, \cite[Theorem~1.1]{BogopolskiSviridov2008} shows that $q(w)$ is conjugate in $F(X,t)$ to $t^{\pm 1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:descent}]
Let $K=J_0<J_1<\dots<J_s=J_*$ ($s\ge 0$) be a maximal chain of rank-$d$ one-element adjunctions $J_{\nu+1}=\langle J_\nu,g_\nu\rangle$. Suppose first that at every step $0\le\nu<s$, $J_\nu/\nc{J_\nu}{\lambda}\xrightarrow{\sim} F(X)$ via $f|_{J_\nu}$ and the step's projected kernel word $q(w_\nu)\in F(X,t)$ is conjugate in $F(X,t)$ to $t^{\pm 1}$---which holds unconditionally whenever $\lambda$ is exact by induction on $\nu$ using Lemma~\ref{lem:one-step-descent}(2)! At step $\nu$, replacing $G$ by $L=J_{\nu+1}$ and taking $e=1$ in the proof of~\eqref{eq:partner-split} (comparing the two $p\alpha$-adapted kernel lists $(T_{J_\nu}, t h_\nu^{-1})$ and $(\sigma(T_{J_{\nu+1}}),w_\nu)$ of $E=J_\nu*\langle t\rangle$ under $q\colon E\twoheadrightarrow F(X,t)$, using $\nc{F(X,t)}{q(w_\nu)}=\nc{F(X,t)}{t}$ to clear $t$ from $q(\sigma(T_{J_{\nu+1}}))$ and transforming $q(w_\nu)\sim t^{\pm 1}$ to $t$ by inversion and conjugation in $F(X,t)$) yields
\[
  (P_{J_\nu},\,t) \ac (P_{J_{\nu+1}},\,t) \quad\text{in }F(X,t)^{n+1},
\]
reusing the \emph{same} single auxiliary letter $t$ across all $s$ steps to give $(X,t)\ac(P_K,t)\ac(P_{J_*},t)$ in $F(X,t)^{n+1}$.

We also prove an extra saving at every such successful chain without introducing an auxiliary row: by induction on $\nu$, $\lambda\ac A_\nu$ in $J_\nu^{n+m}$ for some $f|_{J_\nu}$-adapted kernel list $A_\nu$ of $J_\nu$. At $\nu=0$, $(X,\lambda)$ is an $f|_K$-adapted free basis of $K$, so $A_0=\lambda$ works. Given $A_\nu=(a_1,\dots,a_{n+m})$ from an $f|_{J_\nu}$-adapted basis $(A_\nu;\,c_1,\dots,c_n)$ of $J_\nu$, $(A_\nu;\,c_1,\dots,c_n,t)$ is a $q$-adapted basis of $E=J_\nu*\langle t\rangle$ (as $q(c_1,\dots,c_n,t)=(f(c_1),\dots,f(c_n),t f(g_\nu))$ is a basis of $F(X,t)$), so $A_\nu$ is a $q$-adapted kernel list of $E$. On the other hand, write $q(w_\nu)=u t^{\varepsilon} u^{-1}$ with $u\in F(X,t)$ and $\varepsilon\in\{\pm 1\}$, and consider the conjugated free basis $\mathcal{B}_*=(y_1,\dots,y_n,y_{n+1})$ of $F(X,t)$ defined by $y_i=u x_i u^{-1}$ ($1\le i\le n$) and $y_{n+1}=q(w_\nu)$. Starting from an $\alpha$-adapted basis $(w_\nu,b_1,\dots,b_d)$ of $E$ ($\alpha(w_\nu)=1$, $\alpha(b_1,\dots,b_d)$ a basis of $J_{\nu+1}$), keep any $b_i$ with $q(b_i)=1$ as an empty loop for deletion and fold the $q$-bouquet over $\mathcal{B}_*$ to the rose $R_{\mathcal{B}_*}$ while retaining the embedded single-edge loop $w_\nu$ labelled $y_{n+1}$ (exactly as in Proposition~\ref{prop:general-lift}). Reversing the folds gives a free basis $(A'_\nu;\,c'_1,\dots,c'_n,w_\nu)$ of $E$ containing $w_\nu$, where $q(A'_\nu)=1$ and $q(c'_1,\dots,c'_n)=(y_1,\dots,y_n)$. By Lemma~\ref{lem:compare} for $q\colon E\twoheadrightarrow F(X,t)$, $A_\nu\ac A'_\nu$ in $E^{n+m}$, so applying $\alpha\colon E\twoheadrightarrow J_{\nu+1}$ (with $\alpha|_{J_\nu}=\mathrm{incl}$) gives $\lambda\ac A_\nu=\alpha(A_\nu)\ac\alpha(A'_\nu)$ in $J_{\nu+1}^{n+m}$. Moreover, since $\ker\alpha=\nc{E}{w_\nu}$, $(\alpha(A'_\nu);\,\alpha(c'_1),\dots,\alpha(c'_n))$ is a free basis of $J_{\nu+1}\cong E/\nc{E}{w_\nu}$ satisfying $f(\alpha(A'_\nu))=\pi_t(q(A'_\nu))=1$ and $f(\alpha(c'_i))=\pi_t(y_i)=\pi_t(u)x_i\pi_t(u)^{-1}$ ($1\le i\le n$), which is a free basis of $F(X)$! Thus $A_{\nu+1}=\alpha(A'_\nu)$ is an $f|_{J_{\nu+1}}$-adapted kernel list of $J_{\nu+1}$, closing the induction.

When $J_*=G$, $(t_1 P_1^{-1},\dots,t_n P_n^{-1},z_1,\dots,z_m;\ X)$ is an $f$-adapted free basis of $G=F(X,Z,T)$, so Lemma~\ref{lem:compare} for $f\colon G\twoheadrightarrow F(X)$ gives $\lambda\ac A_s\ac (t_1 P_1^{-1},\dots,t_n P_n^{-1},z_1,\dots,z_m)$ in $G^{n+m}$; applying $p\colon G\twoheadrightarrow F(X,Z)$ yields $(X,Z)=p(\lambda)\ac (P_1^{-1},\dots,P_n^{-1},Z)\ac (P,Z)$ in $F(X,Z)^{n+m}$. At width $m=0$ ($Z=\varnothing$), this directly proves $P\ac X$, establishing~(1) (without invoking Howie's theorem once a complete successful chain is given) and proving~\eqref{eq:descent-bound} when $m=0$ and $\crk^G(J_*)=0$.

To complete~\eqref{eq:descent-bound} for an exact system $\lambda$, check the remaining cases of $e=\crk^G(J_*)$:
\begin{itemize}
\item If $K=G$, then $J_*=G$, $e=0$, $\mathbf{1}_{\{m>0,\,K\ne G\}}=0$, and $\beta(P)=0$ by Lemma~\ref{lem:intermediate-rank}(3).
\item If $m>0$, $K\ne G$, and $e=0$ ($J_*=G$), the one-reusable-pair chain gives $(X,t)\ac(P_K,t)\ac(P_G,t)\ac(P,t)$, so $\beta(P)\le 1=\max\{1,0\}$.
\item If $e>0$ (so $e\ge 2$ by Lemma~\ref{lem:dep-closure}(2)), apply~\eqref{eq:partner-split} at $J=J_*$ (where $J_*/\nc{J_*}{\lambda}\cong F(X)$ holds by Lemma~\ref{lem:one-step-descent}(2)) with $e$ supplements to obtain $(P_{J_*},t_1,\dots,t_e)\ac P\oplus Q$ for $Q\in F(t)^e$. Because $e\ge 1$ and $(P_{J_*},t_1)\ac(X,t_1)$ in $F(X,t_1)^{n+1}$, extending those moves trivially over $t_2,\dots,t_e$ gives $(X,t_1,\dots,t_e)\ac(P_{J_*},t_1,\dots,t_e)\ac P\oplus Q$, whence $\beta(P)\le e=\max\{\mathbf{1}_{\{m>0,\,K\ne G\}},e\}$.
\end{itemize}
Since $\max\{\mathbf{1}_{\{m>0,\,K\ne G\}},\crk^G(J_*)\}\le\crk^G(K)$ holds for every exact $\lambda$ (as $K\ne G\Rightarrow\crk^G(K)\ge 1$), minimizing~\eqref{eq:descent-bound} over exact systems is sandwiched between $\beta(P)$ and $\min_\lambda\crk^G(K)=\beta(P)$ (Theorem~\ref{thm:min}(2)), giving equality. Finally, if $\beta(P)=k\ge 2$ and $\lambda$ is the width-$k$ projection of a normalized trace solving $P\oplus Q$ with $|Z|=k$, then $\langle K,Z\rangle=G$ implies $\crk^G(K)\le k$. Also $K=G$ would give $P\ac X$ by Lemma~\ref{lem:intermediate-rank}(3), contrary to $k\ge 2$, hence $k=\beta(P)\le\max\{1,\crk^G(J_*)\}\le\crk^G(K)\le k$, forcing $\crk^G(J_*)=\crk^G(K)=k$ and proving~(2).
\end{proof}

\begin{remark}\label{rem:general-embed}
Theorem~\ref{thm:descent} needs injectivity of $L/\nc{L}{\lambda}\to G/\nc{G}{\lambda}$ only at the first prospective failure along a rank-$d$ chain of single-element adjunctions, where $L/\nc{L}{\lambda}$ is a torsion-free one-relator group and hence locally indicable by Brodski{\u{\i}}--Howie. For an \emph{arbitrary} normal subgroup $N\trianglelefteq J$ of a rank-$d$ subgroup $J\le G$ satisfying $J_{\mathrm{ab}}\xrightarrow{\sim} G_{\mathrm{ab}}$ (where $J/N$ need not be locally indicable), the same identity-matrix basis $(\ell_1,\dots,\ell_d)$ of $L=J$ shows that injectivity of $J/N\to G/\nc{G}{N}$ follows if one assumes the square identity-matrix case of Theorem~1 of the OpenAI nonsingular-systems preprint~\cite{OpenAINonsingular2026}. None of our theorems assumes that arbitrary-coefficient statement.
\end{remark}

\subsection{Unconditional and decidable single-tip test in rank two}\label{subsec:omitted-tip}

\begin{proof}[Proof of Theorem~\ref{thm:omitted-tip}]
Here $n=2$, $X=(a,b)$, $D=F(X,Z)$ ($\rk(D)=m+2=d-2$), $G=D*F(u,v)$ ($\rk(G)=m+4=d$), $C=F(X,Z,u)$ ($\rk(C)=d-1$), and $L=K\cap C$. Because $C$ is a free factor of $G$, Kurosh's subgroup theorem implies that $L=K\cap C$ is a free factor of $K$. Under $K_{\mathrm{ab}}\xrightarrow{\sim} G_{\mathrm{ab}}=C_{\mathrm{ab}}\oplus\Z[v]$ (Lemma~\ref{lem:intermediate-rank}(2)), $L_{\mathrm{ab}}$ embeds as a direct summand of $G_{\mathrm{ab}}$ contained in $C_{\mathrm{ab}}\cong\Z^{d-1}$; thus $\rk(L)\le d-1$ always, and $\rk(L)=d-1$ forces $L_{\mathrm{ab}}\xrightarrow{\sim} C_{\mathrm{ab}}$. At width $m=0$ ($d=4$), $X$ is part of the free basis $(X,\lambda)$ of $K$ and $X\subset L$, so $F(X)$ is a rank-$2$ free factor of $L$; hence $L\supsetneq F(X)\Leftrightarrow\rk(L)=3$. In this case $p|_L$ surjects onto $F(X)$ and cannot be injective since the ranks differ. Its kernel has one normal generator by an adapted basis. Indeed, writing $L=F(X)*\langle s\rangle$ after adjusting the last generator to have trivial image, the conjugates of $s$ by $F(X)$ freely generate the kernel by free-product normal forms.

Assume~\eqref{eq:omitted-tip-hyp}: $\rk(L)=d-1$ and $\ker(p|_L)\ne\{1\}$. Since $L_{\mathrm{ab}}\xrightarrow{\sim} C_{\mathrm{ab}}$ and $p_C\colon C\twoheadrightarrow D$ surjects onto $D_{\mathrm{ab}}\cong\Z^{d-2}$, the subgroup $A:=p(L)\le D$ surjects onto $D_{\mathrm{ab}}$, giving $\rk(A)\ge d-2$. Because $\rk(L)=d-1$ and $\ker(p|_L)\ne\{1\}$, Hopficity of finite-rank free groups forces $\rk(A)=d-2$, $\rk(L)-\rk(A)=1$, and $A_{\mathrm{ab}}\xrightarrow{\sim} D_{\mathrm{ab}}$. Split $K=L*\langle h\rangle$, choose a $p|_L$-adapted free basis $(s;\,\ell_1,\dots,\ell_{d-2})$ of $L$ with $p(s)=1$ and $L_0=(\ell_1,\dots,\ell_{d-2})$ mapped by $p$ to a free basis $(a_1,\dots,a_{d-2})$ of $A$, and put $y=f(s)\in F(X)$, $z=f(h)\in F(X)$, and $M=\ker(f|_L)\trianglelefteq L$.

In $C_{\mathrm{ab}}=D_{\mathrm{ab}}\oplus\Z[u]$, $\ker((p_C)_{\mathrm{ab}})=\Z[u]$; since $L_{\mathrm{ab}}\xrightarrow{\sim} C_{\mathrm{ab}}$ and $s$ generates $\ker(p|_L)$ normally, $[s]=\pm[u]$ in $C_{\mathrm{ab}}$, whence $[y]=[f(s)]=\pm[f(u)]=\pm[R]$ in $F(X)_{\mathrm{ab}}\cong\Z^2$. Because $E_P\in\GL_2(\Z)$ is unimodular, $[R]$ and $[y]$ are primitive in $\Z^2$, so neither $R$ nor $y$ is a proper power in $F(X)$. Moreover, $(X,\lambda)$ is a free basis of $K$, so $\nc{K}{\lambda}=\ker(f|_K)$; since $K=L*\langle h\rangle$ with $X\subset L$ and $f(h)=z\in F(X)$, we have $\ker(f|_K)=\nc{K}{M,h z^{-1}}$ unconditionally, and therefore $\nc{G}{\lambda}=\nc{G}{M,h z^{-1}}$.

Now construct the chain of $X$-marked groups and homomorphisms
\begin{equation}\label{eq:marked-chain}
  B := A/\nc{A}{p(M)} \xrightarrow{\ \varphi_1\ } B_1 := D/\nc{D}{p(M)} \xrightarrow{\ \varphi_2\ } B_2 := S/\nc{S}{u}.
\end{equation}
\begin{itemize}
\item On $L$, quotienting by $\nc{L}{M,s}$ via $p|_L\colon L\twoheadrightarrow A$ ($\ker(p|_L)=\nc{L}{s}$) or via $f|_L\colon L\twoheadrightarrow F(X)$ ($\ker(f|_L)=M$) yields an $X$-marked isomorphism $B=A/\nc{A}{p(M)}\cong\allowbreak L/\nc{L}{M,s}\cong\allowbreak F(X)/\nc{F(X)}{y}$. Since $y$ is not a proper power, $B$ is torsion-free and locally indicable~\cite{Magnus1930,Brodskii1984,Howie1982}.
\item Because $K=\langle L,h\rangle$ and $p(K)=D$ (Lemma~\ref{lem:intermediate-rank}(2)), we have $D=\langle A,p(h)\rangle$. Define $\beta_1\colon A*\langle t\rangle\twoheadrightarrow D$ by $\beta_1|_A=\mathrm{incl}_{A\hookrightarrow D}$ and $\beta_1(t)=p(h)$. Since $\rk(A*\langle t\rangle)=d-1$ and $\rk(D)=d-2$, an adapted basis for $\beta_1$ has a single killed generator $w\in A*\langle t\rangle$ ($\ker\beta_1=\nc{A*\langle t\rangle}{w}$), and $A_{\mathrm{ab}}\xrightarrow{\sim} D_{\mathrm{ab}}$ forces $\exp_t(w)=\pm 1$. Quotienting $A*\langle t\rangle$ by $\nc{A*\langle t\rangle}{p(M),w}$ identifies $B_1=D/\nc{D}{p(M)}\cong\allowbreak (B*\langle t\rangle)/\nc{B*\langle t\rangle}{\bar{w}}$ where $\exp_t(\bar{w})=\pm 1$. Cyclically reduce in the free product. A one-syllable result must be $t^{\pm1}$, leaving $B$ unchanged. Otherwise the exponent excludes a proper power, and the Freiheitssatz and local indicability theorem~\cite[Theorem~4.3]{Howie1981}, \cite[Theorem~4.2]{Howie1982} give injectivity of $\varphi_1\colon B\to B_1$ and local indicability of $B_1$.
\item Killing $u$ in $G=C*\langle v\rangle=F(X,Z,u)*\langle v\rangle$ applies $p|_C\colon C\twoheadrightarrow D$ on $C$ and fixes $v$, mapping $M\subset L\le C$ to $p(M)\subset D$ and $h z^{-1}$ to $h|_{u=1}\,z^{-1}\in D*\langle v\rangle$. Since $\nc{G}{\lambda}=\nc{G}{M,h z^{-1}}$,
\[
\begin{aligned}
  B_2 = S/\nc{S}{u} = G/\nc{G}{M,h z^{-1},u}
  &\cong (D*\langle v\rangle)/\nc{D*\langle v\rangle}{p(M),\,h|_{u=1}z^{-1}}\\
  &\cong (B_1*\langle v\rangle)/\nc{B_1*\langle v\rangle}{r_2(v)},
\end{aligned}
\]
where $r_2(v)$ is the image of $h|_{u=1}z^{-1}$. Under $K_{\mathrm{ab}}=L_{\mathrm{ab}}\oplus\Z[h]\xrightarrow{\sim} C_{\mathrm{ab}}\oplus\Z[v]$ with $L\le C$, we have $\exp_v(h)=\pm 1$, so $\exp_v(r_2(v))=\pm 1$. By the same two cases, $\varphi_2\colon B_1\to B_2$ is injective.
\end{itemize}

For~(1), assume $\bar{f}_u\colon B_2\twoheadrightarrow B_0=F(X)/\nc{F(X)}{R}$ is an isomorphism. Then $\bar{f}_u\circ\varphi_2\circ\varphi_1\colon B\to B_0$ is injective and fixes $X$, hence is surjective because $X$ generates $B_0$. Consequently $\varphi_1$, $\varphi_2$, and $\bar{f}_u\circ\varphi_2\circ\varphi_1\colon F(X)/\nc{F(X)}{y}\xrightarrow{\sim} F(X)/\nc{F(X)}{R}$ are all isomorphisms. By Magnus's normal-closure theorem~\cite{Magnus1930}, \cite[Theorem~1.1]{BogopolskiSviridov2008}, $y$ is conjugate in $F(X)$ to $R^{\pm 1}$.

Identify $B$ and $B_1$ with $B_0$ along these $X$-marked isomorphisms. Observe that for every $c\in C=F(X,Z,u)$, $f(c)=c|_{Z=1,\,u=R}$ and $f(p(c))=c|_{Z=1,\,u=1}$ agree modulo $\nc{F(X)}{R}$, so $\overline{f(p(c))}=\overline{f(c)}$ in $B_0$; in particular, on $D=F(X,Z)$ the map $D\twoheadrightarrow B_1\xrightarrow{\sim} B_0$ sends $(X,Z)\mapsto(\overline{X},1)$ and $p(h)\mapsto \kappa :=\overline{f(p(h))}\in B_0$, while on $A$ each $a_i=p(\ell_i)$ maps to $\overline{f(\ell_i)}\in B_0$. In the first extension $(B_0*\langle t\rangle)/\nc{B_0*\langle t\rangle}{\bar{w}}\xrightarrow{\sim} B_0$ ($t\mapsto \kappa $), substitute $t=s' \kappa $ so that $B_0*\langle t\rangle=B_0*\langle s'\rangle$ and $s'\mapsto 1$. Let $r_0$ be a cyclically reduced conjugate of $\bar{w}$ in the free product $B_0*\langle s'\rangle$. If $r_0$ had free-product syllable length at least~$2$, then since both $B_0$ and $\langle s'\rangle\cong\Z$ are locally indicable, Howie's Freiheitssatz for one-relator products of locally indicable groups~\cite[Theorem~4.3]{Howie1981} (see Feldkamp~\cite[Theorem~1.4]{Feldkamp2024}) would embed $\langle s'\rangle$ injectively into $(B_0*\langle s'\rangle)/\nc{}{r_0}\cong B_0$, contradicting $s'=1$ in the quotient. Because $\exp_{s'}(r_0)=\exp_t(\bar{w})=\pm 1\ne 0$, $r_0$ cannot lie in $B_0$, leaving $r_0=s'^{\pm 1}$ as the sole possibility; hence $\bar{w}(t)$ is conjugate in $B_0*\langle t\rangle$ to $(t \kappa ^{-1})^{\pm 1}$. By the identical Freiheitssatz argument on the second extension $(B_0*\langle v\rangle)/\nc{}{r_2(v)}\xrightarrow{\sim} B_0$ ($v\mapsto\overline{W}$), setting $v=s''\overline{W}$ shows that $r_2(v)$ is conjugate in $B_0*\langle v\rangle$ to $(v\overline{W}^{-1})^{\pm 1}$.

Now lift $w(a_1,\dots,a_{d-2},t)\in A*\langle t\rangle$ via $a_i\mapsto\ell_i$ and $t\mapsto h$ to $\widetilde{w}\in\langle L_0,h\rangle\le K$. Because $(s;\,L_0)$ is $p|_L$-adapted and $w$ is $\beta_1$-adapted, $(s,\widetilde{w})$ is a $p|_K$-adapted kernel list of $K=L*\langle h\rangle$, so Lemma~\ref{lem:intermediate-rank}(3) gives $X\ac P_K\ac (f(s),f(\widetilde{w}))=(y,f(\widetilde{w}))$ in $F(X)^2$. Evaluating $t\mapsto\bar{z}=\overline{f(h)}$ in $B_0*\langle t\rangle\to B_0$ sends $\bar{w}(t)\mapsto\overline{f(\widetilde{w})}$ (since $a_i\mapsto\overline{f(\ell_i)}$ in $B_0$), so $\overline{f(\widetilde{w})}$ is conjugate in $B_0$ to $(\bar{z} \kappa ^{-1})^{\pm 1}$. Evaluating $v\mapsto 1$ in $B_0*\langle v\rangle\to B_0$ sends $r_2(v)=\overline{h|_{u=1}z^{-1}}\mapsto\allowbreak\overline{f(p(h))}\,\bar{z}^{-1}=\kappa \bar{z}^{-1}$ and $(v\overline{W}^{-1})^{\pm 1}\mapsto\overline{W}^{\mp 1}$, so $\kappa \bar{z}^{-1}$ (and hence its inverse $\bar{z}\kappa ^{-1}$) is conjugate in $B_0$ to $\overline{W}^{\pm 1}$. Thus $\overline{f(\widetilde{w})}$ is conjugate in $B_0=F(X)/\nc{F(X)}{R}$ to $\overline{W}^{\pm 1}$. Transforming row~$1$ of $(y,f(\widetilde{w}))$ to $R$ by inversion and conjugation in $F(X)$ and then transforming row~$2$ to $W$ by conjugation, optional inversion, and donation modulo held row~$1$ (Lemma~\ref{lem:derived}(2)) gives $X\ac (y,f(\widetilde{w}))\ac (R,W)=P$.

For~(2), Stallings folding of $(X,\lambda)$ computes $\Gamma_K$, taking the based core of the base component on $(X,Z,u)$-edges computes $\Gamma_L$ and $\rk(L)$, and folding $p(L)$ computes $\Gamma_A$ and $\rk(A)$, deciding~\eqref{eq:omitted-tip-hyp} ($\rk(L)=d-1$ and $\rk(A)=d-2$). When~\eqref{eq:omitted-tip-hyp} holds, extract $(s,L_0,h)$ and $w(a_1,\dots,a_{d-2},t)\in A*\langle t\rangle$ by relative folding as in Lemma~\ref{lem:compare}, and perform three effective tests:
\begin{enumerate}
\item Check whether $y=f(s)$ is conjugate in $F(X)$ to $R^{\pm 1}$ by free cyclic reduction.
\item Substitute $a_i\mapsto\overline{f(\ell_i)}\in B_0$ and $t\mapsto s'\,\overline{f(p(h))}$ into $w$, cyclically reduce in the free product $B_0*\langle s'\rangle$ by merging adjacent $B_0$-syllables and deciding triviality in the one-relator group $B_0=F(X)/\nc{F(X)}{R}$ via Magnus's word-problem algorithm~\cite{Magnus1932} (see~\cite[Theorem~1.3.6]{LintonNybergBrodda2025}), and test whether the cyclic normal form is $s'^{\pm 1}$.
\item Substitute $(X,Z)\mapsto(\overline{X},1)\in B_0$ and $v\mapsto s''\overline{W}$ into $h|_{u=1}z^{-1}\in D*\langle v\rangle$, cyclically reduce in $B_0*\langle s''\rangle$ via the word problem in $B_0$, and test whether the cyclic normal form is $s''^{\pm 1}$.
\end{enumerate}
The proof of~(1) showed necessity of all three tests for $\bar{f}_u\colon B_2\twoheadrightarrow B_0$ to be an isomorphism; conversely, passing~(1)--(3) makes $B=B_0$, $B_1\cong\allowbreak(B_0*\langle s'\rangle)/\nc{}{s'^{\pm 1}}\cong\allowbreak B_0$ (sending $(X,Z)\mapsto(\overline{X},1)$), and $B_2\cong\allowbreak(B_0*\langle s''\rangle)/\nc{}{s''^{\pm 1}}\cong\allowbreak B_0$ via $\bar{f}_u$, establishing sufficiency.
\end{proof}

\begin{example}\label{ex:strict-weakening}
Take $n=2$, $m=0$, $P=(R,W)=(a,b)$, and $\lambda=(\w{aUauAU},\,\w{bV})=(a u^{-1} a u a^{-1} u^{-1},\,b v^{-1})$ in $G=F(a,b,u,v)$. Then $p(\lambda)=(a,b)$ and $f(\lambda)=(1,1)$, so $\lambda$ is admissible. Here $L=K\cap F(a,b,u)=\langle a,b,\lambda_1\rangle$ has rank $3=d-1$, with nontrivial normal generator of the $p|_L$-kernel $s=a^{-1}\lambda_1=u^{-1}a u a^{-1}u^{-1}$ satisfying $y=f(s)=a^{-1}=R^{-1}$. Killing $u$ sends $\lambda_1|_{u=1}\mapsto a$ and $\lambda_2|_{u=1}\mapsto b v^{-1}$, so $S/\nc{S}{u}\cong F(a,b,v)/\nc{}{a,b v^{-1}}\cong F(b)\cong B_0$ via $\bar{f}_u$, satisfying every hypothesis of Theorem~\ref{thm:omitted-tip}. Yet $\lambda$ is \emph{inexact}: under the homomorphism $G\to S_3$ sending $a=(12)$, $u=(23)$, and $b=v=1$, we have $a u^{-1} a=(12)(23)(12)=(13)=u a^{-1}u^{-1}$, so $\lambda_1\mapsto(13)^2=1$ and $\lambda_2\mapsto 1$, whereas $u=(23)\ne(12)=f(u)$ (and dependence descent on $\Gamma_K$ of $5$ vertices rejects $\lambda$ upon joining $u$, producing cyclic projected core $\w{ATTat}$ of length~$5$). Thus~\eqref{eq:marked-single-tip} is strictly weaker than exactness of $\lambda$.
\end{example}

\section{Return deficits and exactness thresholds at \texorpdfstring{$\mathrm{AK}(3)$}{AK(3)}}\label{sec:ak3}

Throughout this section we fix $n=2$, $X=(a,b)$, $T=(u,v)$, and the Akbulut--Kirby pair $\mathrm{AK}(3)=(R,W)$ of~\eqref{eq:ak3}, where $R=a^3 b^{-4}=\w{aaaBBBB}$ and $W=a b a b^{-1}a^{-1}b^{-1}=\w{abaBAB}$. Indeed, modulo $\nc{F(a,b)}{R,W}$ the braid relation $a b a=b a b$ gives $(ab)a(ab)^{-1}=b$ while $a^3=b^4$ commutes with both $a$ and $b$, so conjugating $a^3=b^4$ by $ab$ yields $b^3=b^4$, hence $b=a=1$. The exponent matrix $E_{\mathrm{AK}(3)}=\bigl(\begin{smallmatrix}3&-4\\1&-1\end{smallmatrix}\bigr)$ has determinant $+1$ and inverse $E_{\mathrm{AK}(3)}^{-1}=\bigl(\begin{smallmatrix}-1&4\\-1&3\end{smallmatrix}\bigr)$.

\subsection{Abelianization, raw midpoint enumeration, and the five cyclic cores}\label{subsec:cores}

Let $\lambda=(\lambda_1,\dots,\lambda_{m+2})\in G^{m+2}$ ($m\ge 0$) be an admissible width-$m$ system for $\mathrm{AK}(3)$ in $G=F(a,b,z_1,\dots,z_m,u,v)$, with $S=G/\nc{G}{\lambda}$. Put
\begin{equation}\label{eq:ak3-defects}
  d_0 = a^{-3} u b^4,\quad z = v W^{-1},\quad
  P_1 = W b = \Cj{ab}{a},\quad P_2 = W a^{-1} = \Cj{aba}{(b^{-1})}.
\end{equation}
Notice that conjugating $(P_1,P_2)$ by $(ab)^{-1}=b^{-1}a^{-1}$ gives $(a,\,a b^{-1}a^{-1})$, which freely generates $F(a,b)$, so $(P_1,P_2)$ is a free basis of $F(a,b)$.

\begin{table}[t]
\centering
\caption{Complete classification of nonempty cyclic cores among raw words $w\in\Sigma_0^j$ ($j\le 10$) with trivial $\mathrm{AK}(3)$ readout $f(w)=1$. No nonempty core occurs for $j\le 6$. Each flag equals $1$ when the core is nonidentity in $S$ and $0$ otherwise.}\label{tab:cores}
{\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}cllrrrr@{}}
\toprule
Flag & Cyclic core & Element in $G$ & $j=7$ & $j=8$ & $j=9$ & $j=10$ \\
\midrule
$V$   & \w{ABAvbab}    & $z = v W^{-1}$       & $14$ & $0$  & $882$ & $0$    \\
$U$   & \w{AAAubbbb}   & $d_0 = a^{-3} u b^4$ & $0$  & $16$ & $0$   & $1120$ \\
$C$   & \w{AAAuBUaaab} & $[d_0,\,b^{-1}]$     & $0$  & $0$  & $0$   & $20$   \\
$X_1$ & \w{AABAvbvbab} & $z\,\Cj{P_1}{z}$     & $0$  & $0$  & $0$   & $20$   \\
$X_2$ & \w{ABAvAvbabb} & $z\,\Cj{P_2}{z}$     & $0$  & $0$  & $0$   & $20$   \\
\bottomrule
\end{tabular}}
\end{table}

\begin{lemma}\label{lem:ak3-cores}
Let $\lambda\in G^{m+2}$ ($m\ge 0$) be an admissible width-$m$ system for $\mathrm{AK}(3)$.
\begin{enumerate}
\item The abelianization $S_{\mathrm{ab}}$ is isomorphic to $\Z^2$, freely generated by the classes $([a],[b])$.
\item At width $m=0$ ($|\Sigma_0|=8$), the raw readout-return sequence $(M_0(0),\dots,M_{10}(0))$ is
\begin{equation}\label{eq:raw-moments-0}
  (1,\ 0,\ 8,\ 0,\ 120,\ 0,\ 2192,\ 14,\ 44264,\ 882,\ 950668),
\end{equation}
and every raw word $w\in\Sigma_0^j$ ($0\le j\le 10$) with $f(w)=1$ either freely reduces to $1$ in $G$ or has nonempty cyclic core (up to cyclic rotation and inversion) appearing with the exact raw multiplicities in Table~\ref{tab:cores}.
\item In $S$, the five flags $V,U,C,X_1,X_2\in\{0,1\}$ of Table~\ref{tab:cores} test nonvanishing of $z$, $d_0$, $[d_0,b^{-1}]$, $z\,\Cj{P_1}{z}$, and $z\,\Cj{P_2}{z}$, respectively. In particular, $U=0\Rightarrow C=0$, $V=0\Rightarrow X_1=X_2=0$, $C=0\Leftrightarrow b d_0 b^{-1}=d_0$ in $S$, and $X_i=0\Leftrightarrow P_i z P_i^{-1}=z^{-1}$ in $S$.
\item If $z_1=\dots=z_m=1$ in $S$, then with $h=2m$,
\begin{align}
  M_j(m) &= \sum_{\ell=0}^j \binom{j}{\ell} h^{j-\ell} M_\ell(0) \quad (j\ge 0),\label{eq:mj-binom}\\
  \Delta_8(\lambda) &= 16 U + 112 h V,\label{eq:d8-binom}\\
  \Delta_{10}(\lambda) &= (1120 + 720 h^2) U + 20(C + X_1 + X_2) + (8820 h + 1680 h^3) V.\label{eq:d10-binom}
\end{align}
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), in $G_{\mathrm{ab}}=\Z^2[a,b]\oplus\Z^m[Z]\oplus\Z^2[u,v]$, admissibility $p(\lambda)=(a,b,Z)$ says that the $(a,b,Z)$-exponent block of $(\lambda_1,\dots,\lambda_{m+2})$ is $I_{m+2}$, while $f(\lambda)=1$ gives $e_i+[\exp_u(\lambda_i),\exp_v(\lambda_i)]E_{\mathrm{AK}(3)}=0$ for $i=1,2$ and $[\exp_u(\lambda_{2+k}),\exp_v(\lambda_{2+k})]E_{\mathrm{AK}(3)}=0$ for $1\le k\le m$. Because $E_{\mathrm{AK}(3)}\in\GL_2(\Z)$, the $(Z,u,v)$-exponent minor of $(\lambda_1,\dots,\lambda_{m+2})$ is $\bigl(\begin{smallmatrix}0&-E_{\mathrm{AK}(3)}^{-1}\\ I_m&0\end{smallmatrix}\bigr)\in\GL_{m+2}(\Z)$, eliminating $([Z],[u],[v])$ over $\Z$ and leaving $S_{\mathrm{ab}}=G_{\mathrm{ab}}/\langle[\lambda]\rangle\cong\Z^2$ freely generated by $([a],[b])$.

For~(2), split each raw word $w\in\Sigma_0^j$ ($0\le j\le 10$) uniquely at $\lfloor j/2\rfloor$ as $w=p_0 q_0^{-1}$ with $p_0\in\Sigma_0^{\lfloor j/2\rfloor}$ and $q_0\in\Sigma_0^{\lceil j/2\rceil}$ (at most $8^5=32768$ strings per half). Since $f(p_0 q_0^{-1})=1\Leftrightarrow f(p_0)=f(q_0)$ in $F(a,b)$, bucketing both half-lists by freely reduced readout and pairing all ordered pairs $(p_0,q_0)$ in matching buckets enumerates every raw return without pruning, yielding~\eqref{eq:raw-moments-0} and Table~\ref{tab:cores} after free and cyclic reduction and taking the lexicographic minimum over rotations of $w$ and $w^{-1}$.

For~(3), direct free reduction and cyclic rotation ($\sim$) in $G=F(a,b,u,v)$ with $W^{-1}=b a b a^{-1}b^{-1}a^{-1}$ verify:
\begin{align*}
  \w{ABAvbab} &= a^{-1}b^{-1}a^{-1}v b a b \sim v W^{-1} = z,\qquad \w{AAAubbbb} = a^{-3}u b^4 = d_0,\\
  [d_0,b^{-1}] &= (a^{-3}u b^4)b^{-1}(b^{-4}u^{-1}a^3)b = a^{-3}u b^{-1}u^{-1}a^3 b = \w{AAAuBUaaab},\\
  z\,\Cj{P_1}{z} &= v b v W^{-1}(a b a^{-1}b^{-1}a^{-1})\\
                 &= v b v b a b a^{-2}b^{-1}a^{-1} \sim \w{AABAvbvbab},\\
  z\,\Cj{P_2}{z} &= v a^{-1}v W^{-1}(a b a b a^{-1}b^{-1}a^{-1})\\
                 &= v a^{-1}v b a b^2 a^{-1}b^{-1}a^{-1} \sim \w{ABAvAvbabb}.
\end{align*}
Because cyclic rotation and inversion preserve triviality in $S$, each flag tests nonvanishing of the displayed word in $S$.

For~(4), deleting all occurrences of the $h=2m$ signed state letters $\{z_1^{\pm 1},\dots,z_m^{\pm 1}\}$ from a raw word $w\in\Sigma_m^j$ leaves a word $w_0\in\Sigma_0^\ell$ ($0\le\ell\le j$), with $\binom{j}{\ell}h^{j-\ell}$ raw preimages $w\in\Sigma_m^j$ per $w_0$. Since $f(z_k)=1$ always,~\eqref{eq:mj-binom} holds for every $m\ge 0$. When $\bar{z}_k=1$ in $S$ for all $1\le k\le m$, $\bar{w}=\bar{w}_0$ in $S$ as well, so $\Delta_j(\lambda)=\sum_{\ell=0}^j\binom{j}{\ell}h^{j-\ell}\Delta_\ell^{(0)}(S)$ where $(\Delta_7^{(0)},\Delta_8^{(0)},\Delta_9^{(0)},\Delta_{10}^{(0)})=(14V,16U,882V,1120U+20(C+X_1+X_2))$ from Table~\ref{tab:cores}. Substituting $\binom{8}{7}\cdot 14=112$, $\binom{10}{8}\cdot 16=720$, $\binom{10}{9}\cdot 882=8820$, and $\binom{10}{7}\cdot 14=1680$ yields~\eqref{eq:d8-binom}--\eqref{eq:d10-binom}.
\end{proof}

\subsection{The unconditional Hilbert \texorpdfstring{$\vN(S)$}{N(S)}-module proof}\label{subsec:hilbert}

Let $H=\ell^2(S)$ carry the unitary left regular action of $S$ ($g\cdot\delta_x=\delta_{gx}$) and the commuting right regular action of the group von Neumann algebra $\vN(S)$ ($\delta_x\cdot g=\delta_{xg}$). Every bounded right-$\vN(S)$-equivariant operator $\Phi\colon U\to V$ between finite-dimensional Hilbert $\vN(S)$-modules has closed kernel $\ker\Phi$ and satisfies von Neumann dimension faithfulness ($\dim_{\vN(S)}(W)=0\Leftrightarrow W=\{0\}$), weak additivity ($\dim_{\vN(S)}(\ker\Phi)+\dim_{\vN(S)}(\overline{\im\Phi})=\dim_{\vN(S)}(U)$), and the equal-dimension density criterion: if $\Phi\colon U\to V$ is injective and $\dim_{\vN(S)}(U)=\dim_{\vN(S)}(V)<\infty$, then $\im\Phi$ is norm-dense in $V$~\cite[Theorem~1.12(1)--(2) and Lemma~1.13]{Lueck2002}.

A crossed homomorphism ($1$-cocycle) $c\colon S\to H$ satisfies $c(g_1 g_2)=c(g_1)+g_1\cdot c(g_2)$ for all $g_1,g_2\in S$ (whence $c(1)=0$ and $c(g^{-1})=-g^{-1}\cdot c(g)$). Enumerate the $m+4$ generators of $G$ as $(g_1,\dots,g_{m+4})=(a,b,z_1,\dots,z_m,u,v)$, and let $A_{rs}=\overline{\partial\lambda_r/\partial g_s}\in\Z[S]$ ($1\le r\le m+2$, $1\le s\le m+4$) denote the left Fox partial derivative~\cite[\S2]{Fox1953} of $\lambda_r$ projected to $\Z[S]$. Because left multiplication by $\Z[S]$ commutes with the right $\vN(S)$-action, the relator operator
\begin{equation}\label{eq:relator-op}
  D \colon H^{m+4} \longrightarrow H^{m+2},\qquad (Dv)_r = \sum_{s=1}^{m+4} A_{rs}\cdot v_s\quad (1\le r\le m+2)
\end{equation}
is a bounded right-$\vN(S)$-equivariant morphism whose closed kernel $\mathcal{Z}:=\ker D$ identifies canonically via $c\mapsto(c(\bar{g}_1),\dots,c(\bar{g}_{m+4}))$ with $Z^1(S,H)$ (vanishing on $\lambda_1,\dots,\lambda_{m+2}$ suffices because $c(x\lambda_r x^{-1})=\bar{x}\cdot c(\lambda_r)$ whenever $c(\lambda_r)=0$). By weak additivity on~\eqref{eq:relator-op},
\begin{equation}\label{eq:z1-dim}
  \dim_{\vN(S)}(\mathcal{Z}) = (m+4) - \dim_{\vN(S)}\bigl(\overline{\im D}\bigr) \ge (m+4) - (m+2) = 2.
\end{equation}

\begin{proposition}\label{prop:hilbert-dichotomy}
Let $\lambda\in G^{m+2}$ ($m\ge 0$) be an admissible width-$m$ system for $\mathrm{AK}(3)$ such that $z_1=\dots=z_m=1$ in $S$. With flags $C,X_1,X_2\in\{0,1\}$ as in Table~\ref{tab:cores}, the following assertions are equivalent:
\begin{equation}\label{eq:two-test-equiv}
  \lambda\text{ is exact} \iff C = X_1 = 0 \iff C = X_2 = 0.
\end{equation}
\end{proposition}
\begin{proof}
If $\lambda$ is exact, every core of Table~\ref{tab:cores} vanishes in $S\cong F(a,b)$, so $C=X_1=X_2=0$. Conversely, assume $C=X_i=0$ for a fixed $i\in\{1,2\}$, while $\bar{z}_1=\dots=\bar{z}_m=1$ in $S$. Put $y_0=\bar{d}_0\in S$ and assign $y_0$ to the letter $b$ (since $C=0$ gives $\bar{b} y_0 \bar{b}^{-1}=y_0$). For $i=1$, put $y_1=\Cj{(ab)^{-1}}{\bar{z}}\in S$ and assign $y_1$ to $a$ (since $X_1=0$ means $\Cj{ab}{\bar{a}}$ inverts $\bar{z}$, equivalently $\bar{a} y_1 \bar{a}^{-1}=y_1^{-1}$); for $i=2$, put $y_2=\Cj{(aba)^{-1}}{\bar{z}}\in S$ and assign $y_2$ to $b$ (since $X_2=0$ means $\Cj{aba}{(\bar{b}^{-1})}$ inverts $\bar{z}$, equivalently $\bar{b}^{-1}y_2\bar{b}=y_2^{-1}$ and hence $\bar{b} y_2 \bar{b}^{-1}=y_2^{-1}$). For each $j\in\{a,b\}$, let $\mathcal{A}_j\subseteq\{y_0,y_i\}$ be the set of elements assigned to $j$ and put $L_j=\langle\{\bar{j}\}\cup\mathcal{A}_j\rangle\le S$. Since $\bar{z}_k=1$, $\bar{u}=\bar{a}^3 y_0 \bar{b}^{-4}$, and $\bar{v}=\bar{z}\overline{W}$ where $\bar{z}$ is an $\langle\bar{a},\bar{b}\rangle$-conjugate of $y_i$, we have $\langle L_a,L_b\rangle=S$, and every $y\in\mathcal{A}_j$ satisfies $\bar{f}(y)=1$ and $\bar{j} y \bar{j}^{-1}=y^{\varepsilon_y}$ with $\varepsilon_y\in\{+1,-1\}$.

Consider the bounded $\vN(S)$-equivariant evaluation map $\mathrm{ev}_{a,b}\colon\mathcal{Z}\to H^2$, $c\mapsto(c(\bar{a}),c(\bar{b}))$. If $c\in\mathcal{Z}$ satisfies $c(\bar{a})=c(\bar{b})=0$, then $c(\bar{z}_k)=c(1)=0$, and for each $j\in\{a,b\}$ and $y\in\mathcal{A}_j$:
\begin{itemize}
\item if $\varepsilon_y=+1$ ($\bar{j}y=y\bar{j}$), then $\bar{j}\cdot c(y)=c(\bar{j}y)=c(y\bar{j})=c(y)$, so $(\bar{j}-1)\cdot c(y)=0$;
\item if $\varepsilon_y=-1$ ($\bar{j}y=y^{-1}\bar{j}$), then $\bar{j}\cdot c(y)=c(\bar{j}y)=c(y^{-1}\bar{j})=-y^{-1}\cdot c(y)$, so $(\bar{j}+y^{-1})\cdot c(y)=0$, and multiplying on the left by $y$ gives $(y\bar{j}+1)\cdot c(y)=0$.
\end{itemize}
Under $\bar{f}\colon S\twoheadrightarrow F(a,b)$, both $\bar{f}(\bar{j})=j$ and $\bar{f}(y\bar{j})=1\cdot j=j$ equal a basis generator of $F(a,b)$, so $\bar j$ and $y\bar j$ have \emph{infinite order} in $S$. If an infinite-order element $g\in S$ satisfied $(g\mp 1)\cdot\xi=0$ for some $\xi\in\ell^2(S)$, then $|\xi(g^k x)|=|\xi(x)|$ for all $k\in\Z$ and $x\in S$, forcing $\sum_{k\in\Z}|\xi(g^k x)|^2=\infty$ unless $\xi=0$. Hence $c(y)=0$ for all $y\in\mathcal{A}_a\cup\mathcal{A}_b$, so $c=0$ on $S=\langle L_a,L_b\rangle$. Thus $\mathrm{ev}_{a,b}\colon\mathcal{Z}\to H^2$ is injective. Combining weak additivity with~\eqref{eq:z1-dim} gives $2\le\dim_{\vN(S)}(\mathcal{Z})\le\dim_{\vN(S)}(H^2)=2$, so $\dim_{\vN(S)}(\mathcal{Z})=2$. Three structural consequences follow:

\emph{Step 1: $\cd_{\Z}(S)\le 2$.} Because $\dim_{\vN(S)}(\mathcal{Z})=2$, weak additivity on~\eqref{eq:relator-op} yields $\dim_{\vN(S)}(\overline{\im D})=(m+4)-2=m+2=\dim_{\vN(S)}(H^{m+2})$, so $\im D$ is norm-dense in $H^{m+2}$ by faithfulness on $H^{m+2}\ominus\overline{\im D}$. Let $X_S$ be the standard cellular presentation $2$-complex of $S=\langle g_1,\dots,g_{m+4}\mid \lambda_1,\dots,\lambda_{m+2}\rangle$ and $\widetilde{X}_S$ its universal cover. In free left $\Z[S]$-module coordinates on $C_2(\widetilde{X}_S)\cong(\Z[S])^{m+2}$ and $C_1(\widetilde{X}_S)\cong(\Z[S])^{m+4}$, the lifted cellular boundary satisfies $\partial_2(\tilde{f}_r)=\sum_{s=1}^{m+4} A_{rs}\tilde{e}_s$. Any cellular $2$-cycle $\sum_{r=1}^{m+2} b_r\tilde{f}_r\in\ker\partial_2$ ($b_r\in\Z[S]$) satisfies $\sum_{r=1}^{m+2} b_r A_{rs}=0$ in $\Z[S]$ for all $1\le s\le m+4$. The bounded left-multiplication row operator $B\colon H^{m+2}\to H$, $B(w_1,\dots,w_{m+2})=\sum_{r=1}^{m+2} b_r\cdot w_r$, therefore satisfies
\[
  B(Dv) = \sum_{r=1}^{m+2} b_r\Bigl(\sum_{s=1}^{m+4} A_{rs}\cdot v_s\Bigr) = \sum_{s=1}^{m+4}\Bigl(\sum_{r=1}^{m+2} b_r A_{rs}\Bigr)\cdot v_s = 0 \qquad (\forall v\in H^{m+4}).
\]
By continuity and norm-density of $\im D\subseteq H^{m+2}$, $B=0$ on $H^{m+2}$; evaluating $B$ on the $r$-th standard vector $(0,\dots,\delta_1,\dots,0)\in H^{m+2}$ gives $b_r\cdot\delta_1=0$ in $\ell^2(S)$, whence $b_r=0$ in $\Z[S]$ for every $r$. Thus $H_2(\widetilde{X}_S;\Z)=\ker\partial_2=0$, so the augmented cellular chain complex of the simply connected universal cover $\widetilde{X}_S$ is an exact free $\Z[S]$-resolution of $\Z$ of length~$2$, proving $\cd_{\Z}(S)\le 2$.

\emph{Step 2: $S=L_a*L_b$.} Define the bounded right-$\vN(S)$-equivariant operator
\[
  \Psi \colon \mathcal{Z}\oplus H \longrightarrow H^2,\qquad \Psi(c,\xi) = \bigl(c(\bar{a}),\ c(\bar{b}) - (\bar{b}-1)\cdot\xi\bigr).
\]
Since $\dim_{\vN(S)}(\mathcal{Z}\oplus H)=2+1=3$ and $\dim_{\vN(S)}(H^2)=2$, we have $\dim_{\vN(S)}(\ker\Psi)\ge 1$. Moreover, the projection $\pi_2\colon\ker\Psi\to H$, $(c,\xi)\mapsto\xi$, is injective because $\xi=0$ on $(c,\xi)\in\ker\Psi$ forces $c(\bar{a})=c(\bar{b})=0$ and hence $c=0$ by injectivity of $\mathrm{ev}_{a,b}$. Thus $1\le\dim_{\vN(S)}(\ker\Psi)\le\dim_{\vN(S)}(H)=1$, so $\dim_{\vN(S)}(\ker\Psi)=1=\dim_{\vN(S)}(H)$ and $\pi_2(\ker\Psi)$ is norm-dense in $H$~\cite[Lemma~1.13]{Lueck2002}. For every $(c,\xi)\in\ker\Psi$, $c(\bar{a})=0$ implies $c|_{L_a}\equiv 0$ by the infinite-order calculation above, while subtracting the principal cocycle $c_\xi(g)=(g-1)\cdot\xi$ shows that $\tilde{c}=c-c_\xi\in\mathcal{Z}$ satisfies $\tilde{c}(\bar{b})=0$ and hence $\tilde{c}|_{L_b}\equiv 0$, i.e., $c(g)=(g-1)\cdot\xi$ for all $g\in L_b$.

If the surjective homomorphism $L_a*L_b\twoheadrightarrow S$ were not injective, a nontrivial reduced alternating word in $L_a*L_b$ of minimal syllable length representing $1$ in $S$ would have length at least~$2$ (as $L_a,L_b\le S$) and, up to conjugation, even syllable length $2r\ge 2$, say $w=g_1 h_1\dots g_r h_r$ with $g_t\in L_a\setminus\{1\}$ and $h_t\in L_b\setminus\{1\}$. Its $2r$ prefix products $p_0=1$, $q_1=g_1$, $p_1=g_1 h_1$, $\dots$, $q_r=p_{r-1}g_r$ (with $p_r=q_r h_r=1=p_0$) are pairwise distinct in $S$ by syllable minimality. Evaluating $0=c(w)$ for any $(c,\xi)\in\ker\Psi$ gives
\[
  0 = \sum_{t=1}^r \bigl(p_{t-1}\cdot c(g_t) + q_t\cdot c(h_t)\bigr) = \sum_{t=1}^r q_t(h_t-1)\cdot\xi = \Bigl(\sum_{t=1}^r (p_t - q_t)\Bigr)\cdot\xi.
\]
Because $\{p_0,\dots,p_{r-1}\}$ and $\{q_1,\dots,q_r\}$ are disjoint $r$-element subsets of $S$, the element $\eta=\sum_{t=1}^r(p_t-q_t)\in\Z[S]$ is nonzero, yet left multiplication by $\eta$ vanishes on the norm-dense subspace $\pi_2(\ker\Psi)\subseteq H$ (hence on $\delta_1$), a contradiction. Thus $S=L_a*L_b$.

\emph{Step 3: Freeness and triviality of $N_a,N_b$.} For each $j\in\{a,b\}$, set $N_j=\langle\mathcal{A}_j\rangle\le L_j$. Since $\bar{j}y\bar{j}^{-1}=y^{\pm 1}$ for $y\in\mathcal{A}_j$ and $\bar{f}(N_j)=\{1\}$ while $\bar{f}(\bar{j})=j$ has infinite order, we have $L_j=N_j\rtimes\langle\bar{j}\rangle$. Furthermore $\bar{j}^2$ centralizes every $y\in\mathcal{A}_j$, so $N_j\times\langle\bar{j}^2\rangle\cong N_j\times\Z$ embeds as a subgroup of $L_j\le S$, giving $\cd_{\Z}(N_j\times\Z)\le\cd_{\Z}(S)\le 2$. For any left $\Z[N_j]$-module $M$, equip $M$ with the trivial $\Z$-action and tensor a projective $\Z[N_j]$-resolution $P_\bullet\to\Z\to 0$ over $\Z$ with the length-one free $\Z[\Z]$-resolution $0\to\Z[\Z]\xrightarrow{t_0-1}\Z[\Z]\to\Z\to 0$ to obtain a projective $\Z[N_j\times\Z]$-resolution of $\Z$. Because $t_0-1$ acts as zero on $M$, $\mathrm{Hom}_{\Z[N_j\times\Z]}(P_\bullet\otimes_{\Z} C_\bullet(\Z),M)$ splits in degree~$3$ with vanishing horizontal differential, yielding
\[
  0 = H^3(N_j\times\Z;\,M) \cong H^3(N_j;\,M)\oplus H^2(N_j;\,M),
\]
so $H^2(N_j;M)=0$ for every $\Z[N_j]$-module $M$ and $\cd_{\Z}(N_j)\le 1$. By the Stallings--Swan theorem~\cite{Stallings1968,Swan1969}, $N_j$ is free. If $N_j\ne\{1\}$, it admits a nonzero homomorphism $\chi\colon N_j\twoheadrightarrow\Z/2\Z$; because $\chi(y^{-1})=-\chi(y)=\chi(y)$ in $\Z/2\Z$, $\chi(\bar{j}y\bar{j}^{-1})=\chi(y)$ on every generator $y\in\mathcal{A}_j$, so $\chi$ is $\bar{j}$-invariant and extends to $L_j=N_j\rtimes\langle\bar{j}\rangle\twoheadrightarrow\Z/2\Z$ by $\chi(\bar{j})=0$ and across $S=L_a*L_b\twoheadrightarrow\Z/2\Z$ by zero on the other factor. The resulting surjection $S\twoheadrightarrow\Z/2\Z$ kills both $\bar{a}$ and $\bar{b}$, contradicting Lemma~\ref{lem:ak3-cores}(1) ($S_{\mathrm{ab}}\cong\Z^2$ on $([a],[b])$). Hence $N_a=N_b=\{1\}$, meaning $\bar{d}_0=\bar{z}=1$ in $S$; together with $\bar{z}_1=\dots=\bar{z}_m=1$, this gives $S=\langle\bar{a}\rangle*\langle\bar{b}\rangle\xrightarrow{\sim} F(a,b)$ via $\bar{f}$, so $\lambda$ is exact.
\end{proof}

\begin{lemma}\label{lem:surviving-states}
Let $\lambda\in G^{m+2}$ ($m\ge 1$, $h=2m\ge 2$) be an admissible width-$m$ system for $\mathrm{AK}(3)$ in which at least one state letter $x\in\{z_1,\dots,z_m\}$ is nonidentity in $S$. Then
\begin{equation}\label{eq:surviving-state-bounds}
  \Delta_8(\lambda) > 16 \qquad\text{and}\qquad \Delta_{10}(\lambda) > 1140 + 720 h^2 = 1140 + 2880 m^2.
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $\bar{x}^2\ne 1$ in $S$. For every raw word $w\in\Sigma_m^{j-2}$ ($j\ge 2$) with $f(w)=1$, both $x x w$ and $x x^{-1} w$ lie in $\Sigma_m^j$ with $f(x x w)=f(x x^{-1}w)=1$ (since $f(x)=1$), the two prefix maps $w\mapsto x x w$ and $w\mapsto x x^{-1}w$ have disjoint images in $\Sigma_m^j$ (differing in their second signed letter), and in $S$ one has $(\overline{x x w})(\overline{x x^{-1}w})^{-1}=\bar{x}^2\ne 1$, so at least one of the two strings is nonidentity in $S$. Summing over $w$ gives $\Delta_j(\lambda)\ge M_{j-2}(m)$. By~\eqref{eq:raw-moments-0}--\eqref{eq:mj-binom}, for $h\ge 2$ we have $\Delta_8(\lambda)\ge\allowbreak M_6(m)\ge\allowbreak M_6(0)=2192>16$ and $\Delta_{10}(\lambda)\ge\allowbreak M_8(m)\ge\allowbreak M_8(0)+\binom{8}{6}h^2 M_6(0)=\allowbreak 44264+61376 h^2>\allowbreak 1140+720 h^2$.

Suppose next that $\bar{x}\ne 1$ and $\bar{x}^2=1$ in $S$. We first rule out $\bar{x}\in Z(S)$: if $\bar{x}$ were a central involution of $S$, the spectral projection $P_-=\frac{1-\bar{x}}{2}$ on $H=\ell^2(S)$ would commute with both the left $S$-action and the right $\vN(S)$-action, making $H_-=\im P_-=\{\xi\in H:\bar{x}\cdot\xi=-\xi\}$ a closed two-sided submodule of von Neumann dimension $\dim_{\vN(S)}(H_-)=\allowbreak\langle P_-\delta_1,\delta_1\rangle=\allowbreak\frac{1}{2}\langle\delta_1-\delta_{\bar{x}},\delta_1\rangle=\frac{1}{2}$ (as $\bar{x}\ne 1$). Restricting~\eqref{eq:relator-op} to $H_-$ gives $\mathcal{Z}_-=\ker(D_-\colon H_-^{m+4}\to H_-^{m+2})\cong\allowbreak Z^1(S,H_-)$ of dimension $\dim_{\vN(S)}(\mathcal{Z}_-)\ge\allowbreak(m+4)\frac{1}{2}-(m+2)\frac{1}{2}=1$. Yet for every $c\in\mathcal{Z}_-$ and $g\in S$, centrality $\bar{x}g=g\bar{x}$ yields $(1-\bar{x})\cdot c(g)=(1-g)\cdot c(\bar{x})$; since $1-\bar{x}=2$ on $H_-$, $c(g)=\frac{1}{2}(1-g)\cdot c(\bar{x})$ is determined by $c(\bar{x})\in H_-$, embedding $\mathcal{Z}_-$ injectively into $H_-$ and forcing $1\le\dim_{\vN(S)}(\mathcal{Z}_-)\le\frac{1}{2}$, a contradiction.

Thus $\bar{x}$ is a noncentral involution, so some generator $y\in\{a,b,\allowbreak z_1,\dots,\allowbreak z_m,u,v\}$ satisfies $\bar{x}\bar{y}\ne\bar{y}\bar{x}$ in $S$ (in particular $y\ne x$ as letters). For every raw return $w\in\Sigma_m^{j-3}$ ($j\ge 3$) with $f(w)=1$, compare $x y y^{-1}w$ and $y x y^{-1}w$ in $\Sigma_m^j$: both have readout $1$, their first letters $x\ne y$ make the two sets of $M_{j-3}(m)$ strings disjoint, and in $S$ their quotient $(\overline{x y y^{-1}w})(\overline{y x y^{-1}w})^{-1}$ equals $\bar{x}\bar{y}\bar{x}^{-1}\bar{y}^{-1}\ne 1$. Hence $\Delta_j(\lambda)\ge M_{j-3}(m)$. By~\eqref{eq:raw-moments-0}--\eqref{eq:mj-binom}, for $h\ge 2$ we obtain
\[
\begin{aligned}
  \Delta_8(\lambda) &\ge M_5(m) \ge \binom{5}{4}h M_4(0) = 600 h \ge 1200 > 16,\\
  \Delta_{10}(\lambda) &\ge M_7(m) \ge \binom{7}{6}h M_6(0) + \binom{7}{4}h^3 M_4(0)\\
                       &= 15344 h + 4200 h^3 > 1140 + 720 h^2,
\end{aligned}
\]
since $15344 h\ge 30688>1140$ and $4200 h^3\ge 8400 h^2>720 h^2$.
\end{proof}

\subsection{Explicit witnesses, quotient squeeze, and the finite-order caveat}\label{subsec:witnesses}

We specify the width-zero sharp, tiny, and mixed witnesses directly by literal words in $G=F(a,b,u,v)$. Define the reduced strings $s_0$ (length~$71$) and $T_0$ (length~$83$) by
\begin{equation}\label{eq:seed-strings}
\begin{aligned}
  s_0 &= \w{aaaaBABVBVBVBVubbbbaBBBBUbubbbbAAAAB}\\
      &\qquad \cdot \w{vbabABvbabABvbabABBBBBUbubbbbaBBBBU},\\
  T_0 &= \w{bbbVBVBVabuBUAubbbbAAABAvUaubUBAvbvbvBBab}\\
      &\qquad \cdot \w{ubbbbAAABAbbVBVBVabuBUAuVabaaaBBBBUaaaBBBB},
\end{aligned}
\end{equation}
and define three width-zero pairs $(A,B)$, $(A',B')$, and $(A,B'')$ in $F(a,b,u,v)^2$ as the free reductions of
\begin{equation}\label{eq:witness-defs}
\begin{aligned}
  B &= u R^{-1}(\Cj{a^2}{s_0})(\Cj{a}{s_0})s_0,\quad A = s_0 B;\\
  B' &= T_0,\quad A' = \w{aBAB}\,T_0\,\w{Vab};\qquad B'' = B\,[z,v],
\end{aligned}
\end{equation}
where $z=v W^{-1}$. In the alternating group $A_5$ on $\{1,2,3,4,5\}$, compose permutations functionally from right to left ($(\sigma\tau)(k)=\sigma(\tau(k))$), and number the $60$ elements of $A_5$ from $0$ to $59$ in lexicographic order of their image tuples $(\sigma(1),\dots,\sigma(5))$.

\begin{table}[t]
\centering
\caption{Width-zero admissible witnesses for $\mathrm{AK}(3)$ from~\eqref{eq:seed-strings}--\eqref{eq:witness-defs}, their $A_5$ representations (right-first composition) and zero-based lexicographic $A_5$ indices, certified flag vectors $(V,U,C,X_1,X_2)$, and deficits.}\label{tab:witnesses}
{\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llllcrr@{}}
\toprule
Witness & Lengths & $A_5$ images $(a,b,u,v)$ & $A_5$ indices & Flags & $\Delta_8$ & $\Delta_{10}$ \\
\midrule
Sharp $(A,B)$   & $(276,215)$ & $((345),(12)(45),1,(13)(24))$      & \w{[1,12,0,30]} & \w{10011} & $0$  & $40$   \\
Tiny $(A',B')$  & $(88,83)$   & $((345),(354),(13)(24),(354))$     & \w{[1,2,30,2]}  & \w{01100} & $16$ & $1140$ \\
Mixed $(A,B'')$ & $(276,231)$ & $((345),(354),(13)(24),(124))$     & \w{[1,2,30,19]} & \w{11111} & $16$ & $1180$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proposition}\label{prop:witnesses}
The pairs $(A,B)$, $(A',B')$, and $(A,B'')$ of~\eqref{eq:seed-strings}--\eqref{eq:witness-defs} are admissible width-zero systems for $\mathrm{AK}(3)$ attaining the exact flag vectors and deficits in Table~\ref{tab:witnesses}. In particular, $(A,B)$ is inexact with $N_8(S)=44264$ ($\Delta_8=0$) and $N_{10}(S)=950628$ ($\Delta_{10}=40$), verified both by Table~\ref{tab:cores} and independently by a two-sided quotient squeeze without core classification. Appending $m\ge 1$ literal state rows $z_1,\dots,z_m$ to $(A',B')$ gives an inexact width-$m$ system attaining $\Delta_8=16$ and $\Delta_{10}=1140+2880 m^2$.
\end{proposition}
\begin{proof}
Direct free reduction of~\eqref{eq:seed-strings}--\eqref{eq:witness-defs} confirms $|A|=276$, $|B|=215$, $|A'|=88$, $|B'|=83$, $|B''|=231$, $p(s_0)=a b^{-1}$, $p(B)=b$, $p(A)=a$, $p(B')=b$, $p(A')=a b^{-1}a^{-1}b^{-1}\cdot b\cdot a b=a$, $p([z,v])=1$, and $f(s_0)=f(T_0)=f([z,v])=1$, whence all three pairs satisfy $p(\lambda)=(a,b)$ and $f(\lambda)=(1,1)$.

For $(A,B)$, note $A B^{-1}=s_0$ freely, so $(\Cj{a^2}{(A B^{-1})})(\Cj{a}{(A B^{-1})})(A B^{-1})B^{-1}=\allowbreak R u^{-1}$ in the free group $F(a,b,u,v)$. Thus $\bar{u}=\overline{R}$ holds universally in $S_{\mathrm{sharp}}=F(a,b,u,v)/\nc{}{A,B}$, forcing $U=C=0$. Under the homomorphism $\rho_{\mathrm{sharp}}\colon F(a,b,u,v)\to A_5$ of Table~\ref{tab:witnesses}, one verifies $\rho_{\mathrm{sharp}}(A)=\rho_{\mathrm{sharp}}(B)=1$ (so $\rho_{\mathrm{sharp}}$ factors through $S_{\mathrm{sharp}}$), whereas $\rho_{\mathrm{sharp}}(W)=(12)(35)\ne\allowbreak(13)(24)=\rho_{\mathrm{sharp}}(v)$ and $\rho_{\mathrm{sharp}}$ sends the cores $V,X_1,X_2$ to nonidentity permutations in $A_5$, certifying $V=X_1=X_2=1$, $\Delta_8=0$, and $\Delta_{10}=40$. Independently of Table~\ref{tab:cores}, because $\bar{u}=\overline{R}\in\langle\bar{a},\bar{b}\rangle$ in $S_{\mathrm{sharp}}$, equipping $F(a,b,v)$ with the eight-letter signed generator list $(a,b,R,v)^{\pm 1}$ yields a chain of marked epimorphisms
\[
  F(a,b,v) \twoheadrightarrow S_{\mathrm{sharp}} \twoheadrightarrow \im(f\times\rho_{\mathrm{sharp}}) \twoheadrightarrow F(a,b).
\] Because homomorphisms preserve word identities, raw return counts at any even length $2r$ (computed directly as $\sum_y H_r(y)^2$ from the depth-$r$ half-word histogram $H_r$) can only increase along this chain; at $2r=8$ both $F(a,b,v)$ and $\im(f\times\rho_{\mathrm{sharp}})$ give $44264=M_8(0)$, and at $2r=10$ both give $950628=M_{10}(0)-40$, squeezing $N_8(S_{\mathrm{sharp}})=44264$ and $N_{10}(S_{\mathrm{sharp}})=950628$ unconditionally.

For $(A',B')$, note $\w{aBAB}\cdot v^{-1}\cdot\w{ab}=(ab)^{-1}W v^{-1}(ab)$ in $F(a,b,u,v)$, so $A'=B'=1$ in $S_{\mathrm{tiny}}$ forces $\bar{v}=\overline{W}$ universally and hence $V=X_1=X_2=0$. The $A_5$ assignment \w{[1,2,30,2]} of Table~\ref{tab:witnesses} kills $(A',B')$ and maps both $U$ and $C$ to nonidentity permutations ($\rho_{\mathrm{tiny}}(R)=(345)\ne\allowbreak(13)(24)=\rho_{\mathrm{tiny}}(u)$), certifying $(V,U,C,X_1,X_2)=(0,1,1,0,0)$, $\Delta_8=16$, and $\Delta_{10}=1140$. Appending $(z_1,\dots,z_m)$ to $(A',B')$ presents the identical group $S_{\mathrm{tiny}}$ with $\bar{z}_k=1$, so~\eqref{eq:d8-binom}--\eqref{eq:d10-binom} give $\Delta_8=16$ and $\Delta_{10}=1120+720(2m)^2+20=1140+2880 m^2$. Finally, on $(A,B'')$, the $A_5$ assignment \w{[1,2,30,19]} kills $(A,B'')$ and sends all five cores of Table~\ref{tab:cores} to nonidentity permutations, certifying $(1,1,1,1,1)$ and $\Delta_{10}=1180$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ak3-deficit}]
Let $\lambda\in G^{m+2}$ ($m\ge 0$) be an inexact admissible system for $\mathrm{AK}(3)$. If $m>0$ and some state $z_k$ survives in $S$, Lemma~\ref{lem:surviving-states} already yields $\Delta_8(\lambda)>16$ and $\Delta_{10}(\lambda)>1140+2880 m^2$. Assume therefore that $z_1=\dots=z_m=1$ in $S$, so~\eqref{eq:d8-binom}--\eqref{eq:d10-binom} and Proposition~\ref{prop:hilbert-dichotomy} apply, and inexactness implies $(U,V)\ne(0,0)$:
\begin{itemize}
\item \emph{Case $U=0$, $V=1$:} Lemma~\ref{lem:ak3-cores}(3) gives $C=0$, so Proposition~\ref{prop:hilbert-dichotomy} forces $X_1=X_2=1$. At $m=0$ ($h=0$), $\Delta_8=0$ and $\Delta_{10}=20(0+1+1)=40$. For $m>0$ ($h=2m\ge 2$), $\Delta_8=112 h\ge 224>16$ and $\Delta_{10}=40+8820 h+1680 h^3>1140+720 h^2=1140+2880 m^2$.
\item \emph{Case $U=1$, $V=0$:} Lemma~\ref{lem:ak3-cores}(3) gives $X_1=X_2=0$, so Proposition~\ref{prop:hilbert-dichotomy} forces $C=1$. Thus $\Delta_8=16$ and $\Delta_{10}=(1120+720 h^2)+20=1140+2880 m^2$ for all $m\ge 0$.
\item \emph{Case $U=1$, $V=1$:} Either $C=1$ (giving $C+X_1+X_2\ge 1$), or $C=0$, in which case Proposition~\ref{prop:hilbert-dichotomy} forces $X_1=X_2=1$ (giving $C+X_1+X_2=2\ge 1$). Hence $\Delta_8=16+112 h\ge 16$ and $\Delta_{10}\ge(1120+720 h^2)+20+(8820 h+1680 h^3)\ge 1140+2880 m^2$ (strict for $m>0$), with $\Delta_{10}\in\{1140,1160,1180\}$ at $m=0$.
\end{itemize}
Combining all cases with the attaining witnesses of Proposition~\ref{prop:witnesses} establishes the sharp table of inexact minima. Because exactness yields $\Delta_j(\lambda)=0$ for all $j\ge 0$ while every inexact system of any width $m\ge 0$ satisfies $\Delta_{10}(\lambda)\ge\min\{40,1140+2880 m^2\}=40$ (and $\Delta_8(\lambda)\ge 16$ when $m>0$), we obtain $\Delta_{10}(\lambda)<40\Leftrightarrow\text{exact}$ at all $m\ge 0$ and $\Delta_8(\lambda)<16\Leftrightarrow\text{exact}$ for $m>0$, while the inexact pair $(A,B)$ attains equality $\Delta_{10}=40$ at $m=0$. At $m=0$, $\Delta_{10}-70\Delta_8=20(C+X_1+X_2)\ge 0$ vanishes if and only if $C=X_1=X_2=0$, which by Proposition~\ref{prop:hilbert-dichotomy} is equivalent to exactness.
\end{proof}

We conclude Section~\ref{sec:ak3} by isolating a sufficient order hypothesis on the auxiliary simultaneous-inversion implication $X_1=X_2=0\Rightarrow V=0$.

\begin{proposition}\label{prop:finite-order-caveat}
Let $\lambda\in G^{m+2}$ ($m\ge 0$) be an admissible width-$m$ system for $\mathrm{AK}(3)$ with $z_1=\dots=z_m=1$ in $S$, and suppose $X_1=X_2=0$ (both $P_1$ and $P_2$ invert $\bar{z}$ in $S$).
\begin{enumerate}
\item If $\bar{z}$ does not have finite order $r>1$ in $S$, then $V=0$ ($\bar{z}=1$ in $S$).
\item If $\bar{z}\in S$ has finite order $r>1$, the subspace $\ker_{H}(1-\bar{z}^{-1})$ has von Neumann dimension $1/r>0$; the cocycle dimension bound guarantees only $\dim_{\vN(S)}\{c\in\mathcal{Z}:c(\bar{z})=c(\bar{a})=c(\bar{b})=0\}\ge(1+1/r)-2/r=1-1/r<1$, which does not force norm-density of $\bar{d}_0$-evaluations in $H$. Excluding torsion in $S$ (for instance under the contractible-subcomplex local-indicability assertion of~\cite[Corollary~B]{BIKM2026}, noting that attaching $2$-cells for $u,v$ to $X_S$ gives a simply connected $2$-complex by tip erasure and admissibility, of Euler characteristic~$1$, hence acyclic and contractible by Hurewicz and Whitehead) rules out $r>1$ without requiring any division-ring embedding.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), suppose toward a contradiction that $\bar{z}\ne 1$ has infinite order in $S$ and $\overline{P}_i\bar{z}\overline{P}_i^{-1}=\bar{z}^{-1}$ for $i=1,2$. Set $\mathcal{Z}_0=\ker(\mathrm{ev}_z\colon\mathcal{Z}\to H)$, so $\dim_{\vN(S)}(\mathcal{Z}_0)\ge 2-1=1$ by~\eqref{eq:z1-dim}. For every $c\in\mathcal{Z}_0$ ($c(\bar{z})=0$), the relation $\overline{P}_i\bar{z}=\bar{z}^{-1}\overline{P}_i$ gives $c(\overline{P}_i)=c(\overline{P}_i\bar{z})=c(\bar{z}^{-1}\overline{P}_i)=\bar{z}^{-1}\cdot c(\overline{P}_i)$, so $(1-\bar{z}^{-1})\cdot c(\overline{P}_i)=0$. Because $\bar{z}$ has infinite order in $S$, $\ker_H(1-\bar{z}^{-1})=\{0\}$, forcing $c(\overline{P}_1)=c(\overline{P}_2)=0$ and hence $c(\bar{a})=c(\bar{b})=0$ since $(P_1,P_2)$ generates $F(a,b)$. Because $S=\langle\bar{a},\bar{b},\bar{z},\bar{d}_0\rangle$, evaluation $\mathrm{ev}_{d_0}\colon\mathcal{Z}_0\to H$, $c\mapsto c(\bar{d}_0)$, is injective, giving $\dim_{\vN(S)}(\mathcal{Z}_0)=1=\dim_{\vN(S)}(H)$ and norm-density of $\mathrm{ev}_{d_0}(\mathcal{Z}_0)$ in $H$~\cite[Lemma~1.13]{Lueck2002}. In particular $\bar{d}_0$ has infinite order in $S$: if $\bar{d}_0^q=1$ ($q\ge 1$ minimal, allowing $q=1$), then $0=c(\bar{d}_0^q)=(\sum_{k=0}^{q-1}\bar{d}_0^k)\cdot c(\bar{d}_0)$ on a dense subset of $H$, impossible for the nonzero operator $\sum_{k=0}^{q-1}\bar{d}_0^k\in\Z[S]$.

Put $L_1=\langle\bar{a},\bar{b},\bar{z}\rangle\le S$, so $c|_{L_1}\equiv 0$ for all $c\in\mathcal{Z}_0$. If $L_1*\langle\bar{d}_0\rangle\twoheadrightarrow S$ were not injective, write nontrivial words in $L_1*\langle\bar{d}_0\rangle$ over the step alphabet $(L_1\setminus\{1\})\sqcup\{\bar{d}_0,\bar{d}_0^{-1}\}$ with no two adjacent $L_1$-steps and no adjacent $\bar{d}_0^{\pm 1},\bar{d}_0^{\mp 1}$, and choose a nonempty relation $w=s_1\dots s_N=1$ in $S$ of minimal step count $N\ge 2$. By minimality, $w$ is cyclically reduced in this step alphabet (no cyclic boundary merger in $L_1$ or $\bar{d}_0^{\pm 1}\bar{d}_0^{\mp 1}$ backtrack), contains at least one $\bar{d}_0^{\pm 1}$ step, and has pairwise distinct prefix vertices $v_0=1,v_1=s_1,\dots,v_{N-1}\in S$ ($v_N=v_0$). Since $c(\bar{d}_0^{-1})=-\bar{d}_0^{-1}\cdot c(\bar{d}_0)$, for every $c\in\mathcal{Z}_0$ we have
\[
  0 = c(w) = \Bigl(\sum_{s_t=\bar{d}_0} v_{t-1} - \sum_{s_{t'}=\bar{d}_0^{-1}} v_{t'}\Bigr)\cdot c(\bar{d}_0).
\]
Distinctness of $v_0,\dots,v_{N-1}$ means $v_{t-1}=v_{t'}$ could hold only for $t-1\equiv t'\pmod N$, which would make $s_{t'}s_t=\bar{d}_0^{-1}\bar{d}_0$, excluded by cyclic reduction. Thus the $\Z[S]$-coefficient is nonzero and annihilates the dense subspace $\mathrm{ev}_{d_0}(\mathcal{Z}_0)\subseteq H$, a contradiction. Consequently $S=L_1*\langle\bar{d}_0\rangle\cong L_1*\Z$, projecting onto $\Z$ while killing $L_1\ni\bar{a},\bar{b}$, contradicting $S_{\mathrm{ab}}\cong\Z^2$ on $([a],[b])$ (Lemma~\ref{lem:ak3-cores}(1)).

For~(2), if $\bar{z}$ has finite order $r>1$, $P_z=\frac{1}{r}\sum_{k=0}^{r-1}\bar{z}^k$ is the orthogonal projection onto $\ker_H(1-\bar{z}^{-1})$, of trace $\langle P_z\delta_1,\delta_1\rangle=1/r$. Since $0=c(\bar{z}^r)=r P_z\cdot c(\bar{z})$ forces $\im(\mathrm{ev}_z)\subseteq\ker P_z$ (dimension $1-1/r$), $\dim_{\vN(S)}(\mathcal{Z}_0)\ge 2-(1-1/r)=1+1/r$, while $(1-\bar{z}^{-1})\cdot c(\overline{P}_i)=0$ restricts $(c(\overline{P}_1),c(\overline{P}_2))$ to $(\im P_z)^2$ of dimension $2/r$; intersecting with $c(\overline{P}_1)=c(\overline{P}_2)=0$ leaves lower bound $(1+1/r)-2/r=1-1/r<1$. This estimates what the argument guarantees. It neither constructs such an element nor asserts equality in the lower bound.
\end{proof}

\section{Counterexamples to automatic single-system success}\label{sec:counterexamples}

Each sufficient criterion in Sections~\ref{sec:minimum}--\ref{sec:descent} tests a \emph{supplied} system $\lambda$. The following explicit examples on the ordinary target $P=(a,b)$ ($\beta(P)=0$) show that an exact system need not be reversible, need not reach $G$ under dependence closure, and need not satisfy any rank-two omitted-coordinate hypothesis even when projected from a genuine one-pair trace.

\begin{table}[t]
\centering
\caption{Falsification and boundary controls on $P=(a,b)$ in rank $n=2$ (verified by deterministic Stallings folding; $r=a u^{-1}=\w{aU}$, $s=b v^{-1}=\w{bV}$, formulas in Proposition~\ref{prop:counterexamples}).}\label{tab:controls}
{\scriptsize\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrll@{}}
\toprule
Control system $\lambda$ & $m$ & $|V_K|$ & Join ranks & Outcome \\
\midrule
Non-basis $S_3$ $(\Cj{h_1}{r},\,s)$        & $0$ & $10$ & $4^{18},\,5^{27}$  & Exact, $K\ne G$, $J_*=G$ ($1$ step) \\
Separated $(\w{UaaUAu},\,\w{VbbVBv})$      & $0$ & $7$  & $4^{10},\,5^{11}$  & Exact, $\crk^G(K)=2$, $J_*=G$ ($2$ steps) \\
Coupled pair $\lambda_{\mathrm{cpl}}$      & $0$ & $27$ & $5^{351}$          & Exact, stalled $J_*=K$, $\crk^G(J_*)=2$ \\
Lifted \w{ac-02322} $\lambda_{\mathrm{sair}}$ & $0$ & $28$ & $5^{378}$       & Exact, stalled $J_*=K$, $K\cap C'=F(a,b)$ \\
One-pair trace $(A_1,B_1,C_1|_{w=1})$      & $1$ & $34$ & $5^{17},\,6^{544}$ & Exact, $\langle K,x\rangle=G$, cuts $2^3$ \\
Proper-image width-one trace               & $1$ & $9$  & $5^{11},\,6^{25}$  & Exact, $\rk L=4$, $\rk p(L)=3$ \\
Active-state $\lambda_{\mathrm{act}}$      & $1$ & $7$  & $5^4,\,6^{17}$     & Inexact, $\langle K,x\rangle=G$, core~$9$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proposition}\label{prop:counterexamples}
For the target $P=(a,b)\in F(a,b)^2$, put $r=a u^{-1}$ and $s=b v^{-1}$. The seven admissible systems summarized in Table~\ref{tab:controls} satisfy the following properties:
\begin{enumerate}
\item \emph{Exactness without reversibility.} Setting $h_1=[r,\Cj{a}{r}]$ gives the exact width-zero pair $\lambda=(\Cj{h_1}{r},s)=(\w{aUaaUAuuAUaaUUauAAuA},\w{bV})$ ($\nc{G}{\lambda}=\nc{G}{r,s}$). Under $G\to S_3$ sending $a=(13)$, $u=(12)(13)=(132)$ (right-first), and $b=v=1$, one has $\lambda_1\mapsto(13)$ and $\lambda_2\mapsto 1$, so $K=\langle a,b,\lambda\rangle$ maps onto $\langle(13)\rangle$ of order~$2$ and misses $u$; hence $\lambda$ is not reversible, although one dependent join of $u$ reaches $J_*=G$.
\item \emph{Positive join-corank drop along descent.} The exact width-zero pair $\lambda=(\w{UaaUAu},\w{VbbVBv})=(\Cj{u^{-1}a}{r},\Cj{v^{-1}b}{s})$ satisfies $\crk^G(K)=2$: mapping $G\to\mathbb{F}_3^2\rtimes C_2$ (inversion action) by $a,b\mapsto(0,1)$ and $r,s\mapsto(e_1,1),(e_2,1)$ sends $K$ into $\{(0,0),(0,1)\}$ (missing a two-dimensional translation space, which one extra element cannot span). Nevertheless, two dependent vertex joins ($u$, then $v$) reach $J_*=G$ ($\crk^G(J_*)=0$), certifying $P\ac(a,b)$ by Theorem~\ref{thm:descent}(1).
\item \emph{Stalled dependence closure and failure of all width-zero factor cuts.} Define $\lambda_{\mathrm{cpl}}=(\Cj{g'}{r},\Cj{h'}{s})$ at width~$0$ from $g'=\w{BAABBAA}\,r^2 s b a r s$ and $h'=\w{ABABAABB}\,s^2 r a b r s r$, namely
\[
\begin{aligned}
  \lambda_{\mathrm{cpl}} = \bigl(&\w{BAABBAUaUbVbaaUbVaUvBuAABvBuAuabbaab},\\
                                 &\w{ABABAABVbVaUabaUbVaUbVuAvBuABAuAvBvbaababa}\bigr).
\end{aligned}
\]
Then $p(\lambda_{\mathrm{cpl}})=(a,b)$, $\nc{G}{\lambda_{\mathrm{cpl}}}=\nc{G}{r,s}$ (exact), $|V(\Gamma_K)|=27$, and all $\binom{27}{2}=351$ vertex joins have rank~$5$, so $J_*=K$ with $\crk^G(J_*)=2$. More strongly, for $Y=(\w{BBaabA},\w{BBBBBAbbbba})$ (\w{ac-02322} in~\cite{SAIR2026}, which reduces to $(a,b)$ by $46$ ordinary moves), applying any ordinary move path $Y\leadsto(a,b)$ with conjugators in $F(a,b)$ to $Y(r,s)$ produces an exact width-zero pair $\lambda_{\mathrm{sair}}$ leaving $K=\langle a,b,Y(r,s)\rangle$ invariant: $|V(\Gamma_K)|=28$, all $\binom{28}{2}=378$ vertex joins have rank~$5$ ($J_*=K$, $\crk^G(J_*)=2$), and all four sign-consistent directed subgraphs of $\Gamma_Y$ are acyclic, so $\langle Y(u^{-1},v^{-1})\rangle\le F(u,v)$ contains no primitive element of $F(u,v)$ and $K\cap C'=F(a,b)$ for \emph{every} rank-three free factor $C'<G$ containing $F(a,b)$.
\item \emph{Genuine width-one trace missing all three coordinate cuts.} With state $x$ and extra tip $w$, put $A_1=\Cj{[x,v]}{r}$, $k_1=A_1^{-1}a$, $B_1=\Cj{[x,k_1]}{s}$, and $C_1=\Cj{[u,v]}{(x w^{-1})}$. Together with $(a,b,x)$, $(A_1,B_1,C_1)$ is a free basis of $F(a,b,x,u,v,w)$ (recovering $v$ from $B_1$, $u$ from $A_1$, and $w$ from $C_1$). Projecting $w=1$ gives an exact width-one system $\lambda=(A_1,B_1,C_1|_{w=1})$ lifting via Proposition~\ref{prop:one-pair} ($\langle K,x\rangle=G$, $J_*=G$), yet $K\cap F(a,b,u,v)$, $K\cap F(a,b,x,v)$, and $K\cap F(a,b,x,u)$ all have rank~$2$ (missing~\eqref{eq:omitted-tip-hyp} for both tips).
\item \emph{Proper erased image and active-state rejection at width one.} Setting $h_0=\Cj{x b^{-1}}{r}\cdot r\cdot(x w^{-1})\cdot r^{-2}$, $c_0=v(x w^{-1})b^{-1}$, and $\ell_0=r^{-1}(\Cj{c_0}{r^{-1}})h_0 r^2$ gives a reversible full system $(r,c_0^{-1}\ell_0,\ell_0)$; after $w=1$, $\lambda$ is exact with $L=K\cap F(a,b,x,u)$ of rank~$4$ while $p(L)=\langle a,b,\w{xBabXaxAA}\rangle<F(a,b,x)$ is proper of rank~$3$ ($7$ vertices), illustrating Theorem~\ref{thm:omitted-tip} with $p(L)\ne D$. Finally, $\lambda_{\mathrm{act}}=(r,s,x^2(\Cj{u}{x})x^{-1}(\Cj{u}{x})^{-1})$ satisfies $\langle K,x\rangle=G$ and forces $u=a,v=b$ modulo $x=1$, yet Proposition~\ref{prop:one-pair} rejects $\lambda_{\mathrm{act}}$ as inexact via its projected kernel relator $\w{ATTatAtaT}$ of cyclic length~$9$.
\end{enumerate}
\end{proposition}
\begin{proof}
For the graph checks form a based bouquet from the listed generators. For each edge also insert its formal inverse. Merge endpoints of equal letters leaving a common vertex and remove duplicate edges, repeating until deterministic. Count one edge per inverse pair, so the rank is $E-V+1$. For each unordered pair of vertices make one identification in a fresh copy and repeat the fold. For the intersections use the base component after deleting the omitted letters. This gives Table~\ref{tab:controls}. The substitutions in~(1) and~(2) follow by multiplying permutations or using $(v,i)(w,j)=(v+(-1)^iw,i+j)$, with indices modulo two. In~(3) the prefixes of $g',h'$ are the inverses of the tip erasures of their remaining parts, so both conjugators erase to $1$.

For reproducibility the following path takes $Y$ to $(a,b)$. Read left to right, numbering rows from zero. After the row index, \w{!} inverts, \w{+} appends the other row, and a word conjugates by that word on the left. The certificate coalesces consecutive conjugations of a single row in a recorded path for this instance.
{\small
\begin{verbatim}
1BBBBabbbbb 1+ 1BBabbbbbA 1+ 1! 1BBabA 0+ 1! 1b 0! 0BAbb
1+ 1! 1Ab 0! 0bAb 1+ 1! 1abAbAbbABaB 0! 0aBBaB 1+
0bbAbbAbbAbbAbbAbA 1bAbbA 0+ 0bbAbbAbbABaBaBBaBBaBB 1! 0+
1+ 1+ 1+ 1aBB 1+ 1aBB 0+ 1+ 1B 1+ 1B 0! 1+ 0+ 0! 1+ 1! 0+
\end{verbatim}
}
After the successive substitutions one obtains $(a,b)$ by free reduction. On $Y(r,s)$ the same operations project under $p$ to this path. They preserve both the subgroup generated together with $a,b$ and the ambient normal closure of the two rows, initially $\nc{G}{r,s}$ by substituting $r,s$ into a reduction of $Y$. This proves exactness.

For each choice of signs retain only the corresponding directed edges in $\Gamma_Y$. Repeated deletion of sinks leaves no vertices in any of the four runs. Every cyclically reduced primitive of rank two has consistent signs in each generator by the primitive-word description of Osborne and Zieschang~\cite[Theorem~1.2]{OsborneZieschang1981}. A primitive in the subgroup would yield such a nonempty cyclic path after removing the conjugating stem. Simultaneous inversion of the named generators preserves primitivity. If $F(a,b)<I=K\cap C'$, then $F(a,b)$ is a free factor of $I$, and $I$ is a free factor of $K$ by Kurosh. Thus $I_{\rm ab}$ embeds as a direct summand of $G_{\rm ab}$ inside $C'_{\rm ab}$, necessarily of rank three and equal to $C'_{\rm ab}$. Killing $a,b$ maps $C'$ onto a cyclic free factor of $F(u,v)$ and maps $I$ onto that entire factor by abelianization. This contradicts the absence of primitives in $\langle Y(u^{-1},v^{-1})\rangle$.

In~(4) the three successive recoveries are Nielsen changes of the three tip generators. In~(5) the full tuple recovers $r,c_0,h_0$ and then $u,w,v$ by elementary basis changes. Its erasure is $(a,b,x)$ and its readout is trivial. After projection $K=\langle a,b,r,h_0,c_0\rangle$ with $c_0=vxb^{-1}$, so a basis change of $v$ exhibits $L=\langle a,b,r,h_0\rangle$. The last test kills $r,s$, hence replaces $u,v$ by $a,b$. Renaming $x$ as $t$ gives the word $\w{ttatATaTA}$ with cyclic core $\w{ATTatAtaT}$ up to rotation and inversion.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

We used the Python standard library (version 3.12.3). All inputs for the proofs are specified above.
\begin{enumerate}
\item \emph{Raw $\mathrm{AK}(3)$ return counts and independent tree check.} Midpoint half-word enumeration over $\Sigma_0^5$ ($32768$ raw strings) reproduces~\eqref{eq:raw-moments-0} and Table~\ref{tab:cores}. As an independent cross-check without raw-word enumeration, enumerating freely reduced half-words through length~$5$, pairing them by readout and restoring raw multiplicities via the eight-regular-tree walk recurrence produces the identical sequence $(1,0,8,0,120,0,2192,14,44264,882,950668)$ and identical five-core table. If $c_{j,r}$ counts walks of length $j$ to each fixed reduced vertex at distance $r$, start with $c_{0,r}=\mathbf 1_{r=0}$ and use $c_{j+1,0}=8c_{j,1}$ and $c_{j+1,r}=c_{j,r-1}+7c_{j,r+1}$ for $r>0$. Multiply half multiplicities and reduce across the seam before taking cyclic cores.
\item \emph{Witness reconstruction and sharp squeeze.} Free reduction of~\eqref{eq:seed-strings}--\eqref{eq:witness-defs} reconstructs $(A,B)$, $(A',B')$, and $(A,B'')$, verifies admissibility, universal free-group identities, and all $A_5$ evaluations in Table~\ref{tab:witnesses}, and runs the two-sided depth-$4$ and depth-$5$ histogram squeeze of Proposition~\ref{prop:witnesses} ($44264$ at length~$8$ and $950628$ at length~$10$).
\item \emph{Folding, width-one lifting, and dependence-closure suite.} Deterministic Stallings folding with edge-potential tracking reproduces Example~\ref{ex:strict-weakening}, all seven rows of Table~\ref{tab:controls}, and dependence-descent rejections on $(A,B)$ ($41$ vertices, $21$ rank-$4$ joins, adjoining $v$ gives a projected cyclic core of length~$37$) and $(A',B')$ ($65$ vertices, $12$ rank-$4$ joins, adjoining $u^{-1}$ gives a projected cyclic core of length~$99$). To implement the projected-word step, give old edges their readout weights and the new path total weight $t f(g)$. For a fold of edges of weights $a',b'$ with common source and distinct targets, change edge weights by $w_{ij}\mapsto h_i^{-1}w_{ij}h_j$ choosing $h$ so $a'h_i=b'h_j$ at the two targets, keeping the base potential trivial. This preserves every based weight. At equal targets read $a'(b')^{-1}$ up to conjugacy.

As an ancillary check for Remark~\ref{rem:pure-subst-contrast}, pure-substitution join-corank folding on $580$ ordinary rank-two control occurrences ($573$ instances from~\cite{SAIR2026} and a local $C(5)$, followed by $\mathrm{AK}(2)=(a^2 b^{-3},W)$, $C(5)=(\w{AABBBBBabbbb},\w{ABBBAAB})$, \w{ac-00742} $=(\w{BBAbABa},\w{BAbABaBAba})$, and $R_k=(b^k a^2 b^{-k}a^{-1},b^{k+1}a^2 b^{-k}a^{-1})$ for $k=2,3,4$) yields corank~$2$ on the first $576$ pairs and corank~$1$ on \w{ac-00742} and $R_2,R_3,R_4$ (while the fixed words for $\mathrm{AK}(3)$ and $P_1=(a^3 b^{-8},b a b^2 a^{-2})$ have pure join corank~$2$). The repeated $C(5)$ leaves $579$ distinct controls. These aggregate counts describe a project sample, which is not bundled with the manuscript and is unnecessary for the proofs. The $C(5)$ path in this sample used Pragyaan Gaur's search and certificate tools~\cite{Gaur2026}. No conclusion on ordinary solvability follows from either corank-two observation.
\end{enumerate}

\emph{Formal verification boundary.} The proofs here are mathematical arguments and finite computations. We supply no Lean formalization of the main theorems. In related Lean~4.34.1 work the precursor room orders the generators as $((X,Z),T)$. The third target and the named pair use the orientation in~\eqref{eq:ak3}, with the inverse target defined separately. Exact rows there refer to equality of normal span with a kernel. A forest criterion concerns a stable unit, and a separate $A_5$ signal measures finite evaluations. Neither computes the deficits in~\eqref{eq:deficit-def}. The rank-two minima grid has width zero. The adapted-list comparison uses multisets and does not retain specified loops. In related single-pair work the tips precede data, padding is prepended, joint responses erase the new data, and return at the same height concerns a composite of partial maps. A port must specify the marking, erase only the intended tips, and count raw signed strings with multiplicity. It would also need the classical group-theoretic and Hilbert-module inputs used above.

\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{AkbulutKirby1985}
Selman Akbulut and Robion Kirby, \emph{A potential smooth counterexample in
  dimension 4 to the {P}oincar\'e conjecture, the {S}choenflies conjecture, and
  the {A}ndrews--{C}urtis conjecture}, Topology \textbf{24} (1985), no.~4,
  375--390, DOI 10.1016/0040-9383(85)90010-2.

\bibitem{AndrewsCurtis1965}
J.~J. Andrews and M.~L. Curtis, \emph{Free groups and handlebodies}, Proc.
  Amer. Math. Soc. \textbf{16} (1965), 192--195, DOI 10.2307/2033843.

\bibitem{BIKM2026}
Laurent Bartholdi, Vasily Ionin, Artem Kuzminskiy, and Roman Mikhailov,
  \emph{On the {W}hitehead asphericity conjecture}, Preprint,
  arXiv:2612.22493v1, 2026.

\bibitem{BellMishna2020}
Jason Bell and Marni Mishna, \emph{On the complexity of the cogrowth sequence},
  J. Comb. Algebra \textbf{4} (2020), no.~1, 73--85, arXiv:1805.08118, DOI
  10.4171/JCA/39.

\bibitem{BogopolskiSviridov2008}
Oleg Bogopolski and Konstantin Sviridov, \emph{A {M}agnus theorem for some
  one-relator groups}, Geom. Topol. Monogr. \textbf{14} (2008), 63--73,
  arXiv:0904.1143, DOI 10.2140/gtm.2008.14.63.

\bibitem{Brodskii1984}
S.~D. Brodski{\u{\i}}, \emph{Equations over groups, and groups with one
  defining relation}, Sibirsk. Mat. Zh. \textbf{25} (1984), no.~2, 84--103,
  English translation in Siberian Math. J. \textbf{25} (1984), no.~2, 235--251.

\bibitem{CohenRourke2001}
Marshall~M. Cohen and Colin Rourke, \emph{The surjectivity problem for
  one-generator, one-relator extensions of torsion-free groups}, Geom. Topol.
  \textbf{5} (2001), 127--142, arXiv:math/0009101, DOI 10.2140/gt.2001.5.127.

\bibitem{Craggs1979}
Robert Craggs, \emph{Free {H}eegaard diagrams and extended {N}ielsen
  transformations, {II}}, Illinois J. Math. \textbf{23} (1979), no.~1,
  101--127.

\bibitem{DelgadoSilva2020}
Jordi Delgado and Pedro~V. Silva, \emph{On the lattice of subgroups of a free
  group: complements and rank}, Groups Complex. Cryptol. \textbf{12} (2020),
  no.~1, Paper No. 1, 24, DOI 10.46298/jgcc.2020.12.1.6059.

\bibitem{Feldkamp2024}
Carsten~M. Feldkamp, \emph{Freiheitssatz for amalgamated products of free
  groups over maximal cyclic subgroups}, J. Algebra \textbf{649} (2024),
  444--470, arXiv:2102.00285, DOI 10.1016/j.jalgebra.2024.02.018.

\bibitem{Fox1953}
Ralph~H. Fox, \emph{Free differential calculus. {I}. {D}erivation in the free
  group ring}, Ann. of Math. (2) \textbf{57} (1953), no.~3, 547--560, DOI
  10.2307/1969736.

\bibitem{Gaur2026}
Pragyaan Gaur, \emph{andrews-curtis-conjecture}, GitHub repository, commit
  \texttt{0f29f95b4f30}, 2026, MIT license,
  \url{https://github.com/pragyaangaur/andrews-curtis-conjecture}.

\bibitem{Howie1981}
James Howie, \emph{On pairs of 2-complexes and systems of equations over
  groups}, J. Reine Angew. Math. \textbf{324} (1981), 165--174, DOI
  10.1515/crll.1981.324.165.

\bibitem{Howie1982}
\bysame, \emph{On locally indicable groups}, Math. Z. \textbf{180} (1982),
  no.~4, 445--461, DOI 10.1007/BF01214717.

\bibitem{JaikinLopez2020}
Andrei Jaikin-Zapirain and Diego L{\'o}pez-{\'A}lvarez, \emph{The strong
  {A}tiyah and {L}{\"u}ck approximation conjectures for one-relator groups},
  Math. Ann. \textbf{376} (2020), no.~3-4, 1741--1793, arXiv:1810.12135, DOI
  10.1007/s00208-019-01926-0.

\bibitem{KapovichMyasnikov2002}
Ilya Kapovich and Alexei Myasnikov, \emph{Stallings foldings and subgroups of
  free groups}, J. Algebra \textbf{248} (2002), no.~2, 608--668, DOI
  10.1006/jabr.2001.9033.

\bibitem{KharlampovichVdovina2026}
Olga Kharlampovich and Alina Vdovina, \emph{Equations in products of free
  groups and 3-manifold groups, {I}}, Preprint, arXiv:2606.00335v4, 2026.

\bibitem{LintonNybergBrodda2025}
Marco Linton and Carl-Fredrik Nyberg-Brodda, \emph{The theory of one-relator
  groups: history and recent progress}, Preprint, arXiv:2501.18306v1, 2025.

\bibitem{Lisitsa2025}
Alexei Lisitsa, \emph{Stable {A}ndrews--{C}urtis trivialization of {AK}(3)
  revisited. {A} case study using automated deduction}, J. Comput. Algebra
  \textbf{16} (2025), 100041, DOI 10.1016/j.jaca.2025.100041.

\bibitem{Lueck2002}
Wolfgang L{\"u}ck, \emph{{$L^2$}-invariants: Theory and applications to
  geometry and {$K$}-theory}, Ergebnisse der Mathematik und ihrer Grenzgebiete.
  3. Folge, vol.~44, Springer-Verlag, Berlin, 2002.

\bibitem{Magnus1930}
Wilhelm Magnus, \emph{{\"U}ber diskontinuierliche {G}ruppen mit einer
  definierenden {R}elation. ({D}er {F}reiheitssatz)}, J. Reine Angew. Math.
  \textbf{163} (1930), 141--165, DOI 10.1515/crll.1930.163.141.

\bibitem{Magnus1932}
\bysame, \emph{Das {I}dentit{\"a}tsproblem f{\"u}r {G}ruppen mit einer
  definierenden {R}elation}, Math. Ann. \textbf{106} (1932), 295--307, DOI
  10.1007/BF01455888.

\bibitem{Nielsen1924}
Jakob Nielsen, \emph{Die {I}somorphismengruppe der freien {G}ruppen}, Math.
  Ann. \textbf{91} (1924), 169--209, DOI 10.1007/BF01556078.

\bibitem{OpenAINonsingular2026}
{OpenAI}, \emph{Nonsingular systems of equations over arbitrary groups}, OpenAI
  Math Release preprint, 5 October 2026,
  \url{https://github.com/openai/math/tree/main/preprints/Nonsingular-systems-of-equations-over-arbitrary-groups-October-5-2026},
  2026.

\bibitem{OsborneZieschang1981}
Richard~P. Osborne and Heiner Zieschang, \emph{Primitives in the free group on
  two generators}, Invent. Math. \textbf{63} (1981), no.~1, 17--24.

\bibitem{Puder2014}
Doron Puder, \emph{Primitive words, free factors and measure preservation},
  Israel J. Math. \textbf{201} (2014), no.~1, 25--73, arXiv:1104.3991, DOI
  10.1007/s11856-013-0055-2.

\bibitem{RosenmannVentura2024}
Amnon Rosenmann and Enric Ventura, \emph{Dependence over subgroups of free
  groups}, Internat. J. Algebra Comput. \textbf{34} (2024), no.~4, 439--470,
  arXiv:2107.03154, DOI 10.1142/S0218196724500176.

\bibitem{SAIR2026}
{SAIR Foundation}, Lucas Fagan, Sergei Gukov, and Terence Tao, \emph{{SAIR}
  {A}ndrews--{C}urtis challenge}, GitHub repository, commit
  \texttt{a0fd6e6f52d8}, 2026, Apache-2.0 license,
  \url{https://github.com/SAIRcompetition/Andrews-Curtis}.

\bibitem{Stallings1968}
John~R. Stallings, \emph{On torsion-free groups with infinitely many ends},
  Ann. of Math. (2) \textbf{88} (1968), no.~2, 312--334, DOI 10.2307/1970577.

\bibitem{Stallings1983}
\bysame, \emph{Topology of finite graphs}, Invent. Math. \textbf{71} (1983),
  no.~3, 551--565, DOI 10.1007/BF02095993.

\bibitem{Swan1969}
Richard~G. Swan, \emph{Groups of cohomological dimension one}, J. Algebra
  \textbf{12} (1969), no.~4, 585--610, DOI 10.1016/0021-8693(69)90030-1.

\bibitem{Wade2014}
Richard~D. Wade, \emph{Folding free-group automorphisms}, Q. J. Math.
  \textbf{65} (2014), no.~1, 291--304, arXiv:1111.6794, DOI
  10.1093/qmath/hat002.

\end{thebibliography}
\end{document}